\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.9cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}

\usepackage{tikz}
\usepackage{enumitem}
\usetikzlibrary{arrows.meta,positioning,calc,backgrounds}
\definecolor{figred}{HTML}{983E38}
\definecolor{figgray}{HTML}{525B62}
\definecolor{slate}{HTML}{1D4E6B}
\definecolor{slatefill}{HTML}{EBF2F6}
\definecolor{terra}{HTML}{9E3B2B}
\definecolor{terraf}{HTML}{FBECE9}
\definecolor{muted}{HTML}{6E7781}
\definecolor{lightgray}{HTML}{D0D7DE}

\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered,hypertexnames=false]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\proofsubsection}[1]{\par\medskip\refstepcounter{subsection}\noindent\textbf{\thesubsection. #1.}\par\smallskip}
\newcommand{\proofsubsubsection}[1]{\par\medskip\refstepcounter{subsubsection}\noindent\emph{\thesubsubsection. #1.}\par\smallskip}

\title[A dimension-free gap toward Yau's conjecture]{A Dimension-Free Gap toward Yau's Conjecture}
\author[Z. Liu]{Zimo Liu\textsuperscript{1}}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\hypersetup{pdftitle={A Dimension-Free Gap toward Yau's Conjecture},pdfauthor={Zimo Liu, Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics}}
\date{}

\begin{document}
\begin{abstract}
We prove a dimension-free improvement of the Choi--Wang bound toward Yau's conjecture: there exists an absolute constant $c>0$ such that $\lambda_1(M)\ge(1/2+c)n$ for every smooth, closed, connected, embedded minimal hypersurface $M^n\subset\mathbb{S}^{n+1}(1)$, $n\ge2$. More generally, the same normalized spectral gap holds on common ambient tests for every stationary probability stress $(A,\tau)$ on $\mathbb{S}^{n+1}(\sqrt n)$ with $0\le A\le I$ and $\operatorname{tr}A=n$. The endpoint contradiction combines ambient heat bounds with moving positive weights, angular estimates, and charge recovery.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
For a closed embedded minimal hypersurface $M^n$ of the unit sphere, its ambient coordinate functions satisfy $-\Delta_M x_j=nx_j$. The first positive eigenvalue therefore satisfies $\lambda_1(M)\le n$. Yau's conjecture \cite{Yau} asserts equality for every such hypersurface. Choi and Wang \cite{CW} established the lower bound $\lambda_1(M)\ge n/2$ using Reilly's formula \cite{Reilly}. Barros and Bessa \cite{BB} obtained strictness for each hypersurface. Subsequent lower bounds of Duncan, Sire and Spruck \cite{DSS}, Jim\'enez, Tapia Chinchay and Zhou \cite{JTZ}, and Yu \cite{Yu} quantify the improvement using curvature information. Zhao \cite{Zhao} obtains a curvature-dependent estimate in general and states an absolute relative improvement under the additional assumption that the norm of the second fundamental form is constant. Chen \cite{Chen} treats the first-eigenvalue conjecture in the constant-scalar-curvature case. Zeng \cite{Zeng} states the full equality in a preprint. A previous paper by the present authors \cite{FixedGap} gave a positive improvement uniform over hypersurfaces in each fixed dimension.

\begin{theorem}\label{thm:main}
There exists an absolute constant $c>0$ such that for every integer $n\ge2$ and every smooth, closed, connected, embedded minimal hypersurface $M^n\subset\mathbb S^{n+1}(1)$,
\begin{equation}\label{eq:main}
\lambda_1(M)\ge (1/2+c)n.
\end{equation}
\end{theorem}
The constant $c>0$ is non-explicit. The bound is uniform without a priori restrictions on area, curvature, topology, Morse index or tangent-space distribution.

Figure~\ref{fig:spectrum} records the two bounds. We prove a more general assertion on a sphere of radius $\sqrt n$, whose Ricci curvature equals the metric. Let $\omega$ denote its probability volume measure.
\begin{theorem}\label{thm:stress}
Put $m=n+1$, $S=\mathbb S^m(\sqrt n)$, and let $\tau$ be a probability measure on $S$. Suppose $A$ is a measurable symmetric tangent endomorphism, $0\le A\le I$, $\operatorname{tr}A=n$ $\tau$-almost everywhere, and $\operatorname{div}(A\tau)=0$ in distributions. Then
\begin{equation}\label{eq:stress}
\int A[dv,dv]\,d\tau\ge (1/2+c)\operatorname{Var}_\tau(v)
\end{equation}
for every smooth real ambient test $v$ and in its completion under mass and energy.
\end{theorem}
Here distributional stationarity means that $\int A:\nabla Y\,d\tau=0$ for every smooth tangent vector field $Y$. The assertion concerns common ambient tests, also for measures on intersecting sheets. For a smooth embedded minimal hypersurface of $S$, normalized area and tangent projection satisfy these hypotheses by the first variation formula. Every smooth intrinsic function on an embedded compact hypersurface extends smoothly to $S$, by a tubular neighborhood and a cutoff. Thus the variational characterization of the first eigenvalue and dilation from radius $\sqrt n$ to radius one give Theorem~\ref{thm:main} from Theorem~\ref{thm:stress}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,line cap=round]
\draw[->,gray!80] (0,0)--(10.7,0) node[right] {$\lambda_1/n$};
\draw[gray,thick] (1.2,-.1)--(1.2,.13);

\draw[ink,very thick] (4.7,0)--(9.5,0);
\fill[ink] (4.7,0) circle(2pt);
\fill[ink] (9.5,0) circle(2pt);
\node[below=5pt] at (1.2,0) {$1/2$};
\node[below=5pt] at (4.7,0) {$1/2+c$};
\node[below=5pt] at (9.5,0) {$1$};
\node[above=6pt,gray] at (1.2,0) {Choi--Wang};\node[above=6pt,gray] at (9.5,0) {Coordinate bound};
\node[above=20pt,align=center,text=ink] at (7.1,0) {Admissible interval\\in Theorem~\ref{thm:main}};
\draw[<->,gray] (1.2,-.85)--(4.7,-.85) node[midway,below] {$c>0$ absolute};
\end{tikzpicture}
\caption{The normalized eigenvalue bounds. The coordinate eigenfunctions give the upper endpoint $1$. The new lower endpoint exceeds $1/2$ by a single positive constant, uniform over all dimensions and hypersurfaces. The interval is schematic; the location of $1/2+c$ is not a numerical estimate of $c$.}
\label{fig:spectrum}
\end{figure}

\subsection{Strategy of the proof and organization of the paper}
The stationary-stress formulation is stable under simultaneous rotation averages of mass and stress and under the addition of a small round component. All subsequent heat and tensor estimates use stationarity, the order $0\le A\le I$, and the trace condition; this permits arbitrary variation of the hypersurface and of the dimension.

The proof excludes sequences tending to the normalized half endpoint. Its starting point is the corrected Hessian identity \eqref{eq:corrected}: for $g=Xf$, $X=s\rho^{-1}(-\Delta)$, the tensor $Z_g=s\nabla^2f+\rho gB$ is trace-free and has squared norm plus a nonnegative scalar defect controlled by the spectral defect. This forces the scaled Hessian to align with the normal stress in a near-endpoint sequence. In the weighted regions where the charge is present, the scalar defect also constrains the tensor $B$ toward rank-one projections.

The proof has four stages (Figure~\ref{fig:proofmap}).
\begin{enumerate}
\item \emph{Heat bounds and the endpoint sequence.} Sections~\ref{sec:ambient}--\ref{sec:mixed} establish the absolute heat density bound, trace inequality, heat replacement and amplitude tails. After scale selection, the volume potential tends to zero. The mixed-derivative identity and dyadic amplitude masks convert intrinsic to ambient derivative estimates.
\item \emph{Angular integrals and moving scales.} Sections~\ref{sec:angle}--\ref{sec:weight} compare two angular representations and construct a spatially variable positive heat scale from a Bellman obstacle weight. Its central bands carry dimension-free integrated derivative and angular bounds.
\item \emph{Common weights and recovery.} Section~\ref{sec:moving} extends these bounds to a summable common weight, and proves resolvent transfer and wedge estimates. Section~\ref{sec:recovery} proves that uniformly small scalar heat-displacement tails force the localized charge mass to vanish, and obtains the single-time majorant estimates.
\item \emph{Oscillatory phases.} Section~\ref{sec:contradiction} activates a positive-mass region of the endpoint chain and introduces arbitrary fixed phases $e^{ikf}$. The frequency-independent estimate, averaged in $k$, verifies the displacement hypotheses of Proposition~\ref{prop:recovery}, contradicting the positive activation mass.
\end{enumerate}
\begin{figure}[htbp]
\centering
\resizebox{0.96\linewidth}{!}{\begin{tikzpicture}[
  >=Stealth, font=\scriptsize,
  box/.style={draw=slate!80, fill=slatefill!75, rounded corners=4pt, text width=3.8cm, align=center, inner sep=6pt, minimum height=1.75cm},
  contra/.style={draw=terra!90, fill=terraf, rounded corners=4pt, text width=3.8cm, align=center, inner sep=6pt, minimum height=1.75cm}
]
  \node[box] (s1) {\textbf{Sections 2--3}\\[3pt]Corrected Hessian $Z_g$\\Absolute bound $\|P_t\rho\|_\infty \le C/\sqrt{t}$\\Heat replacement \& tail bounds};
  \node[box, right=0.85cm of s1] (s2) {\textbf{Sections 4--5}\\[3pt]Endpoint chain $Xy=a,\,Xa=b$\\$s\to 0$ and $\|v\|_2\to 0$\\Mixed identity~\eqref{eq:C:5}\\and masks};
  \node[box, right=0.85cm of s2] (s3) {\textbf{Sections 6--7}\\[3pt]Bivector angles $I_t,\widehat I_t$ with angle error\\Bellman obstacle weight $W$\\Moving scale $v_t$ on $\Omega_t$};
  \node[box, below=1.45cm of s1] (s4) {\textbf{Sections 8 and 9 (bounds)}\\[3pt]Common weight $\sum c_\nu W_\nu$\\Transfer~\eqref{eq:M:22}--\eqref{eq:M:23}\\Single-time annulus bounds};
  \node[box, below=1.45cm of s2] (s5) {\textbf{Section 9 (recovery)}\\[3pt]\emph{Charge Recovery Lemma}\\Small heat tails $\forall d>0$\\$\implies [\mu(S)]\to 0$};
  \node[contra, below=1.45cm of s3] (s6) {\textbf{Section 10}\\[3pt]Oscillatory phases $e^{ikf}$\\Uniform $k$-bound $\Rightarrow$~\eqref{eq:M:28}\\\textbf{Contradicts $[\mu(S)]\ge c_*>0$}};
  \draw[->, slate, thick] (s1) -- (s2);
  \draw[->, slate, thick] (s2) -- (s3);
  \coordinate (BUS1) at ($(s3.south)+(0,-0.55)$);
  \draw[slate, thick] (s3.south) -- (BUS1);
  \draw[->, slate, thick] (BUS1) -| (s4.north);
  \draw[->, slate, thick] (BUS1) -| (s5.north);
  \draw[->, slate, dashed, thick] (s2.south) -- ++(0,-0.28) -| (s6.north);
  \draw[->, slate, thick] (s4) -- (s5) node[midway, above=1pt, font=\tiny, text=muted] {\eqref{eq:M:6}};
  \draw[->, terra, thick] (s5) -- (s6);
  \draw[->, slate, thick] (s4.south) -- ++(0,-0.48) -| (s6.south)
    node[pos=0.25, below=1pt, font=\tiny, text=muted] {transfer~\eqref{eq:M:22} \& single-time annulus bounds~\eqref{eq:M:40}};
\end{tikzpicture}}
\caption{Dependencies of the contradiction argument. The right-hand column uses the charge-recovery implication only after establishing all its displacement hypotheses. Angle comparisons include the explicit movement error.}
\label{fig:proofmap}
\end{figure}
\section{Basic identities and ambient heat bounds}\label{sec:ambient}
\subsection{Smoothing and the corrected Hessian identity}
All constants denoted $C$ are numerical unless their allowed dependence is stated; their values may change between estimates. All tensor norms use Hilbert norm. We identify covectors with vectors by the round metric. Write $D=-\Delta$, $P_t=e^{-tD}$ and $J_t=\int_0^t P_l\,dl$ on scalars. The operator $Q_t$ averages tensor fields under the heat on rotations; its generator on scalars is $\Delta$. These operators are self-adjoint in probability volume. Rotation transport commutes with all natural derivatives and contractions. Unless a measure is marked, integrals and $L^2$ norms use $\omega$.

First assume $d\tau=\rho\,d\omega$ with smooth $\rho>0$ and $A>0$ smooth. This entails no loss: average the mass and the stress by the same rotations and add a positive proportion of the round pair with $A=(n/m)I$. The trace, positivity, order and stationarity are preserved; letting the rotation time and round proportion tend to zero, variance and energy converge for each fixed smooth test. For each normalized test at input index $k$, choose the two smoothing parameters so that its variance and energy change by at most $1/k$, then recenter and renormalize the test. This construction is made separately for each dimension. A constant uniform over all smooth positive pairs and dimensions therefore passes to each original pair by the same limiting argument.

Put $B=I-A$, so $B\ge0$ and $\operatorname{tr}B=1$. The intrinsic operator is $\mathscr L=-A:\nabla^2$ and $|d_A f|^2=A[df,df]$. Define
\[
 E(f,g)=\int A[df,dg]d\tau,\quad
 \mathcal B(f,g)=E(f,g)-\tfrac12\operatorname{Cov}_\tau(f,g),\quad
 X=s\rho^{-1}D,\quad P=(1+X)^{-1}.
\]
The scale $s>0$ will be chosen below. For any charge $g$, define $\Pi_g,R_g,D_g$ as follows, and if $g=Xf$ define also $Z_g$:
\[
 \Pi_g=\rho gB,\quad R_g=\rho A\,dg,\quad
 D_g=\int\rho^2g^2(1-|B|^2),\qquad Z_g=s\nabla^2 f+\Pi_g .
\]

\begin{lemma}[Corrected Hessian identity]\label{lem:corrected}
For each smooth positive pair and $g=Xf$,
\begin{equation}\label{eq:corrected}
 \operatorname{tr}Z_g=0,\qquad
 \|Z_g\|_2^2+D_g=2s\mathcal B(f,g),\qquad
 \operatorname{div}Z_g=s\,df-R_g .
\end{equation}
In particular $\mathcal B\ge0$, and $P,1-P$ contract the quadratic forms $\mathcal B$, $E$ and $\|\cdot\|_{2,\tau}^2$.
\end{lemma}
\begin{proof}
The equation $g=Xf$ gives $\operatorname{tr}Z_g=s\Delta f+\rho g=0$. Integration by parts twice, using $\operatorname{div}(\rho A)=0$, gives $E(f,g)=s\int (\Delta f) A:\nabla^2 f$. The integrated Bochner formula reads $\int|\nabla^2 f|^2=\int(\Delta f)^2-\int|df|^2$ since $\operatorname{Ric}=I$. Expanding the square and using $\rho g=-s\Delta f$ consequently yields
\[
 \|Z_g\|_2^2+D_g=2sE(f,g)-s^2\|df\|^2
               =2s\mathcal B(f,g).
\]
The identity $\operatorname{div}\nabla^2 f=d\Delta f+df$ and $\operatorname{div}(\rho B)=d\rho$ give
\[
 \operatorname{div} Z_g=s\,df-R_g.
\]
Taking for $f$ the first centered eigenfunction of the positive elliptic operator $\mathscr L=-A:\nabla^2$ gives
$E(f,Xf)=\lambda\langle f,Xf\rangle_\tau$, with $\langle f,Xf\rangle_\tau=s\int|df|^2>0$. The first identity gives $\lambda\ge1/2$, hence $\mathcal B\ge0$ by the variational characterization. In the decomposition $u=Pu+XPu$, the cross term of $\mathcal B$ is nonnegative by the identity. The same holds for $E$, since the covariance of $Pu$ and $XPu$ is nonnegative by scalar spectral calculus (on centered functions). Therefore $P,1-P$ are contractions for the two quadratic forms; they are also contractions in $L^2(\tau)$.
\end{proof}
We use the abbreviations
\[
 \|f\|_{\mathcal E}^2=\|f\|_{2,\tau}^2+E(f),\qquad
 \|f\|_*^2=\|f\|_{\mathcal E}^2+s\int|df|^2 .
\]

\subsection{Scalar heat kernel and absolute density bound}
\begin{proposition}[Absolute heat density]\label{prop:density}
For every stationary probability stress, $\|P_t\rho\|_\infty\le C/\sqrt t$ for $0<t\le2$, with numerical $C$, and $\sqrt t P_t\rho$ is pointwise nondecreasing.
Write $p_t=P_t\rho$.

Write $D=-\Delta$ on scalars. We first recall why

\begin{equation}
P_t\rho\le \sqrt{v/t}\,P_v\rho\qquad(0<t\le v).                        \label{eq:H:T3}
\end{equation}

\end{proposition}
\begin{proof}
This holds for singular stationary pairs as well, with the initial measure replacing $\rho$. For the positive heat kernel $K_t(x,y)$ relative to $\omega$, the Hessian in $y$ satisfies $\nabla^2\log K_t\ge-I/(2t)$. This is the round case of Hamilton's matrix heat estimate \cite{Hamilton}; we recall the calculation to fix the normalization. For a smooth positive heat solution let $l$ be its logarithm and $J=\nabla^2 l$. Commutation gives

\[
(\partial_t-\Delta-2\nabla_{dl})J
  =2J^2-\tfrac{2m}n J+\tfrac2n(\operatorname{tr}J)I+
                      \tfrac2n(|dl|^2 I-dl\otimes dl).
\]

At a least eigenvector of $J$ the last three terms together are nonnegative. Compare the least eigenvalue with $-1/(2t)$ by the scalar maximum principle in a radially parallel frame at a first contact, using a strictly lower barrier $-1/(2t)-\epsilon$ and then decreasing $\epsilon$. Apply to time-shifted kernels and take the shift to zero. Thus $\partial_t P_t\rho=\int B:\nabla_y^2 K_t\,d\tau\ge -P_t\rho/(2t)$ by stationarity. This proves \eqref{eq:H:T3}.

We first prove the absolute bound

\begin{equation}
\sqrt t\,p_t\text{ is pointwise nondecreasing in }t,\qquad
                      \|p_t\|_\infty\le C/\sqrt t\quad(0<t\le 2) .         \label{eq:D:2}
\end{equation}

The monotonicity follows from \eqref{eq:H:T3}. For the bound at time one, fix $x$ and let $z=x\cdot y/n$. For any smooth convex $\phi$,

\[
\int \phi(z)d\tau(y)\le\int\phi(z)d\sigma_x(y),
\]

where $\sigma_x$ is probability area of a great $n$-sphere through $x$. Indeed the Jacobi semigroup for the operator
$\mathcal J=(1-z^2)\partial_{zz}/n-z\partial_z$
preserves convexity. Differentiating the heat equation twice gives the same scalar diffusion with drift $-(1+4/n)z$ and an additional constant killing $2+2/n$. The maximum principle applies also at the endpoints by the inward drift, or use the spherical heat semigroup for the shifted dimension and radius $\sqrt n$. Stationarity gives
$\int (A[dz,dz]\psi''-z\psi')d\tau=0$ and $A[dz,dz]\le(1-z^2)/n$, so the integral of the evolved convex function is nondecreasing. Its limit is the great sphere average. The full spherical kernel $K_1(x,y)$ relative to $\omega$ is convex in $z$ by the same calculation with drift $-(m/n)z$, starting with normalized $\exp(cz)$ and letting $c$ tend to infinity.

The two coordinate laws of $\sigma_x$ and $\omega$ have densities proportional to $(1-z^2)^{(n-2)/2}$ and $(1-z^2)^{(n-1)/2}$. On $\sqrt{1-z^2}\ge1/4$ the density ratio is at most four. On the complement the $\sigma_x$ probability is at most $C\sqrt n\,4^{-(n-2)}$, bounding the normalization integral from below on $|z|\le 1/\sqrt n$. By the round harmonic expansion

\[
K_1(x,y)\le K_1(x,x)\le
          \sum_{j\ge0}\binom{m+j}{j} e^{-j}=(1-e^{-1})^{-m-1}.
\]

Here the eigenspace dimension is at most the dimension of homogeneous polynomials of degree $j$, and $j(j+n)/n\ge j$. This bounds $p_1$ by an absolute constant. Use monotonicity below time one and heat contraction above it. In particular the trace estimate holds for \textbf{every pair} with a common numerical constant, by its proof with \eqref{eq:D:2} in the heat operator bound.

\end{proof}

\begin{corollary}[Trace inequality]\label{cor:trace}
Uniformly in the pair, for $0<t\le1$ the heat approximation satisfies
$\|v-P_t v\|_{2,\tau}\le Ct^{1/4}\|dv\|_2$ and
$\|v\|_{2,\tau}\le C\|v\|_{H^1(\omega)}$; the squared-mass comparison is as in \eqref{eq:H:T4}.
\end{corollary}
\begin{proof}
By the preceding absolute density bound, $\|P_t\rho\|_\infty\le C t^{-1/2}$ for $0<t\le1$. The inequality

\[
|d P_t v|^2\le P_t |dv|^2
\]

follows from Bochner. Integration of the variance formula for heat gives, also for Hilbert-valued functions componentwise,

\[
0\le\int \big[P_t|v|^2-|P_t v|^2\big]d\tau
         \le 2t\int P_t |dv|^2d\tau\le C\sqrt t\,\|dv\|_{2,\omega}^2 .
\]

Moreover the norm of $P_t\colon L^2(\omega)\to L^2(\tau)$ is at most $C t^{-1/4}$ by Jensen. Therefore
$\|(P_t-P_{2t})v\|_{2,\tau}\le C t^{1/4}\|dv\|_{2,\omega}$ by the spectral theorem. Sum toward zero to obtain

\begin{equation}
\begin{aligned}
   \|v-P_t v\|_{2,\tau}&\le C t^{1/4}\|dv\|_{2,\omega},\\
   \|v\|_{2,\tau}&\le C\|v\|_{H^1(\omega)},\\
   \left|\int |v|^2(p_t\,d\omega-d\tau)\right|
                         &\le C t^{1/4}\|v\|_{H^1(\omega)}^2 .
 \end{aligned}                                                              \label{eq:H:T4}
\end{equation}

The last line uses the integrated variance and the first two lines. These estimates extend by smoothing to singular stationary pairs.

\end{proof}

\subsection{Heat semigroups on symmetric tensors}
\begin{lemma}[Tensor heat commutation and smoothing]\label{lem:tensorheat}
The rotation semigroup preserves the trace and commutes with natural derivatives. Its symmetric-tensor formula is \eqref{eq:T:T14}; the rough heat semigroup satisfies \eqref{eq:T:T13} and the first two derivative bounds \eqref{eq:T:T15} with absolute constants for the ranks in question.
\end{lemma}
\begin{proof}

Write $p_t=P_t\rho$. We use $U=\rho B$, $U_t=e^{t\Delta}U$ with the rough Laplacian. Positivity and trace give $0\le U_t\le p_t I$ and $|U_t|\le p_t$. Here and throughout, $|\cdot|$ for tensors is Hilbert norm. Positivity follows by testing a first null vector, as in the scalar heat estimate. Direct commutation gives

\begin{equation}
\begin{gathered}
\operatorname{div}\Delta V=(\Delta+(m+1)/n)\operatorname{div}V
                                  -(2/n)d\operatorname{tr} V,\qquad
 \\ \operatorname{div} U_t=\gamma_t dp_t,\qquad
        \gamma_t=1/m+(1-1/m)e^{2mt/n} .                                  \end{gathered}\label{eq:T:T13}
\end{equation}

Indeed $\Delta d=d\Delta+d$ on scalars and $\operatorname{div}U=d\rho$. We also use rotation averaging $Q_t$ on tensors, with scalar action $P_t$. Use independent infinitesimal rotations in each ambient coordinate plane divided by $\sqrt n$, with generator the sum of their squared Lie derivatives. At a fixed point take the first axis radial. The rotations through this axis differentiate by the tangent orthonormal frame in first order and sum to the rough Laplacian in second order, since the rotations along those individual geodesics transport parallel frames. The stabilizer rotations act by commutators on both slots. On a diagonal symmetric matrix with entries $q_j$, the contribution in entry $j$ is $2\sum_{k\ne j}(q_k-q_j)/n$. Consequently

\begin{equation}
Q_t V=e^{-2mt/n}e^{t\Delta}V+
                     (1-e^{-2mt/n})(P_t\operatorname{tr}V) I/m .          \label{eq:T:T14}
\end{equation}

The rotation average of the whole pair preserves stationarity and trace. In contrast, the factor $\gamma_t$ in \eqref{eq:T:T13} need not equal one for rough heat; the isotropic term in \eqref{eq:T:T14} restores the exact divergence law.

We give heat estimates to make the independence of dimension explicit. For scalars and symmetric tensors $V$ and $0<t\le1$,

\begin{equation}
\begin{aligned}
  2t e^{-C_2 t}|\nabla e^{t\Delta} V|^2
                &\le P_t |V|^2-|e^{t\Delta}V|^2,\\
  \|\nabla^j e^{t\Delta}V\|_\infty
                &\le C_2 t^{-j/2}\|V\|_\infty\qquad(j=1,2).
 \end{aligned}                                                              \label{eq:T:T15}
\end{equation}

For a heat field $V_t$, the scalar heat operator $\partial_t-\Delta$ applied to $|V_t|^2$ gives $-2|\nabla V_t|^2$. Applied to $|\nabla V_t|^2$ it gives at most $C|\nabla V_t|^2-2|\nabla^2 V_t|^2$. In fact each commutation uses parallel curvature, giving a Ricci term and a bounded number of contractions on $\nabla V_t$ of the form $1/n$ times a slot exchange or a trace followed by insertion of the metric. The latter has norm at most $m/n$. The same argument one derivative farther gives $(\partial_t-\Delta)|\nabla^2 V_t|^2\le C|\nabla^2 V_t|^2$ by commuting once on the derivative tensor and differentiating the previous commutation, with the same type of contractions. Integrate the scalar identities and inequalities with heat, using the lower bound $P_{t-s}|\nabla V_s|^2\ge e^{-C(t-s)}|\nabla V_t|^2$ and its second derivative version. For the second derivative start at time $t/2$. This proves \eqref{eq:T:T15}.

\end{proof}

\section{Heat replacement and amplitude tails}\label{sec:replace}
The logarithmic Sobolev inequality gives the entropy estimate for heat replacement and the hypercontractivity needed for the low-frequency amplitude tail. Both estimates enter the vanishing-volume argument of Section~\ref{sec:select}.

\subsection{Logarithmic Sobolev inequality and heat norms}
\begin{lemma}[Logarithmic Sobolev inequality and hypercontractivity]\label{lem:hyper}
On the normalized sphere, $\operatorname{Ent}(g^2)\le2\int|dg|^2$ and $\|P_t g\|_{1+(p_0-1)e^{2t}}\le\|g\|_{p_0}$ for $p_0>1$.
For a positive smooth scalar $F$ and probability volume, let
$\operatorname{Ent}(F)=\int F\log F-(\int F)\log\int F$.
\end{lemma}
\begin{proof}
The heat derivative is $-\int |dP_tF|^2/P_tF$. The Ricci-one gradient inequality
$|dP_tF|\le e^{-t}P_t|dF|$ and weighted Cauchy--Schwarz give
$|dP_tF|^2/P_tF\le e^{-2t}P_t(|dF|^2/F)$.
Integrating from zero to infinity and substituting $F=g^2$ gives
$\operatorname{Ent}(g^2)\le 2\int |dg|^2$; nonnegative $g$ follows by approximation.
If $p(t)=1+(p_0-1)e^{2t}$ and $u=P_tg>0$, differentiation of
$p(t)^{-1}\log\int u^{p(t)}$ gives
\[
 \frac{p'(t)\operatorname{Ent}(u^p)}{p^2\int u^p}
 -\frac{(p-1)\int u^{p-2}|du|^2}{\int u^p}\le0.
\]
Here the logarithmic Sobolev bound on $u^{p/2}$ is
$\operatorname{Ent}(u^p)\le(p^2/2)\int u^{p-2}|du|^2$ and
$p'=2(p-1)$. Thus $\|P_tg\|_{1+(p_0-1)e^{2t}}\le\|g\|_{p_0}$.
In particular $P_1$ maps $L^{3/2}$ to $L^2$ contractively.

\end{proof}

\subsection{A dimension-free heat replacement lemma}

\begin{proposition}[Heat replacement with bounded first variation]\label{prop:replace}
Throughout use $S^m(\sqrt n)$, $m=n+1$, $n\ge2$, probability volume $\omega$, $\Delta$ nonpositive, $D=-\Delta$, and scalar heat $P_t$. Ricci is the metric. All tensor norms are Hilbert norms. Suppose a positive finite measure $\sigma$ has a tensor measure

\[
0\le T\le I\sigma,\qquad \operatorname{tr}T=n\sigma,\quad
                  \operatorname{div}T=F=f\sigma,\qquad
                \sigma(S)+\int |f|^2d\sigma\le K .
\]

The sign of divergence is given by $\langle F,Y\rangle=-\int T:\nabla Y$. For any smooth scalar $\phi$ and $0<h\le1/2$,

\begin{equation}
\quad \left|\int (\phi-P_h\phi)d\sigma\right|
  \le C_K\left(\frac{\|\phi\|_\infty}{1+|\log h|}
                         +h^{1/8}\|d\phi\|_{2,\omega}\right) .\quad        \label{eq:F:1}
\end{equation}

The constant $C_K$ depends only on $K$. By linearity, \eqref{eq:F:1} also controls differences of admissible stresses, for example by adding a singular stress to a volume stress and then subtracting the separately admissible term.

\end{proposition}
\begin{proof}
Write $p=P_t\sigma$ for density relative to $\omega$, assuming positive total mass. Set $U=I\sigma-T$. At $x$ and $v\in T_x S$ use the Killing field

\[
L_v(y)=((x\cdot y)v-(v\cdot y)x)/n .
\]

It has value $v$ at $x$ and as a map $v\mapsto L_v(y)$ has operator norm at most one. Simultaneous rotation invariance of the heat kernel $K_t(x,y)$ and the variation formula give

\[
dp=q+e,\qquad
 q(v)=-\int U[L_v,d_y K_t],\qquad e(v)=\int K_t L_v\cdot dF.
\]

Here $\nabla L_v$ is skew. Since $U$ has trace $\sigma$,
$|q|^2\le p\int K_t\,U[d_y\log K_t,d_y\log K_t]$.
By the round heat matrix inequality in \eqref{eq:H:T3} and integration against $T$,

\begin{equation}
\begin{gathered}
\partial_t p\ge |q|^2/p-p/(2t)-g,\qquad
 g(x)=\int d_yK_t(x,y)\cdot dF(y),\qquad
       \\ \int |e|^2/p\,d\omega\le K,\qquad \int|g|d\omega\le C_K t^{-1/2}.
                                                                         \end{gathered}\label{eq:F:2}
\end{equation}

For the last estimate test by a scalar of norm at most one in sup norm and use $\|dP_t\|_{\infty\to\infty}\le C/\sqrt t$ by \eqref{eq:T:T15}. Integrate \eqref{eq:F:2} and use $dp=q+e$ to obtain

\begin{equation}
\int |dp|^2/p\,d\omega\le C_K/t,\qquad
 \partial_t p\ge |dp|^2/p-p/(2t)-G,\qquad
       \int Gd\omega\le C_K/\sqrt t                                       \label{eq:F:3}
\end{equation}

for $0<t\le1$, with $G=|g|+2|dp||e|/p$. This scalar estimate includes the full coefficient of the squared gradient.

For $\gamma>0$ and a nonnegative nondecreasing Lipschitz function $\Phi$ with derivative at most one, put $b=\log(t^\gamma p)$. By the heat equation on the first part and \eqref{eq:F:3} on the second part of the derivative,

\begin{equation}
\frac{d}{dt}\int p\Phi(b)d\omega
  =\int \Phi(b)\Delta p\,d\omega+
          \int\Phi'(b)(\partial_t p+\gamma p/t)d\omega
  \ge \frac{\gamma-1/2}{t}\int p\Phi'(b)d\omega-C_K/\sqrt t .             \label{eq:F:4}
\end{equation}

The gradient terms cancel. This holds in time distributions on positive compact intervals, including at a corner of $\Phi$ by approximation or Lipschitz chain rules. For $\gamma=1/2$ and $\Phi(b)=b_+$ we get

\[
\int p\log_+(\sqrt t\,p)d\omega\le C_K .
\]

Indeed the value at time one is bounded by \eqref{eq:F:3} and the ambient logarithmic Sobolev estimate in the preceding logarithmic Sobolev inequality on $\sqrt p$, using $z\log z\ge-1/e$ and the mass bound.

The logarithmic moment now allows us to raise the exponent to $\gamma=3/4$, $\Phi(b)=(1-e^{-b})_+$. The integral on the left of \eqref{eq:F:4} before differentiation is $H(t)=\int(p-t^{-\gamma})_+d\omega$. It is at most $C_K/(1+|\log t|)$ by the preceding bound. Since $p\Phi'(b)=t^{-\gamma}{\bf1}_{p>t^{-\gamma}}$ almost everywhere in space-time, \eqref{eq:F:4} gives

\begin{equation}
\int_0^h t^{-\gamma}\omega\{p>t^{-\gamma}\}\,\frac{dt}t
                                \le C_K/(1+|\log h|) .                     \label{eq:F:5}
\end{equation}

For the level equality one can use that the time derivative of $p-t^{-\gamma}$ vanishes almost everywhere on its zero set, and at almost every point there also $\Delta p=0$ by the corresponding spatial derivatives. The heat equation excludes a positive space-time measure of equality.

First take $0\le\phi\le1$. Differentiate $\int\phi\min(p,t^{-\gamma})d\omega$. The part on $p<t^{-\gamma}$ has lower bound $-C_K t^{-(1+\gamma)/2}\|d\phi\|_2$ by integration by parts and \eqref{eq:F:3}. The boundary term has the favorable sign because the cutoff in $p$ is decreasing and $\phi\ge0$, as one also sees with smooth decreasing cutoffs. The other part is at least $-\gamma t^{-1-\gamma}\omega\{p>t^{-\gamma}\}$. At the initial endpoint $H(t)\to0$, so the truncated integral tends to $\int\phi d\sigma$. Integrating to $h$ and using \eqref{eq:F:5} gives one side of \eqref{eq:F:1}. Apply this also to $1-\phi$, use preservation of mass for untruncated heat and rescale. This proves \eqref{eq:F:1}, also for Lipschitz tests by approximation.

\end{proof}

\subsection{A tail bound at some large amplitude}

\begin{lemma}[Low-frequency amplitude tail]\label{lem:tail}
Here $d\tau=\rho\,d\omega$ is smooth strictly positive, $T=A\tau$ stationary with the preceding trace and order, $A$ smooth positive definite, and $\mathscr L=-A:\nabla^2$ is self-adjoint in $\tau$. Let $z$ have $\|z\|_{2,\tau}\le1$ and intrinsic spectrum in $[0,3/5]$. Suppose $v$ has volume $H^1$ norm bounded by $K$. For every integer $J\ge3$ there is an integer $j$ between $J$ and $2J$ such that

\begin{equation}
L=2^j,\qquad L^2\int_{\{|v|>L\}} z^2d\tau\le C_K J^{-1/8}.         \label{eq:F:6}
\end{equation}

The amplitude may depend on the input. A uniform fourth moment of either $v$ or $z$ is not required.

\end{lemma}
\begin{proof}
To upgrade the mass bound to an integrable spectral majorant, take $a=3/4$ and set $w=\sum_{j\ge0} a^{-2j}|\mathscr L^j z|^2$. The finite band at each fixed input gives smooth convergence, mass at most an absolute constant and $\mathscr L w\le 2a w$ by the product rule and Cauchy--Schwarz on the shifted list. Set $r_t=P_t(w\tau)$ and $W=r_1$. The heat Hessian inequality and stationarity give

\begin{equation}
\partial_t r_t\ge-(2a+1/(2t))r_t,\qquad
        r_t\le C W/\sqrt t\ (0<t\le1),\qquad \|W\|_p\le C p^{7/8}
                         \quad(2\le p<\infty).                             \label{eq:F:7}
\end{equation}

Indeed $\int w A:\nabla^2 K_t\,d\tau=-\int K_t\mathscr L w\,d\tau\ge-2a r_t$; the remaining $B$ term is bounded below by $-r_t/(2t)$ by the matrix inequality. Integrating the scalar differential inequality gives the second bound. For the last assertion first $\|W\|_2\le C\|P_1 W\|_2\le C\|W\|_{3/2}\le C\|W\|_1^{1/3}\|W\|_2^{2/3}$ by the preceding logarithmic Sobolev consequence, hence $\|W\|_2\le C$. The same entropy proof gives $\|P_l W\|_{1+e^{2l}}\le\|W\|_2$ by starting at exponent two. Since $W\le e^{2al}\sqrt{1+l}\,P_l W$, take $l=(\log(p-1))/2$. Absorb $\sqrt{1+\log p}$ in $C p^{1/8}$.

If $|F|\le1$ and $p'=p/(p-1)$, $p\ge3$, Jensen, \eqref{eq:F:7} and volume interpolation give

\[
\|P_t F\|_{2,w\tau}\le C p^{7/16}t^{-1/4}\|F\|_2^{1/p'} .
\]

For the difference $P_t F-P_{2t}F$ use this argument on $F-P_t F$ with sup bound two and volume norm at most $\sqrt t\|dF\|_2$. Sum over $t=1/2,1/4,\ldots$ and use the time-one term. Since $1/(2p')-1/4\ge1/12$,

\begin{equation}
\|F\|_{2,w\tau}^2
                    \le C p^{7/8}(\|F\|_2^2+\|dF\|_2^2)^{1-1/p}.          \label{eq:F:8}
\end{equation}

Use $F=F_j=\min(1,2^{1-j}(|v|-2^{j-1})_+)$ for $J\le j\le2J$. Then $\sum_j 2^{2j}\|F_j\|_{H^1}^2\le C_K$ by disjoint derivative bands and geometric summation. Choose a band at most $C_K/J$ and use $p=2J$ in \eqref{eq:F:8}, so $2^{2j/p}\le4$. This proves \eqref{eq:F:6}. The fixed margin between $3/5$, $3/4$ and one accounts for the small power saving.

\end{proof}

\section{Selection at the half endpoint}\label{sec:select}
Suppose, towards a contradiction, that no absolute positive gain in Theorem~\ref{thm:stress} exists. By the half bound and the smoothing argument, there is a sequence of smooth positive stationary pairs with first positive eigenvalues tending to $1/2$. We take all input limits along this sequence, with dimensions allowed to vary. The existence of the normalized first eigenfunction at each fixed smooth elliptic pair follows from compactness of the Sobolev embedding on the compact sphere and elliptic regularity.
Let

\[
\mathcal B=E-\tfrac12\operatorname{Var}_\tau,\qquad
 X=s\rho^{-1}D,\qquad P=(1+X)^{-1},\qquad s>0.
\]

By the preceding corrected Hessian identity, if $Xa=b$, $p=\sqrt s\,da$, $Z=\sqrt s\,\nabla^2 a+\rho b B/\sqrt s$, then

\begin{equation}
\begin{aligned}
 \|p\|_2^2&=\langle a,b\rangle_\tau,\qquad
   \|Z\|_2^2+s^{-1}\int\rho^2 b^2(1-|B|^2)d\omega=2\mathcal B(a,b),\\
 \operatorname{div}Z&=p-\rho A\,db/\sqrt s,\qquad \operatorname{tr}Z=0 .
 \end{aligned}                                                               \label{eq:N:4}
\end{equation}

Here norms without a measure use volume. These are the normalized identities of Lemma~\ref{lem:corrected}.

\begin{lemma}[Scale and response selection]\label{lem:selection}
We can select $s=s_i$ and centered responses

\begin{equation}
\begin{gathered}
Xy=a,\qquad Xa=b,\qquad Xb=c_2,\qquad
 \|a\|_{2,\tau}=1,\qquad
 \\ \|a-b\|_{2,\tau}^2+E(a-b)=o(1),\qquad
 \\ \sum_{z=y,a,b,c_2}\mathcal B(z)=o(1),\quad
 \sum_{z=y,a,b,c_2}\|z\|_{2,\tau}^2\le C .                                  \end{gathered}\label{eq:N:5}
\end{equation}

\end{lemma}
\begin{proof}
First, for the integrated defect, let $u$ be the normalized first eigenfunction with $\mathcal B(u)\to0$, and set $a_s=(4P(1-P))^j u$, $j\ge4$ fixed at first. We use $X^k a_s$, $k=-1,0,1,2$. Their integrated defects in $ds/s$ are at most $16^j\mathcal B(u)$ each. Indeed they have the factorization $4^j P^{j-k}(1-P)^{j+k}$ and $\int\mathcal B(P(1-P)u)ds/s\le \mathcal B(u)/2$ by differentiating $\mathcal B(Pu)$ in $-\log s$ and splitting $Pu=P^2u+P(1-P)u$ with nonnegative cross term. Second, for the mass ratios, scalar spectral calculus gives the integrated squared masses as $16^j\int_0^\infty x^{2j+2k-1}(1+x)^{-4j}dx=16^j\operatorname{Beta}(2j+2k,2j-2k)$ after the substitution $x=s\xi$ on each spectral value $\xi>0$. The mass of $u$ is one. For $|k|\le2$, the beta recurrence gives uniformly bounded ratios to the value $k=0$. Dividing by the integrated central squared mass, the ratio for $\|(X-1)a_s\|_{2,\tau}^2$ is $(4j+2)/((2j-1)(2j-2))$. Third, take $j\to\infty$ slowly so the integrated defects divided by the central mass tend to zero. In the probability proportional to $\|a_s\|_{2,\tau}^2ds/s$ select a scale by Markov's inequality and normalize all four responses by the norm of $a_s$. Defect Cauchy--Schwarz adds the energy of the difference in \eqref{eq:N:5}.

In particular $\|Z\|_2=o(1)$ and $\|p\|_2^2=1+o(1)$. The argument below only requires \eqref{eq:N:5} and the relations in \eqref{eq:N:4}.

\end{proof}

\subsection{The volume potential tends to zero}
\begin{proposition}[Vanishing scale and volume potential]\label{prop:vanish}
For the selected chain, $s\to0$, $\sqrt s\,a\to0$ in $L^2(\omega)$, and $\int a^2\min(1,sa^2)d\tau\to0$.
\end{proposition}
\begin{proof}

Set

\[
v=\sqrt s\,a,\qquad \eta=|dv|^2\omega,\qquad \beta=a^2\tau,\qquad
                           \mu_E=A[da,da]\tau .
\]

The volume gradient is bounded since $\|dv\|_2=\|p\|_2$. Writing $\bar v=\int v\,d\omega$ and using $\int v\,d\tau=0$, the trace inequality \eqref{eq:H:T4} and the volume Poincar\'e inequality (with constant at most one) yield
\[
 |\bar v|=\left|\int(v-\bar v)d\tau\right|
 \le\|v-\bar v\|_{2,\tau}\le C\|v-\bar v\|_{H^1(\omega)}\le C\|dv\|_2.
\]
Consequently $\|v\|_{H^1(\omega)}\le C$ and $s=\|v\|_{2,\tau}^2=O(1)$ by the same trace estimate.

For every sequence of scalar tests $\phi$ with uniformly bounded values, gradients and Hilbert norms of Hessians,

\begin{equation}
\int \phi\,d(\mu_E-\eta+\tfrac12\beta)=o(1) .           \label{eq:N:6}
\end{equation}

In fact test the divergence in \eqref{eq:N:4} against $v\,d\phi$, and replace $db$ by $da$ by \eqref{eq:N:5}, to get

\[
\int a A[da,d\phi]d\tau=\int v\,p\cdot d\phi\,d\omega+o(1).
\]

Use $\mathcal B(a,a\phi)=o(1)$ by Cauchy--Schwarz, then use $Dv=\rho b/\sqrt s$ tested against $v\phi$. This gives \eqref{eq:N:6}. The same divergence test against $vY$ for vector fields of bounded norm and first derivative gives

\begin{equation}
\int a A[da,Y]d\tau=\int v\,p\cdot Y\,d\omega+o(1).           \label{eq:N:7}
\end{equation}

The heat replacement estimate \eqref{eq:F:1} applies for both $\eta$ and $\beta$. To check this for $\eta$, use the stress $(|p|^2I-p\otimes p)\omega$. Its divergence is $Zp\,\omega+b A\,da\,\tau$ by \eqref{eq:N:4}. Add $(a^2+b^2)A\tau$ with mass $(a^2+b^2)\tau$. The sum has bounded squared first variation density against the combined mass by Cauchy--Schwarz, \eqref{eq:N:4} and \eqref{eq:N:5}, using the additional divergence $2(a A\,da+b A\,db)\tau$. The added stress separately satisfies the same hypothesis, so subtract its heat replacement. For $\beta$ alone use the stress $a^2 A\tau$. The added stress supplies mass where $p$ vanishes, so that the combined first-variation density is square-integrable against the combined mass.

Take any fixed $L\ge1$ and put $\psi_L(x)=\min(x^2,L^2)$ and $G_L(x)=\int_0^1\psi_L(tx)dt$. In \eqref{eq:N:6} test with $P_h[\psi_L(v)]$ and discard the nonnegative energy. The derivative bounds hold for fixed $h$ by \eqref{eq:T:T15}. Apply the preceding heat replacement as $h\downarrow0$ after the input limit, since $\psi_L(v)$ is bounded with bounded volume gradient in $L^2$. We get

\[
\int\psi_L(v)d\beta\le 2\int\psi_L(v)d\eta+o_L(1),\qquad
       \int\psi_L(v)d\eta=\int G_L(v)ab\,d\tau=\int G_L(v)d\beta+o_L(1)
\]

by testing $Dv$ with the primitive $vG_L(v)$. Since $\psi_L-2G_L=x^2/3$ for $|x|\le L$ and is everywhere at least $-L^2$,

\begin{equation}
\int\psi_1(v)d\beta\le4L^2\beta\{|v|>L\}+o_L(1).          \label{eq:N:8}
\end{equation}

Let $z$ be the projection of $a$ to $[0,3/5]$ for the intrinsic operator $\mathscr L=-A:\nabla^2$. Then $\|a-z\|_{2,\tau}=o(1)$ by the defect. For fixed $J$, take $L$ from \eqref{eq:F:6} applied to $z,v$. This is a finite list of possible amplitudes, so \eqref{eq:N:8} and the change of $\beta$ to $z^2\tau$ on its right hold with errors tending to zero for this choice. Take the upper limit and then let $J\to\infty$. We obtain

\begin{equation}
\int\psi_1(v)d\beta+\int\psi_1(v)d\eta=o(1),\qquad
                               s\to0,\qquad \|v\|_2\to0 .                 \label{eq:N:9}
\end{equation}

For the second integral use the primitive identity at one. For the scale use the $\beta$ mass of at least $3/4$ on $|a|\ge1/2$. 
For the norm conclusion define
\[
 F_0(x)=\int_0^x\min(1,|r|)\,dr
 =\begin{cases}\frac12 x|x|,& |x|\le1,\\
 \operatorname{sgn}(x)(|x|-\frac12),&|x|>1.
 \end{cases}
\]
Then $\|dF_0(v)\|_2^2=\int\psi_1(v)d\eta=o(1)$. Subtracting its volume mean $\bar F_0$, the difference converges to zero in $L^2(\omega)$ and $L^2(\tau)$ by Poincar\'e and \eqref{eq:H:T4}. The inverse satisfies the global modulus
$|F_0^{-1}(x)-F_0^{-1}(y)|\le C(|x-y|^{1/2}+|x-y|)$, by the square-root formula on $[-1/2,1/2]$ and the linear formula on its complement. Since both measures have unit mass, $v-F_0^{-1}(\bar F_0)$ tends to zero in the two $L^2$ norms. The zero $\tau$ mean forces $F_0^{-1}(\bar F_0)\to0$.

\end{proof}

\section{Mixed derivatives and amplitude masks}\label{sec:mixed}
The selected chain of Lemma~\ref{lem:selection} gives a conversion between intrinsic and ambient pairings. We also establish summable approximations on dyadic amplitude ranges. Section~\ref{sec:select} gives $s\to0$, $\sqrt s\|a\|_{2,\omega}\to0$, and

\begin{equation}
\|Z_f\|_2^2+D_f=2s\mathcal B(u,f)=o(s)
            \quad ((u,f)=(y,a),(a,b),(b,c_2)),
 \qquad s\|du\|_2^2=\langle u,f\rangle_\tau .                             \label{eq:C:4}
\end{equation}

\begin{proposition}[Mixed-derivative identity]\label{prop:mixed}
In the notation above,

\begin{equation}
\int A[da,\alpha]d\tau
                      =\tfrac12 s\int da\cdot\alpha\,d\omega+o(1)           \label{eq:C:5}
\end{equation}

whenever $\|A^{1/2}\alpha\|_{2,\tau}+\sqrt s(\|\alpha\|_2+\|d\alpha\|_2)\le C$ for a one-form, with exterior derivative.
\end{proposition}
\begin{proof}
To recall the dimension dependence, first put $db$ on the left. The divergence identity in \eqref{eq:corrected} gives $\|\rho A\,db\|_{H^{-1}(\omega)}=o(\sqrt s)$ by integration by parts in $s\,da$. Split $\alpha=du+\eta$ with $\eta$ co-closed. By Ricci one and Hodge theory $\sqrt s(\|du\|_2+\|\eta\|_{H^1})\le C$. Set $z=u-Pu=XPu$. Resolvent minimization bounds $\|z\|_{2,\tau}+\sqrt s\|dPu\|_2$. The divergence of $Z_z$ bounds $\|\rho A\,dz\|_{H^{-1}}\le C\sqrt s(1+\sqrt{\mathcal B(Pu,z)})$. Use

\[
0\le\mathcal B(z)+\mathcal B(Pu,z)\le E(u,z)
\]

by cross positivity and scalar spectral calculus. On the right, substitute $du=\alpha-\eta$. If $H=\mathcal B(z)+\mathcal B(Pu,z)$, the $L^2(\tau)$ bound on $z$ gives $E(z)\le H+C$. Hence the term paired with $\alpha$ is at most $C\sqrt{H+1}$ by intrinsic Cauchy--Schwarz, and the term paired with $\eta$ is at most $C(1+\sqrt H)$ by the negative-norm estimate and $\sqrt s\|\eta\|_{H^1}\le C$. Consequently $H\le C(1+\sqrt H)$, which implies a uniform bound on both nonnegative terms. Polarizing the corrected Hessian identity \eqref{eq:C:4} on $a,Pu$ gives $\mathcal B(b,Pu)+\mathcal B(a,z)=o(1)$, hence $\mathcal B(b,u)=o(1)$ by defect Cauchy--Schwarz. We use $Xa=b$, orthogonality of $\eta$ and then $\|b-a\|_{\mathcal E}=o(1)$ to get \eqref{eq:C:5}. All these estimates have numerical constants at bounded input norms.

\end{proof}

For a scalar $v$ write

\[
d\mu_v=|d_A v|^2d\tau+s|dv|^2d\omega,\qquad
                  \|v\|_*^2=\|v\|_{2,\tau}^2+\mu_v(S).
\]

\begin{lemma}[Clipping and positive majorant]\label{lem:clipping}
For each nonnegative $H$ in the form domain,

\begin{equation}
\mu_a\{|a|\le H\}\le C\|H\|_*+o(1)(1+\|H\|_*).                           \label{eq:C:6}
\end{equation}

Fix a positive majorant

\[
\mathfrak M=1+P(|a|+2|b|+|c_2|)+P^2|a|+P^3|a|.
\]

Then $|a|+|b|\le \mathfrak M$, $X \mathfrak M\ge-\mathfrak M$, $\|\mathfrak M\|_*\le C$. \end{lemma}
\begin{proof}
Testing the two equations of $a$ with its clipping between $-H,H$ proves the stated estimate. Indeed the cross gradient on the other set costs $C\sqrt{\mu_H(S)}$, and the variance and source terms cost $C\|H\|_{2,\tau}$. The intrinsic residual uses defect Cauchy--Schwarz. Equality level sets in the gradient identities use locality. This follows by $a=P(a+b)$, $b=P(b+c_2)$, positivity, the form contraction from \eqref{eq:C:4} and scalar spectral calculus. Absolute values and Lipschitz truncations used here can be smoothed at a fixed input or interpreted by the form chain rule.

\end{proof}

\begin{lemma}[Dyadic amplitude masks]\label{lem:masks}
We will use bounded responses on individual amplitude ranges and keep their total costs. For $M_l=2^l$, $l\in\mathbb Z$, take a smooth function $\chi$ valued in $[0,1]$, one on $[-1,1]$, zero outside $[-2,2]$, and put, for integers $j\ge2$,

\begin{equation}
z_{l,j}=a\,\chi(\log_2(|a|/M_l)/j),\qquad
         q_{l,j}=8XP^3 z_{l,j}/M_l=8(P^2-P^3)z_{l,j}/M_l,                         \label{eq:C:7}
\end{equation}

with value zero for the masked input at zero. For fixed $j$ the sums of squared $\mathcal E$ norms of $z_{l,j}$ and their responses by any fixed polynomial in $P$ are bounded by $C_j$. There is a stronger estimate

\begin{equation}
\limsup\sum_l\|M_l q_{l,j}-z_{l,j}\|_*^2+\limsup\sum_l M_l^2\mathcal B(q_{l,j})\le C/j .                   \label{eq:C:8}
\end{equation}

Here and below a limit with fixed auxiliary parameters takes the input limit first. The estimate holds for finite sublists and by exhaustion.

For fixed $j$, $|q_{l,j}|+|Xq_{l,j}|$ is uniformly bounded, $\sum_l|q_{l,j}|\le C_j$ pointwise, and the weighted sum of the single-weight input budgets for predecessors $8P^3z_{l,j}/M_l$ is at most $Cj$.
\end{lemma}
\begin{proof}
To prove \eqref{eq:C:8}, denote the masks at scalar $v\ne0$ by $\chi_l(v)$. Their squared sum is $O(j)$ and $\sum_l |v\chi_l'(v)|^2\le C/j$. By testing with $a\sum\chi_l^2$, we obtain

\[
\sum\mathcal B(z_{l,j})\le C/j+o_j(1),\qquad
    \sum\big(\langle z_{l,j},Xz_{l,j}\rangle_\tau-
                                  \|z_{l,j}\|_{2,\tau}^2\big)\le C/j+o_j(1).
\]

The gradient error in each formula is bounded by $C\mu_a(S)/j$. The centered means in the first cost at most $C/j$, since $\tau(a)=0$ lets us subtract $\chi_l(1)$ inside each mean and $\int |a||\log |a||d\tau\le C$. Moreover $\sum\|(2P-1)z_{l,j}\|_{2,\tau}^2\le C/j+o_j(1)$. Indeed expand with $1-4P+4P^2$, and in each symmetric Markov pairing replace the inner product of the masks by the average of the squared lengths at the two arguments. The error times $|v w|$ is bounded by $C j^{-1}|v w|(\log(|v|/|w|))^2\le C j^{-1}(v-w)^2$ with zero product interpreted directly. The replaced term tends to zero by $\|(2P-1)a\|_{2,\tau}=o(1)$. Thus

\[
\sum_l\left\langle z_{l,j},\frac{(X-1)^2}{1+X}z_{l,j}\right\rangle_\tau
                     \le C/j+o_j(1)
\]

using $(x-1)^2/(1+x)=x-1-2(x-1)/(1+x)$ and the same mask comparison for $2P-1$. Since $(1+x)|8x/(1+x)^3-1|^2\le C(x-1)^2/(1+x)$, this controls the mass and volume gradient of the errors. Contraction of $P$ and $1-P$ in the defect controls their intrinsic energies. This proves \eqref{eq:C:8}.

For each $j$, the $q_{l,j}$ are bounded with $Xq_{l,j}$, with bounds allowed to depend on $j$, and $\sum_l |q_{l,j}|\le C_j$ pointwise. Indeed before applying $P^2+P^3$, the normalized masks have bounded overlap and height at fixed $j$. These statements follow from positive resolvent comparison and Markov contraction. The predecessors are $8P^3 z_{l,j}/M_l$. The budgets $K_{l,j}$ of Section~\ref{sec:weight} sum with weights $M_l^2$ to at most $C j$ by form contraction and $s\int |df|^2=\langle f,Xf\rangle_\tau$ for each predecessor. This $C j$ bound also holds for $\sum_l M_l^2\|q_{l,j}\|_*^2$.

\end{proof}

\section{Angular and tensor identities}\label{sec:angle}
\subsection{Angles in two representations}\label{sub:angles}

Use a random unit tangent vector $\nu$ at each point whose conditional second moment is $B$. For instance normalize the nonzero columns of $B^{1/2}$ with probabilities their squared lengths. For a line $J=\nu\otimes\nu$ write $A_\nu=I-J$. Sample independently at the two endpoints, even at coincident endpoints. Define

\begin{equation}
\begin{aligned}
  I_t(F,G)&=\int \rho F\,P_t(\rho G)
                -\int \rho F B:Q_t(\rho G B),\\
  I_t(F)&=I_t(F,F),\qquad
  D_F=\int \rho^2 |F|^2(1-|B|^2).
 \end{aligned}                                                               \label{eq:A:4}
\end{equation}

For complex quadratic expressions use the real part with conjugation on the second argument. For nonnegative real inputs $I_t(F,G)$ is nonnegative. Under a heat rotation $g$ from $x$ to $y=gx$, the kernel relative to the endpoint laws has angular factor $1-(g\nu_x\cdot\nu_y)^2$. In particular $|I_t(F)|\le I_t(|F|)$. The constants in \eqref{eq:A:4} refer to probability volume.

A second representation uses the isometry $\Lambda_x v=x\wedge v/\sqrt n$ on the tangent space into the fixed Euclidean space of bivectors. Equivalently these are evaluations on all coordinate Killing fields divided by $\sqrt n$. Set $j_x=(\Lambda_x\nu_x)^{\otimes2}$, $L_x=I-j_x$ in this larger space. Write $\widehat I_t$ for \eqref{eq:A:4} with scalar heat in the bivector components and with the embedded normal projections. Thus the angle is $1-j_x:j_y$. \begin{lemma}[Rotation-to-bivector angle comparison]\label{lem:angle}
If $\|P_t\rho\|_\infty\le C\kappa/\sqrt t$ for $0<t\le r^2$, then

\begin{equation}
\widehat I_t(F,G)\le 2 I_t(F,G)+C\kappa\sqrt t
                   \|F\|_{2,\tau}\|G\|_{2,\tau}\qquad(F,G\ge0).           \label{eq:A:5}
\end{equation}

\end{lemma}
\begin{proof}
Indeed use the squared triangle inequality between $j_x,g j_x,j_y$. The extra kernel has both Schur bounds $C\kappa\sqrt t$. To see the first, for fixed unit vectors $v$ in the ambient space, let

\[
M(t)=\sup_{x,v}\big(\mathbb E[\rho(gx)|gv-v|^2]\big)^{1/2}.
\]

The coordinate rotation generator applied to a linear function has eigenvalue $-m/n$, so $\mathbb E|gv-v|^2\le Ct$. Splitting the rotation in two gives $M(t)\le C\sqrt\kappa\,t^{1/4}+M(t/2)$, using the stated heat density bound on the second half for the displacement in the first. Iterate, using smoothness at each fixed input at time zero. This bounds the changes of $x/\sqrt n,\nu_x$ and hence of $j_x$. For the reverse bound use the triangle through $g^{-1}j_y$ instead, or use the operator on the pair of angles as follows. The pointwise inequalities with $j_x$ and $j_y$ give the smaller of the two errors. This smaller kernel has the two desired Schur bounds by inversion. The minimum of the two pointwise errors gives the two Schur bounds by inversion of the rotation law.

\end{proof}

For a nonnegative $F$ the output of $P_t$ at $x$ on the measure $\rho F\,\mathbb E j$ is a matrix of trace $P_t(\rho F)(x)$. Its error at $j_x$ is

\[
e_t(F,j_x)=P_t(\rho F)(x)-j_x:P_t(\rho F\,\mathbb E j)(x).
\]

These definitions also apply to any fixed line of bivectors at the evaluation point.

\begin{lemma}[Killing decomposition and projected score]\label{lem:score}
For a differentiable scalar input $F$, the Killing-component decomposition is

\begin{equation}
\Lambda\,dP_v(\rho F)=P_v(\rho\Lambda A\,dF)+N_v(F).
                                                                            \label{eq:A:6}
\end{equation}

For any fixed bivector line $j_0$,

\begin{equation}
|(I-j_0)N_v(F)|^2
           \le e_v(|F|^2,j_0)\,[\,\partial_v p_v+p_v/(2v)\,].            \label{eq:A:7}
\end{equation}

\end{lemma}
\begin{proof}
Differentiation along each Killing direction commutes with scalar heat. In the distributional derivative of $\rho F$, split the kernel gradient using $I=A+B$. Integration by parts in the $A$ term uses stationarity and the skew-symmetry of the covariant derivative of the Killing field. The remaining vector is the negative integral of $F\Lambda_y\nu_y$ times the derivative of the kernel in direction $\nu_y$. The integral of the squared logarithmic derivative in that direction against the kernel and $\tau$ is bounded by the bracket in \eqref{eq:A:7}, by the round heat matrix inequality of \eqref{eq:H:T3} and $\int A:\nabla^2 K_v\,d\tau=0$. Cauchy--Schwarz proves \eqref{eq:A:7}. This argument differentiates only one normal direction per sample.

\end{proof}

The two endpoint representations are illustrated in Figure~\ref{fig:angle}.

\begin{figure}[htbp]
\centering
\resizebox{0.96\linewidth}{!}{\begin{tikzpicture}[>=Stealth, font=\small, line cap=round, line join=round]
  \begin{scope}[shift={(0,0)}]
    \node[font=\footnotesize\bfseries, text=slate] at (0,2.5) {(a) Tangent projection at $x$};
    
    \fill[slatefill, opacity=0.85] (-1.45,-0.45) -- (0.95,-0.45) -- (1.6,0.42) -- (-0.8,0.42) -- cycle;
    \draw[muted!80] (-1.45,-0.45) -- (0.95,-0.45) -- (1.6,0.42) -- (-0.8,0.42) -- cycle;
    \node[muted, font=\scriptsize] at (-1.0,-0.25) {$\nu_x^\perp$};
    \coordinate (X) at (0,0); \coordinate (NU) at (0,1.72);
    \coordinate (V) at (1.08,1.22); \coordinate (PV) at (1.08,0.0);
    \draw[muted!90] (0,0.2) -- (0.2,0.2) -- (0.2,0);
    \draw[muted, dashed] (V) -- (PV);
    \draw[muted!90] (1.08,0.18) -- (0.9,0.18) -- (0.9,0);
    \draw[->, slate, thick] (X) -- (NU) node[above] {$\nu_x$};
    \draw[->, muted!95, thick] (X) -- (V) node[above right=-1pt] {$v$};
    \draw[->, slate, thick] (X) -- (PV) node[right=2pt] {$A_{\nu_x} v$};
    \fill[black] (X) circle (1.8pt) node[below=4pt] {$x$};
    \node[font=\footnotesize] at (0,-1.52) {$J_x = \nu_x \otimes \nu_x,\quad A_{\nu_x} = I - J_x$};
  \end{scope}
  \draw[->, muted, thick] (2.25,0.65) -- (3.15,0.65) node[midway, above] {$g$};
  \begin{scope}[shift={(5.15,0)}]
    \node[font=\footnotesize\bfseries, text=slate] at (0,2.5) {(b) Rotational comparison};
    
    \draw[muted!75] (-1.35,0) -- (1.45,0);
    \node[muted, font=\scriptsize] at (1.35,-0.22) {$T_y S$};
    \coordinate (Y) at (-0.25,0); \coordinate (NUY) at (0.45,1.62); \coordinate (GNUX) at (1.22,0.92);
    \draw[->, slate, thick] (Y) -- (NUY) node[above] {$\nu_y$};
    \draw[->, terra, thick] (Y) -- (GNUX) node[right=1pt] {$g\nu_x$};
    \fill[black] (Y) circle (1.8pt) node[below left=2pt] {$y=gx$};
    \draw[terra] ($(Y)+(31:0.74)$) arc[start angle=31, end angle=66, radius=0.74];
    \node[terra] at ($(Y)+(48:1.0)$) {$\varphi$};
    \node[font=\footnotesize] at (0,-1.52) {$1 - (g\nu_x \cdot \nu_y)^2 = \sin^2\varphi$};
  \end{scope}
  \draw[->, muted, thick] (7.1,0.65) -- (8.0,0.65) node[midway, above] {$\Lambda$};
  \begin{scope}[shift={(10.15,0)}]
    \node[font=\footnotesize\bfseries, text=slate] at (0,2.5) {(c) Bivector space $\Lambda^2\mathbb{R}^{m+1}$};
    \draw[lightgray, rounded corners=4pt, fill=slatefill!40] (-1.5,-0.55) rectangle (1.65,2.0);
    \coordinate (O) at (-0.85,-0.15); \coordinate (LX) at (0.85,0.42); \coordinate (LY) at (0.3,1.52);
    \draw[->, terra, thick] (O) -- (LX) node[right=1pt, font=\footnotesize] {$\Lambda_x\nu_x$};
    \draw[->, slate, thick] (O) -- (LY) node[above=1pt, font=\footnotesize] {$\Lambda_y\nu_y$};
    \fill[black] (O) circle (1.6pt) node[below left=1pt, font=\scriptsize] {$0$};
    \draw[muted, dashed] (LX) -- (LY);
    \draw[terra] ($(O)+(18:0.7)$) arc[start angle=18, end angle=55, radius=0.7];
    \node[terra, font=\scriptsize] at ($(O)+(36:0.93)$) {$\widehat{\varphi}$};
    \node[font=\footnotesize] at (0,-1.52) {$1 - j_x : j_y = \sin^2\widehat{\varphi}$};
  \end{scope}
\end{tikzpicture}}
\caption{The sampled normal $\nu_x$, complementary projection, rotation $g$ and the two endpoint angles. Panel (c) compares unit bivectors in their common Euclidean space. The mean of the sampled line projector is $B$.}
\label{fig:angle}
\end{figure}

\subsection{Controlling an angular integral using a charge with a predecessor}

For any real input $G$ let

\[
D u_G=\rho G-\tau(G),\quad \omega(u_G)=0,\qquad
 Z_G=\nabla^2u_G+\rho G B,\quad
 \mathcal H_t(G)=\langle Z_G,(1-Q_t)Z_G\rangle .
\]

\begin{lemma}[Angular energy identity]\label{lem:angularidentity}
Use the same definitions componentwise on complex inputs. With the notation \eqref{eq:A:4}, for real $G$,

\begin{equation}
I_t(G)=D_G+\mathcal H_t(G)-2E(G,J_t(\rho G))
                 +\int G J_t(\rho G)\,d\tau-t\tau(G)^2 .                 \label{eq:A:12}
\end{equation}

\end{lemma}
\begin{proof}
In fact $\operatorname{div} Z_G=du_G-\rho A\,dG$. Write $f=\rho G$ and $\mu=\tau(G)$. By integrated Bochner and commutation, $\langle\nabla^2u_G,Q_t\nabla^2u_G\rangle=\langle f,P_tf\rangle-\mu^2-\langle du_G,dP_tu_G\rangle$. Since $\operatorname{div}(\rho A)=0$, the cross term $\langle\Pi_G,\nabla^2P_tu_G\rangle$ equals $-\langle f,P_tf\rangle+\mu^2+E(G,P_tu_G)$. The other cross term is equal by self-adjointness. Consequently $\langle Z_G,Q_t Z_G\rangle=-I_t(G)+\mu^2-\langle du_G,dP_tu_G\rangle+2E(G,P_tu_G)$. Subtract its value at time zero, use $I_0(G)=D_G$, and use $(1-P_t)u_G=J_t(\rho G)-t\tau(G)$. This gives \eqref{eq:A:12}, also with real Hermitian pairings for complex charges. In addition $\|du_G\|_2\le C\|G\|_{2,\tau}$ by the scale-one trace inequality and Poincaré.

\end{proof}

\begin{lemma}[Tensor energy duality]\label{lem:tensordual}
For smooth symmetric $W$, $\langle W,(1-Q_t)W\rangle$ is bounded by a numerical constant times the time-integrated curl and divergence energies of $Q_vW$ for $0<v<t/2$; equivalently their pairings can be tested against the dual fields in \eqref{eq:A:14}.\end{lemma}
\begin{proof}
For the tensor energy estimate, use $\mathcal C W$ with components $\nabla_i W_{jk}-\nabla_j W_{ik}$. On symmetric tensors

\[
\tfrac12\|\mathcal C W\|_2^2+\|\operatorname{div}W\|_2^2
         =\|\nabla W\|_2^2+(m/n)\|W-(\operatorname{tr}W)I/m\|_2^2.
\]

Integrate by parts and commute one pair of covariant derivatives. By \eqref{eq:T:T14} the right side controls at least half the Dirichlet form of rotation heat. Integrating the heat derivative of the squared norm through $t/2$ bounds $\langle W,(1-Q_t)W\rangle$ by a numerical multiple of the time integrals of the two squared norms on the left applied after heat. By duality one can therefore use pairings of $\operatorname{div}W,\mathcal C W$ with fields $Y$ satisfying

\begin{equation}
\|Y\|_2\le C\sqrt t,\qquad \|\nabla Y\|_2\le C .          \label{eq:A:14}
\end{equation}

Indeed the adjoint of $F\mapsto(Q_v F)_{0<v<t/2}$ integrates heat against a unit volume and time list. The first bound is Cauchy--Schwarz, and the second follows by the spectral theorem for the rotation generator, whose energy dominates the rough gradient by the same stabilizer calculation in each fixed tensor rank.

\end{proof}

\section{Localized positive heat weights}\label{sec:weight}

\subsection{Estimates for one positive weight}

We retain the smooth positive setting of Section~\ref{sec:ambient}, with $0<s\le1$.

\begin{proposition}[Moving scales for one positive weight]\label{prop:singleweight}
Let $q=Xy$. Suppose $|q|+|Xq|\le C$ and

\[
\|q\|_{2,\tau}^2+\|Xq\|_{2,\tau}^2+E(q)+E(Xq)+E(y)+s\int |dy|^2\le K .
\]

For every $0<\epsilon<1$, there is an $H^2$ function $u\le q$ with

\begin{equation}
\|q-u\|_{2,\tau}^2+\epsilon s\int |d(q-u)|^2+\epsilon E(u)
        +\epsilon^2\langle \mathscr L u,Xu\rangle_\tau\le C\epsilon K.              \label{eq:W:1}
\end{equation}

Here $C$ is numerical (in particular independent of $\epsilon$). Fix $b>0$. Take $p=4$, $a_0=96$, $\beta=48$, $\delta_0=1/12$, $\lambda=1/4$. Write

\[
W=(u-b)_+^p,\qquad \sigma=W\tau,\qquad
  \operatorname{av}(F(z))=\int_1^\infty a_0 z^{-a_0-1} F(z)dz.
\]

For nontrivial $q$, we construct a positive scalar $v_t$ from heat averages and set
$V_t=\int_0^t v_l\,dl/l$. The parameter $s$ enters the construction. At sufficiently small fixed times,

\begin{equation}
-\beta\le\partial_{\log t}\log v_t\le a_0,\qquad
 |d\log v_t|\le C/\sqrt t,\qquad |\Delta\log v_t|\le C/t.                 \label{eq:W:2}
\end{equation}

On $v_t\le c s t^{-\beta}$ the time derivative in \eqref{eq:W:2} is at least $\lambda$, and $v_t\asymp V_t$. Thus every fixed band in $v_t/s$ has bounded log-time length on these small times at each spatial point. A band in $V_t/s$ likewise lies inside an enlarged band in $v_t/s$.

For $0<c_0<C_0<\infty$ and $T>0$ sufficiently small, independent of $s$, put $\Omega_t=\{c_0s\le v_t\le C_0s\}$. Define both angles of Section~\ref{sec:angle} pointwise with the other endpoint weighted by $\sigma$.

\[
I_l(x)=P_l\sigma(x)-B(x):Q_l(\rho W B)(x).
\]

For $\widehat I_l(x)$ use the projections of sampled normal lines after the isometry $\Lambda_x v=x\wedge v/\sqrt n$, with scalar heat in the fixed bivector space. Then

\begin{equation}
\quad
   \int_0^T\int_{\Omega_t}
   \left(\frac{|d_A V_t|^2+|d_A v_t|^2}{s}
      +\operatorname{av}(I_{zt}+\widehat I_{zt})\right)d\sigma\,\frac{dt}t
        \ \le C s K .\quad                                             \label{eq:W:3}
\end{equation}

Constants after \eqref{eq:W:1} and the permitted upper time may depend on $b,\epsilon,c_0,C_0$ and the pointwise bound on $q,Xq$. They are independent of $n,s,K$ and the densities and ellipticity bounds. In particular a list of inputs may be used at the same times with summed budgets. Every integrated error carries the factor $s$.

For example, let $r_\alpha(x)$ be the square root of the time at which $v_t(x)=\alpha s$, $1\le\alpha\le2$, where that time is at most $T$. The crossing is unique in this range. We have $|dr_\alpha|\le C$. Also by \eqref{eq:W:2}, \eqref{eq:W:3} and changing variables,

\begin{equation}
\int_1^2\int_{\{r_\alpha^2\le T\}}
       |d_A\log r_\alpha|^2d\sigma\,d\alpha\le C K .                      \label{eq:W:4}
\end{equation}

In particular, \eqref{eq:W:4} controls the intrinsic gradient of $\log r_\alpha$ even at arbitrarily small radii, under the weighted measure $d\sigma=W\,d\tau$.

\end{proposition}
\begin{proof}
\proofsubsection{Construction of the obstacle weight}
The time cutoff $T_t=t^{1-\delta_0}$ is chosen with $96\delta_0=8<48(1-\delta_0)=44$ and $(96+48)\delta_0=12<18$. The first inequality protects the ceiling on the central band; the second places the cutoff transition beyond the range reached at the relevant enlarged heat times. The exponent $\lambda=1/4<3/8$ leaves a positive margin after time averaging. The following steps construct the obstacle weight, control the heat scale and its localized bands, establish the bilinear dual bounds, and close the log-time identity using the error estimates.

Put $\theta=\epsilon^2$, denote the intrinsic heat by $S_r=e^{-r\mathscr L}$ and set

\[
f=\theta^{-1}\int_\theta^{2\theta} S_r q\,dr,\qquad
 G_l=\int_0^\infty e^{-w}S_{\theta-2l+\theta w}|q|\,dw,\quad
                       0\le l\le U=\theta/32 .
\]

Then $|f|\le C G_l$, $\|G_l\|_\infty\le C$, $\|G_l\|_{2,\tau}^2\le K$ and

\[
\partial_lG_l=2 \mathscr L G_l,\qquad
           \mathscr L G_l=\theta^{-1}(S_{\theta-2l}|q|-G_l)\ge-G_l/\theta .
\]

The speed two leaves a positive part of this derivative available below. Furthermore $\|f-q\|_{2,\tau}^2\le 2\theta K$ by spectral calculus. The $X$ energy decreases under $S_r$, by differentiating and using the corrected Hessian identity. Therefore

\[
\langle X(f-q), f-q\rangle_\tau
     \le 2\langle Xq,q-f\rangle_\tau \le C\sqrt\theta K .
\]

Write $Y=1+\epsilon \mathscr L$, $Z=1+\epsilon X$. Solve

\[
\max(Yu-f,Zu-Zq)=0 .
\]

The solution exists in $H^2$ at each fixed input. In fact $\langle \mathscr L u,Xu\rangle_\tau\ge0$ by the corrected Hessian identity. Thus $\langle Yu,Zu\rangle_\tau$ controls $\|u\|_{2,\tau}^2+\epsilon E(u)+\epsilon s\int|du|^2$. It also controls a positive input-dependent multiple of $\|u\|_{H^2}^2$. In $\langle \mathscr L u,Xu\rangle_\tau=s\int (A:\nabla^2u)\Delta u$, integrate by parts twice to obtain the positive principal term $s\int A:(\nabla^2u)^2$ and errors bounded by $C_{\rm input}(\|du\|_2^2+\|du\|_2\|\nabla^2u\|_2)$ from coefficient derivatives and curvature, for each fixed smooth positive pair $(\rho,A)$ with $C_{\rm input}$ allowed to depend on that pair and on $n$. Use a small fraction of this estimate and cross positivity on the rest. $Y+Z$ has bounded inverse into $H^2$ by coercivity and individual elliptic regularity. By the squared norm difference, $(Y-Z)(Y+Z)^{-1}$ is a strict contraction on $L^2(\tau)$. Solve for $w=(Y+Z)u$ by contraction in

\[
w=f+Zq-|(Y-Z)(Y+Z)^{-1}w-f+Zq|.
\]

The upper bound $u\le q$ follows from $Z(u-q)\le0$ by the positive part test. On $\{u>b\}$ both $Xu,\mathscr L u$ are bounded above in terms of the given pointwise bounds and $\epsilon$. Multiplying the two residuals, which have zero product, gives

\[
\|u-q\|_Z^2+\epsilon E(u)+\epsilon^2\langle \mathscr L u,Xu\rangle_\tau
       =\epsilon E(u,Zq)+\langle f-q,Z(u-q)\rangle_\tau ,
\]

where $\|z\|_Z^2=\langle z,Zz\rangle_\tau$. Absorb by the preceding bounds to prove \eqref{eq:W:1}. On $\{u>b\}$ we have $\mathscr L u\le C G_l$. Hence

\[
0\le W\le C,\quad
 \int Wd\tau+\int |d_AW|^2/W\,d\tau+\|\mathscr L W\|_{1,\tau}\le C K,\qquad
 XW\le C W^{1-1/p},
\]

and

\begin{equation}
\mathscr L W\le (8l)^{-1}W+C l^{p-1}G_l^p-(1-1/p)|d_AW|^2/W.               \label{eq:W:5}
\end{equation}

For the mass and total variation use $\tau\{q>b\}\le C K$, the upper bound for $\mathscr L u$ and the zero integral of $\mathscr L W$. Divisions on zero sets of nonnegative weights mean zero. The function $r\mapsto(r-b)_+^4$ is locally $C^{3,1}$, with its first three derivatives vanishing at $b$. Since $u\le q$ is bounded above, the scalar cutoff $F$ has bounded first and second derivatives on the range of $u$. The weak second derivative chain rule gives $W=F(u)\in W^{2,1}\cap H^1$, with Hessian $F''(u)du\otimes du+F'(u)\nabla^2u$. The first term is integrable and the second is square-integrable; in particular there is no singular boundary term on the contact surface. Weak derivative identities below can be tested against smooth functions at each fixed input. The bounds needed for the resulting pairings are given before they are used.

\proofsubsection{Heat estimates and a large-time cutoff}\label{sub:single-heat}

Set $R_l=C_* l^p G_l^p$ for $0<l\le U$. For $F=W+R_l$ write $H_l=P_l(\rho F)$, $w_l=l H_l$, and let $K_l(x,y)$ be the scalar heat kernel. The round matrix inequality $\nabla_y^2\log K_l\ge-I/(2l)$ from \eqref{eq:H:T3} and stationarity give

\begin{equation}
\begin{aligned}
 &N_l(x)=\int K_l(x,y) F(y)
                   B(y)[d_y\log K_l,d_y\log K_l]\,d\tau(y),\\
 &N_l+c P_l\!\left(\rho (|d_AW|^2/W+|d_A R_l|^2/R_l+\partial_l R_l)\right)\\
       &\le \partial_l H_l+(1-\lambda)H_l/l .                            
 \end{aligned}\label{eq:W:6}
\end{equation}

Indeed the term from the $A$ Hessian and the changing weight is $P_l(\rho(\partial_l R_l-\mathscr L F))$. We have

\[
\partial_l R_l= pR_l/l+2p C_*l^pG_l^{p-1}\mathscr L G_l\ge0,\qquad
 \partial_l R_l-\mathscr L R_l=\tfrac12\partial_l R_l+pR_l/(2l)
                                      +(1-1/p)|d_A R_l|^2/R_l .
\]

Choose $C_*$ large enough for \eqref{eq:W:5}. Separately $H_l^R=P_l(\rho R_l)$ satisfies $l\partial_l H_l^R\ge (p-1/2-p l/\theta)H_l^R$ and \eqref{eq:W:6} without $W$, with its own normal score. In particular $H_l^R/l^2$ is increasing. \eqref{eq:A:6} in the fixed Killing components, Cauchy--Schwarz and $\Delta H_l=\partial_l H_l-P_l(\rho\partial_l R_l)$ give

\[
\dot w_l\ge\lambda w_l,\qquad
 l\big(|dw_l|^2/w_l+|\Delta w_l|\big)
                         \le C(\dot w_l+w_l),
\]

with dots denoting differentiation in the logarithm of the indicated time. The same estimates hold for $l H_l^R$.

Choose a smooth nondecreasing concave $\vartheta$ on the nonnegative half-line, equal to the identity up to $1/2$ and one from $2$ onward. Put

\[
c_l=s l^{-\beta},\qquad
   m_l=c_l\vartheta(w_l/c_l)\quad(0<l\le U),\qquad
   m_l=c_l\quad(l>U),\qquad v_t=\operatorname{av}m_{zt}.
\]

Then $\dot m_l\ge-\beta m_l$ with a possible positive jump at $U$. On $l<U$,

\[
l\big(|dm_l|^2/m_l+|\Delta m_l|\big)\le C(\dot m_l+C m_l)
\]

for the gradient term, and for the Laplacian with the extra summand
$C\mathbf1_{1/2<w_l/c_l<2}(\dot w_l+\beta w_l)$. More precisely the gradient term uses $\vartheta'^2 w_l/m_l\le C\vartheta'$ and $\dot m_l+\beta m_l=\vartheta'(\dot w_l+\beta w_l)$. For the second derivative term bound $\vartheta''$ by a constant on the transition. The extra summand integrates with weight $a_0(t/l)^{a_0} dl/l$ for $l\ge t$ to at most $C v_t$. We use $c_l\,\partial_{\log l}\min(2,w_l/c_l)$ instead, integrate by parts, and use $c_l\min(2,w_l/c_l)\le C m_l$. Since $\dot v_t=a_0(v_t-m_t)$ for $t<U$, averaging gives \eqref{eq:W:2}.

For $t<U/2$, $v_t\ge c\min(w_t,c_t)$ by $1\le z\le2$. If $v_t\le c' c_t$ for sufficiently small $c'$, then $w_t=m_t$. In this case $m_{zt}\ge z^{\lambda'}w_t$ for $1\le z\le2$, with some $\lambda'>\lambda$, since the derivation of \eqref{eq:W:6} gives $\dot w\ge(3/8)w$ and the ceiling is large enough on this interval. Consequently $v_t\ge a_0 w_t/(a_0-\lambda)$ by integration on $[1,2]$, proving $\dot v_t\ge\lambda v_t$. The averaging law gives $v_t\le\operatorname{av}(c_{zt})=a_0 c_t/(a_0+\beta)<c_t$. The same smallness condition holds at all earlier times since $v_l/c_l$ is nondecreasing. Thus $v_t/a_0\le V_t\le v_t/\lambda$ here. At all other times $V_t\ge v_t/a_0$. For $v_t\le c' c_t$,

\begin{equation}
P_l\sigma\le C(v_t/t)(t/l)^{1-\lambda}\qquad (0<l\le t).         \label{eq:W:7}
\end{equation}

On any fixed central band in $v_t/s$, if $T$ is sufficiently small then

\[
m_l=w_l,\quad v_l\le c' c_l
                  \qquad (0<l\le 2T_t),\qquad T_t=t^{1-\delta_0}.
\]

Use $v_l/v_t\le (l/t)^{a_0}$ for $l\ge t$ and $a_0\delta_0<\beta(1-\delta_0)$. We will use the exact linear heat identities only up to $T_t$. In particular

\[
b_t=\dot v_t-\lambda v_t\ge
              \operatorname{av}_{zt\le T_t} (zt)^2 N_{zt} .
\]

Subscripts on averages mean restriction without renormalizing. Indeed the part beyond $T_t$ in the identity for $\dot v_t-\lambda v_t$ is $(t/T_t)^{a_0}(\dot v_{T_t}-\lambda v_{T_t})\ge0$, by splitting the derivative of $m$ at this point after differentiation.

\begin{figure}[htbp]
\centering

\begin{tikzpicture}[>=Stealth,font=\small,line cap=round,line join=round]
\fill[slatefill] (0,.85) rectangle (9.0,1.55);
\foreach \y in {.45,.85,1.55,2.05,2.55} {\draw[lightgray,thin] (0,\y)--(9.0,\y);}
\draw[terra,thick] (0,5.1)--(9.0,3.9);
\node[terra,above] at (5.5,4.48) {Ceiling $c_t/s=t^{-\beta}$};
\draw[muted,dashed,thick] (0,3.5)--(9.0,3.05);
\node[muted,above] at (6.4,3.32) {$\zeta_t$ transition: $v_t/s\asymp t^{-18}$};
\draw[slate,very thick] plot[smooth] coordinates {(.25,.2)(1.4,.42)(2.5,.85)(3.6,1.55)(4.9,2.05)(6.4,2.22)(7.8,2.45)(8.6,2.7)};
\node[slate,anchor=west] at (.15,1.18) {Central $B_*(t)$};
\node[slate,anchor=west,font=\scriptsize] at (3.1,.60) {On the unsaturated band: $\lambda\le\partial_{\log t}\log v_t\le a_0$};
\node[slate,anchor=east,font=\scriptsize] at (8.7,2.2) {$\log_2(v_t/s)$};
\draw[<->,terra] (1.65,1.57)--(1.65,3.40);
\node[terra,align=left,font=\scriptsize,anchor=west] at (1.75,2.62) {Separated bands:\\Gaussian decay $e^{-c d_j(z)^2}$};
\draw[->,muted] (0,0)--(9.45,0) node[right] {$\log t$};
\draw[->,muted] (0,0)--(0,5.35) node[above] {$\log_2(\mathrm{scale}/s)$};
\node[below,muted] at (9,0) {$\log T$};
\end{tikzpicture}

\caption{Schematic ordering of the central bands, distant truncation transition and ceiling. The auxiliary function $m_t$ saturates at $c_t$; its averaged scale $v_t$ stays under that ceiling. Spatial separation of the levels yields the off-band Gaussian factor, rather than a bound on all heat paths.}
\label{fig:scalebands}
\end{figure}
\proofsubsection{Localization estimates}
The band ordering used here is shown in Figure~\ref{fig:scalebands}.\label{sub:single-local}

Use dyadic sets $B_j(t)=\{2^j\le v_t/s<2^{j+1}\}$, their enlargements by a fixed number of adjacent bands, and a central region $B_*(t)$ consisting of a fixed finite interval of bands about zero. These constants can be enlarged finitely often. For every fixed $x,j$, the set of log times belonging to an enlarged band has length at most $C$ by \eqref{eq:W:2} where $v_t\le c' c_t$. Elsewhere use $c' c_t<v_t\le c_t$, and $c_t=s t^{-\beta}$.

For $\sigma_*=\mathbf1_{B_*}\sigma$ and $x\in B_j$, the following bounds hold, with $d_j(z)=(|j|-C-(a_0+\beta)\log_2(1+z))_+$:

\begin{equation}
\begin{aligned}
    P_l\sigma_*(x)&\le C(s/t)(t/l)^{1-\lambda} e^{-c j^2},
                                                    &&0<l\le t,\\
    P_l\sigma_*(x)&\le C(s/t)\exp(-c d_j(l/t)^2), &&t\le l\le U/2.
 \end{aligned}                                                       \label{eq:W:8}
\end{equation}

Indeed $g=\log(v_t/s)$ has $|dg|^2+|\Delta g|\le C/t$. Along a heat displacement of time $h\le t$, the tail of $|g-g(x)|$ above $B\ge1$ is bounded by $C\exp(-c B^2 t/h)$. This follows by applying the maximum principle to the exponentials of $\pm r g$, whose Laplacians are bounded above by $C(r+r^2)/t$ times themselves, and optimizing in $r$. First obtain a uniform bound for $M(l)=\|P_l\sigma_*\|_\infty$, $0<l\le t$. On a fixed large enlargement of $B_*$ use \eqref{eq:W:7}. Outside a further enlargement at log level distance $B$, split into all the intervals ending at $l(1-2^{-k})$, $k\ge1$. Some increment must exceed $c B 2^{-k/4}$. Its probability is at most $C\exp(-c' B^2 2^{k/2}t/l)$ by the same exponential bounds, which apply when the threshold is at least a large constant times the interval length divided by $t$. Multiply by $M(l2^{-k})$ for the remaining time. This proves

\[
\sup_{0<l\le t}(l/t)^{1-\lambda} M(l)
   \le C_B s/t+
      \left(C\sum_{k\ge1} 2^{k(1-\lambda)} e^{-c' B^2 2^{k/2}}\right)
                        \sup_{0<l\le t}(l/t)^{1-\lambda} M(l) .
\]

Use finiteness at the fixed input and take $B$ large. The same increment argument with $B$ comparable to $|j|$ now gives the first bound of \eqref{eq:W:8}. These path arguments also follow using just finitely many transitions and then taking the limit by continuity of heat paths and boundedness of the terminal weight at the fixed input. For the second bound write $P_l=P_{l-t}P_t$ and use the first bound. Apply the displacement tail on the first part to $\log v_l$, whose change from $\log v_t$ lies in $[-\beta\log(l/t),a_0\log(l/t)]$ at both ends. The uniform bound without the exponential holds also for $l>U/2$ by contraction.

Write $J_t^*=\operatorname{av} J_{zt}$, $J_h=\int_0^h P_l\,dl$. Integrating \eqref{eq:W:8} gives

\begin{equation}
\int_0^T J_t^*\sigma_*(x)\,\frac{dt}t\le C s .                 \label{eq:W:9}
\end{equation}

Indeed for fixed $z$ integration in $l\le zt$, up to $U/2$, costs $C s z\exp(-c d_j(z)^2)$, and at fixed $x$ summing over $j$ costs $C(1+\log z)$. For larger $l$ use the uniform bound and $zt>U/2$, with integrable cost $C s z(1+\log_+ (2z/U))$ after time integration. The same reasoning for the endpoint $zt P_{zt}$ gives \eqref{eq:W:9} with this operator averaged in place of $J_t^*$. Shifting the central band by $j$ and replacing $s$ by $2^j s$ works at times where its fixed enlargement stays below $c' c_t$. Thus for $2^j\le t^{-\beta/2}$, shrinking $T$ for the fixed enlargements,

\begin{equation}
\int_{B_j}|F|^2d\sigma\le C 2^j s
                     \int (|\nabla F|^2+t^{-1}|F|^2)d\omega.             \label{eq:W:10}
\end{equation}

Indeed the contribution of a difference at time $h\le t$ costs at most $C\sqrt{2^j s}(h/t)^{\lambda/2}\|\nabla F\|_2$ in the trace norm.

We will use one replacement estimate for the angles. For each $\eta>0$ and any $0\le h_t\le C\,\mathbf1_{B_*}$,

\begin{equation}
\int_0^T\int h_t\,\operatorname{av}\widehat I_{zt}\,d\sigma\frac{dt}t
 \le (1+\eta)\int_0^T\int h_t\,\operatorname{av} I_{zt}\,d\sigma\frac{dt}t
                       + C_\eta s K.                                 \label{eq:W:11}
\end{equation}

Use the triangle inequality for the projections, with the rotation moving the line from the unrestricted endpoint. For a fixed unit ambient vector $v$ there and a heat rotation $R$ of length of time $l$, the error uses $|Rv-v|^2$ for that vector and for the normalized position. The fourth moment of the displacement is at most $C l^2$ without conditioning, by applying the generator to $|Rv-v|^2$ and its square (the first has bounded generator and squared gradient at most $C|Rv-v|^2$). With weight $\rho W\mathbf1_{B_*}$ at the terminal point, the fourth moment is at most

\[
C l^2 \frac{s}{t}\max(1,(t/l)^{1-\lambda}).
\]

Split into successive halves as in \eqref{eq:W:8} and apply the unconditioned fourth moment to each increment with the remaining density bounded by \eqref{eq:W:8}. Minkowski's inequality sums the fourth roots, converging because $1-\lambda<2$. The same estimate applies to the projection of the bivector line using the two displacements. Thus by Cauchy--Schwarz with \eqref{eq:W:8} at $l=zt$ the second-moment cost is at most $C sz\exp(-c d_j(z)^2)$ on the original band $j$. Here we use $zt\le U/2$. For larger times both angles cost at most $C(s/t) K$ after spatial integration, with $z$ mass at most $C t^a$. Sum as in \eqref{eq:W:9} and integrate in the unrestricted law $\sigma$. This proves \eqref{eq:W:11}.

\proofsubsection{Bilinear heat bounds for localized sources}

Set

\[
\|F\|_{1,t}^2=\|\nabla F\|_2^2+t^{-1}\|F\|_2^2
\]

and use its volume dual norm $\|\cdot\|_{-1,t}$. For tensor distributions of the same fixed rank supported respectively on an enlarged $B_j$ and $B_*$, the operator
$\int_0^{zt} Q_l\,dl$ in this pairing costs at most

\begin{equation}
C(1+z)e^{-c d_j(z)^2}                             \label{eq:W:12}
\end{equation}

times the two dual norms, for $1\le z\le t^{-\delta_0}$. The operator $zt Q_{zt}$ has the same bound.

To prove the localized heat bound, observe that the generator $D_Q$ of $Q_l=e^{-lD_Q}$ is the rough nonnegative Laplacian plus a nonnegative parallel endomorphism with norm at most a constant depending only on rank. In a geodesic frame the rotation directions moving the base point give the rough Laplacian, while the stabilizer contributes the sum of squares of simultaneous infinitesimal rotations on the slots divided by $n$. The latter is nonnegative in the nonnegative generator and bounded by the rank squared using Cauchy--Schwarz and the one-slot value $(m-1)/n=1$. Thus $\|(D_Q+1/t)^{1/2}\cdot\|$ is uniformly equivalent to $\|\cdot\|_{1,t}$. The spectral theorem proves the estimate without the exponential.

The wave $\cos(l\sqrt{D_Q})$ propagates at speed at most one: the nonnegative parallel endomorphism contributes only potential energy and does not change the principal symbol. Indeed the energy density for $F_{ll}+D_QF=0$ is half the sum of the squared time derivative, squared gradient and the nonnegative zero-order quadratic term. Its derivative is the divergence of the flux $\langle F_l,\nabla F\rangle$, whose norm is bounded by the density. Integration on shrinking distance neighborhoods proves the support claim for smooth data, then by approximation for the pairing. By the spatial Lipschitz bound on $\log v_{(1+z)t}$ the two supports are separated by at least $c\sqrt{zt}\, d_j(z)$ (the change in $\log_2 v$ is between $-\beta\log_2(1+z)$ and $a\log_2(1+z)$ at each endpoint). For $d_j(z)$ large use

\[
Q_l=\int_{\mathbb R}(4\pi l)^{-1/2}
                        e^{-w^2/(4l)}\cos(w\sqrt{D_Q})\,dw .
\]

Introducing a smooth cutoff vanishing within one quarter of the separation distance and equal to one beyond half that distance leaves the pairing unchanged for separated smooth tests; approximation extends the bound to the dual spaces. The scalar multiplier is bounded by $C e^{-c zt d_j(z)^2/l}$, and the multiplier times the spectral variable of $D_Q$ is bounded by $C l^{-1}$ times the same expression by two integrations by parts. Integrate $l$ up to $zt$ or take $zt$ times the endpoint. This proves \eqref{eq:W:12}.

Use $h=h(V_t/s)$ for a nonnegative smooth square of a bump supported on a compact subinterval of $(0,\infty)$. Below $h'$ means derivative of that bump square in its dimensionless argument. We write

\[
G=W h,\quad R_F=\rho A dF,\quad \Pi_F=\rho F B,\qquad
  (\mathcal C H)_{ijk}=\nabla_i H_{jk}-\nabla_j H_{ik}.
\]

Define

\[
\mathcal D_j(t)=\int_{B_j^+}(|Z_q|^2+s^2 t |dy|^2)d\omega
      +s\int_{B_j^+}(|d_AW|^2/W+|d_A q|^2)d\tau,\qquad
                   Z_q=s\nabla^2 y+\rho q B .
\]

For $*$ use a sufficiently enlarged union of central bands in this definition. By the corrected Hessian identity,

\[
\|Z_q\|_2^2+\int\rho^2 q^2(1-|B|^2)d\omega
                                      \le 2s E(y,q).
\]

Thus $\int_0^T\mathcal D_j(t)d\log t\le C s K$ uniformly in $j$. For $2^j\le t^{-\beta/2}$, the sources $R_W,\mathcal C\Pi_W$ multiplied by a smooth partition in $\log_2(v_t/s)$ on the enlarged bands have squared dual norms at most $C(1+2^j)\mathcal D_j(t)$. For $R_G,\mathcal C\Pi_G$ the squared dual norm is at most

\begin{equation}
C\mathcal D_*(t)+C s\int |d_A h|^2d\sigma.             \label{eq:W:13}
\end{equation}

These same estimates hold for $R_W$ in the Killing components, by \eqref{eq:W:10} on scalar lengths.

For the check, use $\xi=W/q$, set to zero away from $q\ge b$, so $|\xi|\le C W$. For $W$,

\begin{equation}
\mathcal C\Pi_W=\mathcal C(\xi Z_q)-d\xi\wedge Z_q+
        \rho\,\mathbb E_\nu[(A_\nu dW-\xi A_\nu dq)\wedge J_\nu]
                             -s\xi\,\mathcal C\nabla^2y.                 \label{eq:W:14}
\end{equation}

Here $J_\nu=\nu\otimes\nu$ has mean $B$, $A_\nu=I-J_\nu$, and the wedge antisymmetrizes the first two slots. This follows by differentiating the product and using $J_\nu dq\wedge J_\nu=0$. We use $G,\xi h$ for the second version. The curvature term has length at most $C s |dy|$. The terms with $\rho$ and the fields $R_F$ satisfy the stated bounds by \eqref{eq:W:10} and Cauchy--Schwarz. The first term in \eqref{eq:W:14} is tested by integration by parts, using also the gradient of the band cutoff, bounded by $C/\sqrt t$.

For the term with $d\xi$ on a test $F$ restricted to the enlarged band,

\begin{equation}
\int |d\xi|^2 |F|^2\le C(1+2^j)\|F\|_{1,t}^2 .        \label{eq:W:15}
\end{equation}

Indeed test $XW\le C$ with $W|F|^2$, then the equation of $q$ with $W^2 q |F|^2$, absorbing the products and using \eqref{eq:W:10}. These tests use only the upper bound for $XW$.

To add $h$ at the central end, first note that

\[
V_t=\int_0^\infty k_t(l)m_l\,\frac{dl}l,\qquad
     k_t(l)=\min(1,(t/l)^{a_0}).
\]

On any fixed central enlargement we have $-\Delta V_t\le\rho W+C v_t/t$. On $0<l<t$ use $m_l=lH_l$ and $\Delta H_l=\partial_l H_l-P_l(\rho\partial_l R_l)$. The integral of $P_l(\rho\partial_l R_l)$ is bounded by $C H_t^R$ by the separate version of \eqref{eq:W:6} for $R_l$ and the growth of $H_l^R/l^2$. For $l\ge t$ use the integrated Laplacian estimate for $m_l$ in Section~\ref{sub:single-heat} with the extra factor $1/l\le1/t$. All inequalities involving this potential hold in distributions on those enlargements, also by first integrating from a positive lower time and taking the limit. Test the resulting upper bound after division by $s$ with $(V_t/s)|F|^2$ localized to a central enlargement, where $V_t/s$ is bounded. We use \eqref{eq:W:10}, absorb, and use a further central cutoff with derivative bounded by $C/\sqrt t$. This proves \eqref{eq:W:15} for $dh$ on the central region and completes \eqref{eq:W:13}.

To stay within the range of \eqref{eq:W:10}, fix a nonnegative smooth cutoff $\zeta_t$ equal to one on $v_t/s\le t^{-18}$, zero on $v_t/s\ge 2t^{-18}$, with $|d\zeta_t|\le C/\sqrt t$. We use $W'=W\zeta_t$. In applications of \eqref{eq:W:12} the second end will be $W'$. Its squared dual costs are bounded as for $W$ with the extra term

\[
C 2^j s t^{-1}\sigma(B_j^+)
\]

on the transition bands, from $W d\zeta_t$ in both $R_{W'}$ and the curl. This follows from \eqref{eq:W:10}, and the derivative of the cutoff on a distribution test is allowed in \eqref{eq:W:14}.

Put $\mathcal J_t=\int_0^{T_t} k_t(l) P_l\,dl=\operatorname{av} J_{\min(zt,T_t)}$. Its tensor analogue with $Q_l$ is denoted by $\mathcal J^Q_t$. Then

\begin{equation}
\begin{aligned}
  &\int_0^T\left(|\langle R_G,\mathcal J^Q_t R_{W'}\rangle|
          +|\langle\mathcal C\Pi_G,\mathcal J^Q_t\mathcal C\Pi_{W'}\rangle|\right)
                                                                    \frac{dt}t\\
  &\hspace{20mm}\le C\sqrt{sK}
       \left(sK+s\int_0^T\int |d_A h|^2d\sigma\,\frac{dt}t\right)^{1/2}.
 \end{aligned}\label{eq:W:16}
\end{equation}

For the original costs use \eqref{eq:W:12} and Cauchy--Schwarz in log time. The $j$ sum with factor $(1+2^j)^{1/2}$ costs at most $C(1+\log(1+z))(1+z)^{(a_0+\beta)/2}$ apart from the factor $1+z$, integrable in the average. For the transition bands the exponential in \eqref{eq:W:12} is at most $C_N t^N$ for every fixed $N$, since $(a_0+\beta)\delta_0=12<18$ and $z$ in that bound can be capped at $t^{-\delta_0}$. This absorbs the extra cost. The bound \eqref{eq:W:16} is independent of the number of active dyadic scales.

Two further consequences of \eqref{eq:W:8} will be useful. On $v_t/s\ge t^{-18}$, for $J=\mathcal J_t(\rho G)$,

\[
|J|+\sqrt t |dJ|\le C_N s t^N .
\]

Indeed the first estimate of \eqref{eq:W:8} has the stronger exponential $e^{-c j^2 t/l}$ for large $|j|$ by its proof. For $t\le l\le T_t$ again use $12<18$. The gradient follows from the scalar heat variance inequality
$|dP_l(\rho G)|^2\le C l^{-1}\|P_{l/2}\sigma_*\|_\infty P_l\sigma_*$, using $0\le G\le C W\mathbf1_{B_*}$. The exponential for $l<t$ makes the bound integrable at zero. Consequently

\begin{equation}
\int_0^T |E(W',\mathcal J_t(\rho G))|\,\frac{dt}t\le C s K.            \label{eq:W:17}
\end{equation}

Test $\mathscr L W$ against $\zeta_t J$ and use \eqref{eq:W:9}, the total variation of $\mathscr L W$ and positivity to bound that term. The products with $d\zeta_t$ cost at most $C_N s t^{N-1} K$ at each time by the last bound and $\int |d_AW|d\tau\le C K$.

\proofsubsection{The time identity}\label{sub:single-time}

Include the sample of the normal at $x$ in the law $\sigma$. Set $\jmath=(\Lambda_x\nu_x)^{\otimes2}$ and

\[
M_t=(I-\jmath)\Lambda_x d V_t .
\]

In $\dot M_t$ keep only the normal-score component contributed by $W$ for $l=zt\le T_t$, from \eqref{eq:A:6}. Denote the remaining vector by $e_t$. We have

\begin{equation}
|\dot M_t|^2\le I^+ b_t',\qquad
   I^+=\operatorname{av}_{zt\le T_t}\widehat I_{zt}(x,\jmath)
                       +2 |e_t|^2/(\lambda v_t),\qquad
   b_t'=\dot v_t-\lambda v_t/2.                                         \label{eq:W:18}
\end{equation}

Here the angle uses the given sampled line at $x$. This holds on any fixed central enlargement. For the normal score use Cauchy--Schwarz first at each time with the squared projection error and $N_l$ in \eqref{eq:W:6}, then in the average with the factor $zt$ on the score. The resulting second factor in squared norm is at most $b_t$ by Section~\ref{sub:single-heat}. For the error add $\lambda v_t/2$ to this factor.

We record the bounds for the error and the scalar potential, proved below:

\begin{equation}
\int_0^T\int_{B_*}
        (|e_t|^2+|dV_t-d\mathcal J_t(\rho W')|^2)\,d\sigma\,\frac{dt}t
                                                     \le C s^2 K .         \label{eq:W:18a}
\end{equation}

On the support of $h$, write $b'=b_t'$ and use the identity

\begin{equation}
h I^+ + (h'/s)|M_t|^2 =
 h(I^+-|\dot M_t|^2/b')+\frac h{b'}|\dot M_t-b'M_t/v_t|^2
              +\partial_{\log t}\left(h |M_t|^2/v_t\right)
              +\tfrac{\lambda}{2} h |M_t|^2/v_t .                         \label{eq:W:19}
\end{equation}

Expanding the square proves the identity, using $\dot V_t=v_t$. Since $0<b_t'\le a_0 v_t$ here, after integration the right side bounds from below a fixed positive multiple of

\[
\mathcal A=\int_0^T\int h(I^++|M_t|^2/v_t)d\sigma\,\frac{dt}t .
\]

In fact $|\dot M_t|^2/b_t'\le 2|\dot M_t-b_t' M_t/v_t|^2/b_t'+2a_0|M_t|^2/v_t$, and the boundary term has favorable sign. At each fixed smooth input $h$ vanishes for small times. All expressions are finite before absorption.

We compare the left side with a differentiated angular identity. Write $f_F=\rho F$. For fixed $G,W$ set $\mathcal I_l(G,W)=\int G I_l d\tau$. Its exact derivative is

\begin{equation}
\begin{aligned}
 \mathcal I'_l(G,W)={}&
    \tfrac12\langle\mathcal C\Pi_G,Q_l\mathcal C\Pi_W\rangle+
                    \langle R_G,Q_l R_W\rangle\\
 &- E(G,P_l f_W)-E(W,P_l f_G)\\
 &+\frac mn\left(\langle\Pi_G,Q_l\Pi_W\rangle-
                            \langle f_G,P_l f_W\rangle/m\right),
                    \qquad m=n+1 .                                      
 \end{aligned}\label{eq:W:20}
\end{equation}

Indeed the rotation energy on symmetric two-tensors is the sum of half the squared curl, the squared divergence and $m/n$ times the squared trace-free part by the tensor energy calculation. We use $\operatorname{div}\Pi_F=df_F-R_F$ and commute the heat. 

Use $G=W h(V_t/s)$ and replace $W$ in the second slot by $W'$. Integrate \eqref{eq:W:20} to $\min(zt,T_t)$, then average and integrate in $dt/t$. The initial term costs at most $C s K$ since $W^2\le C q^2$, the active log times have bounded length pointwise and the $Z_q$ identity bounds the initial defect. The curvature term costs at most $C s K$ since $\mathcal J_t f_{W'}\le V_t\le C s$ on the support. The second mixed term uses \eqref{eq:W:17}. Since $|h'|^2\le C h$ and $M_t$ is the full projected derivative,

\[
s\int_0^T\int |d_A h|^2d\sigma\,\frac{dt}t\le C\mathcal A .
\]

Thus \eqref{eq:W:16} costs $C\sqrt{sK}(\mathcal A+sK)^{1/2}$. In $E(G,\mathcal J_t f_{W'})$ the term from $h dW$ has the same bound by \eqref{eq:W:18a}, the bounded length of the log-time range of $h$ and the weighted derivative bound on $W$. The remaining part from $W dh$ gives

\[
\int_0^T\int (h'/s)|M_t|^2d\sigma\,\frac{dt}t
\]

up to errors of that same size by \eqref{eq:W:18a}, taking the same normal at $x$ for both derivatives and using $|h'|\le C\sqrt h$.

The averaged angle on the left of the integrated \eqref{eq:W:20} is nonnegative. At cost $C s K$ after integration we may use the full average of $I_{zt}$ against $h\,d\sigma$. For $zt>T_t$ both the removed and added terms cost at most $C K(s/t)t^{a_0\delta_0}$ at each outer time by \eqref{eq:W:8}. For the omission of $W-W'$ when $zt\le T_t$, use \eqref{eq:W:8} with the exponential on the high bands, as for \eqref{eq:W:17}, by changing endpoints. Using \eqref{eq:W:11}, \eqref{eq:W:18a} and \eqref{eq:W:19} we now have

\[
c\mathcal A\le \eta\mathcal A+C_\eta s K+
                     C\sqrt{sK}(\mathcal A+sK)^{1/2}.
\]

Choose $\eta<c/2$ and absorb. The same argument with a larger bump equal to one on the support bounds the absolute integral of the $h'$ term by $C s K$. Thus \eqref{eq:W:20} also controls the original rotation angle, and the omitted part of the full bivector angle uses the tail estimate just given. Take $h$ one on $\Omega_t$ using Section~\ref{sub:single-heat}. The two gradients in \eqref{eq:W:3} are covered by the resulting bounds on $M_t$ and by \eqref{eq:W:18}.

\proofsubsection{Error estimates for the time identity}

All pointwise estimates below refer to the central enlargement. For a nonnegative source $\rho H$ of total mass $M$, \eqref{eq:W:8} gives

\begin{equation}
\int_{B_*} P_l(\rho H)\,d\sigma
        \le C M (s/t)\max(1,(t/l)^{1-\lambda}).                          \label{eq:W:21}
\end{equation}

If $H$ is supported on $v_t/s\ge t^{-18}$ and $l\le T_t$, the estimate gains $C_N t^N$ for any fixed $N$, and an additional factor $(l/t)^2$ for $l<t$. These facts use only the terminal restriction in \eqref{eq:W:8}.

For $l>T_t$ the gradients of both $V_t$ and $v_t$ use integrals of $dm_l$ with weights $k_t(l)\,dl/l$ and at most an extra factor $a_0$. Their squares are bounded by

\[
C s\int_{T_t}^{U} k_t(l)\,\frac{m_l}{l}\,\frac{dl}l .
\]

Indeed the first squared factor in Cauchy--Schwarz uses the integral of $k_t(l)(\dot m_l+C m_l)$ over this range in log time, bounded by $C v_t$ by Section~\ref{sub:single-heat}. Since $m_l/l\le H_l$ here, \eqref{eq:W:21} and the mass bound give at most $C s^2 K t^{a_0\delta_0-1}$ after spatial integration. There is no spatial derivative for $l>U$.

For $l\le T_t$ the contribution from $R_l$ to either gradient is bounded in square by

\[
C s\int_0^{T_t} k_t(l) H_l^R\,\frac{dl}l .
\]

Use the same Cauchy--Schwarz with $lH_l^R$ and its derivative bound in Section~\ref{sub:single-heat}. The integral of the derivative plus a constant times $lH_l^R$ in this weight is at most $C s$. This follows by integration by parts and the bounds on $V_t,v_t$, with $k_t(T_t)T_t H_{T_t}^R\le C v_t$ by averaging to $2T_t$. Since $\int R_l d\tau\le C K l^p$, the square after spatial integration costs $C s^2 K t^{p-1}$ by \eqref{eq:W:21}.

The term in $\dot M_t$ from $\rho\Lambda A dW$ for $zt\le T_t$ costs, in squared norm, at most

\[
C s\,\operatorname{av}_{zt\le T_t}
                    zt P_{zt}(\rho |d_A W|^2/W).
\]

The first squared factor here is bounded by $v_t$. Integrate the other by the endpoint version of \eqref{eq:W:9}. This completes the bound for $e_t$.

Finally the part of the primitive omitted by replacing $W$ with $W'$ involves $H=W(1-\zeta_t)$. In Killing components decompose by \eqref{eq:A:6}. The squared normal-score contribution is at most

\[
C s\int_0^{T_t} k_t(l) P_l(\rho H)\,\frac{dl}l ,
\]

since $\int_0^{T_t} k_t(l)l^2 N_l\,dl/l\le C s$ by \eqref{eq:W:6} and the same integration by parts just used. The squared tangential contribution is at most

\[
C s\int_0^{T_t} k_t(l) P_l(\rho |d_A H|^2/W)\,dl .
\]

Here the second source has mass bounded by $C K/t$. Apply \eqref{eq:W:21} with the extra factors on the high bands to both estimates. All these costs are integrable in $dt/t$, with sum at most $C s^2 K$. This proves \eqref{eq:W:18a} and completes the proof of \eqref{eq:W:3}.

\end{proof}

\section{Common positive weights and moving heat estimates}\label{sec:moving}

\subsection{Setting and the identity}

We retain the notation of Section~\ref{sec:ambient}, in particular Lemma~\ref{lem:corrected}, the positive scale $0<s\le1$, and the rotation heat on tensor fields.

\begin{lemma}[Skew-gradient identity]\label{lem:skew}
For a one-form $\alpha$ and a symmetric tensor $\Pi$ with $\operatorname{tr}\Pi=q=-s\operatorname{div}\alpha$, put $T=qI-\Pi$. We use the Hilbert norm on both slots of the antisymmetric matrix. Then

\begin{equation}
\begin{aligned}
 s^2\|\operatorname{skew}\nabla\alpha\|_2^2
  ={}&\|s\operatorname{sym}\nabla\alpha+\Pi\|_2^2
       +\int(q^2-|\Pi|^2)+s^2\|\alpha\|_2^2\\
    &\hspace{15mm}-2s\int\operatorname{div}T\cdot\alpha .
 \end{aligned}                                                            \label{eq:M:2}
\end{equation}

\end{lemma}
\begin{proof}
Indeed $\int\nabla_i\alpha_j\nabla_j\alpha_i=\int(\operatorname{div}\alpha)^2-\int|\alpha|^2$ by integration by parts and the Ricci identity. We use $\Pi=qI-T$ in the cross term and integrate by parts again. In particular if $F,H,XF,XH$ have bounded sup and intrinsic form norms, then $s\|dF\wedge dH\|_2^2\le C$. Take $\alpha=F\,dH-H\,dF$, $\Pi=F\Pi_{XH}-H\Pi_{XF}$. The symmetric term is $F Z_{XH}-H Z_{XF}$ before squaring. The scalar difference is $D_{F XH-H XF}$, and the divergence term uses only intrinsic first derivatives. Apply \eqref{eq:corrected}. The same argument works with a summed squared budget at uniform sup bounds.

\end{proof}

\begin{lemma}[Two-stress identity]\label{lem:twostress}
For the two-stress version, suppose

\[
s D L=\rho w-p,\quad C=\Pi_w-U,\quad \operatorname{tr}U=p,\quad
 T'=pI-U,\quad R=\rho w A-T',\quad Z_L^{\,o}=s\nabla^2L+C .
\]

For $XF=b$, the following identity holds:

\begin{equation}
\begin{aligned}
 0={}&-s^{-1}\langle F Z_L^{\,o}-L Z_b,Z_b\rangle
      -s^{-1}\int\rho^2 b(Fw-Lb)(1-|B|^2)
      +s^{-1}\int F b(p-B:U)d\tau\\
 &-s\int (F\,dL-L\,dF)\cdot dF+
                \int\big(F\operatorname{div}R\cdot dF+R[dF,dF]\big)\\
 &+\int\big(A[F db-b\,dF,dL]-2L A[db,dF]\big)d\tau .                     
 \end{aligned}\label{eq:M:3}
\end{equation}

In particular for $F=PG$,

\begin{equation}
b=G-F,\qquad F db-b\,dF=F\,dG-G\,dF .                               \label{eq:M:4}
\end{equation}

\end{lemma}
\begin{proof}
Take $F$ with $XF=b$. Apply \eqref{eq:M:2} to

\[
\alpha=F\,dL-(L+r)dF,\qquad \Pi=F C-(L+r)\Pi_b .
\]

The skew derivative is independent of the constant $r$. Compare the linear coefficient on the right and divide by $2s$. Thus the last pairing involving $dL$ only needs a bound on the part occupied by $G$. When $T'$ is a heat rotation of a positive weighted stress, the first and second lines of \eqref{eq:M:3} give two terms of the same sign, controlling a normal angle weighted by $F^2$ and the projection of $dF$ by $T'$. Below we use this even when the heat time is much smaller than the reciprocal of the largest density.

\end{proof}

\subsection{Moving scales and allowed weights}

\begin{proposition}[Summable common weights and moving trace bounds]\label{prop:common}
We extend the single-weight construction in Section~\ref{sec:weight} for a sum of positive weights. These details also specify the uniformity needed if the number of weights increases. A single instance can have budget $K>0$. For lists of instances, take the sum of the estimates with arbitrary positive weights on the instances. All constants are independent of $K$.

Use a finite sum $W=\sum_\nu c_\nu W_\nu$ with $c_\nu>0$, each

\[
W_\nu=(u_\nu-b_\nu)_+^4,\qquad u_\nu\le q_\nu=Xy_\nu,\quad b_\nu>0
\]

as in Section~\ref{sec:weight}. Include signs in the original input $q_\nu$. Write $K_\nu$ for its budget there, and allow also $\int W_\nu d\tau$, $s\int |du_\nu|^2$ or the squared norms from \eqref{eq:W:1} in the budget when used. Only integrals of $W_\nu$ in the trace law will be needed. We use the following sufficient summability conditions.

\par\noindent\textbullet\quad $0\le W\le C$ and $\sum_\nu c_\nu C_\nu K_\nu\le K$. Here $C_\nu$ may account for all constants of the individual construction, the threshold, the pointwise bounds on $q_\nu,Xq_\nu$, and the positive intrinsic smoothing time. For sums of estimates in norm we also require $0<c_\nu\le1$ and $\sum_\nu \sqrt{c_\nu} C_\nu\sqrt{K_\nu}\le C\sqrt K$. In the list version this latter bound can be used after taking the outer weighted square norm. In particular this permits summation in norm over shifts of a dyadic index with geometric decay.
\par\noindent\textbullet\quad On $0<l\le U$ use the sum $R_l^+=\sum c_\nu C_{\nu,*} l^4 G_{\nu,l}^4$ of the moving corrections of the single-weight argument. Here $U$ may be the smallest of the upper times in that construction. Allow the summability constants to cover the factors $C_{\nu,*}$ in the following integrated condition. Write $H_\nu$ for the intrinsic heat average of $|q_\nu|$ on $[\theta_\nu,2\theta_\nu]$, with $\theta_\nu$ from the single-weight argument. There is a fixed function $H_4=\sum c_\nu C'_\nu H_\nu^4$ such that

\begin{equation}
\begin{aligned}
 \mathscr L W&\le W/(400l)+l^3 H_4-c |d_A W|^2/W,\qquad
               l^4 H_4\le C R_l^+,\\
 \int R_l^+d\tau &\le C l^4 K,\qquad
 \int (W+|\mathscr L W|+|d_A W|^2/W)d\tau\le C K.                         
 \end{aligned}\label{eq:M:5}
\end{equation}

These inequalities follow componentwise from the proof of \eqref{eq:W:5} by Young's inequality with the indicated smaller coefficient. We use $H_\nu\le C G_{\nu,l}$ from the positive intrinsic average there, increase $C_{\nu,*}$, and use Cauchy--Schwarz on the gradient of the sum. As usual quotients on a zero set mean zero.

In applying the component estimates the squared correction in \eqref{eq:corrected} and $D_{q_\nu}$ cost at most $C s K_\nu$. We can and do increase each $C_\nu$ by any of the fixed component factors in the estimates below. The constants are independent of the number of summands in $W$.

Set $\sigma=W\tau$. We use the scale construction of Section~\ref{sec:weight} with $s$ for the level, $R_l^+$ for the correction and

\[
a_0=96,\quad \beta=48,\quad\delta_0=1/12,\quad
      \lambda=49/100,\quad b_*=1-\lambda=51/100 .
\]

More explicitly, with the saturation $\vartheta$ of that section, let

\[
\begin{gathered}m_l=s l^{-\beta}\vartheta\!\left(\frac{lP_l(\rho(W+R_l^+))}{s l^{-\beta}}\right)
       \quad (l\le U),\qquad m_l=s l^{-\beta}\quad(l>U),\\
 v_t=\int_1^\infty a_0 z^{-a_0-1}m_{zt}\,dz .\end{gathered}
\]

We use $0<t<T$ and $d\ell_t=dt/t$. For a sequence of inputs one can let $U$ vary and take $T$ sufficiently small depending on $U$. All constants below can then be taken uniform. Write $B_j(t)=\{2^j s\le v_t<2^{j+1}s\}$ and use a star for any fixed central set of bands, also allowing fixed enlargements. We use the following consequences.

\begin{equation}
\begin{aligned}
  |d\log v_t|\le C/\sqrt t,\qquad |\Delta\log v_t|\le C/t,\quad
   &-\beta\le\partial_{\log t}\log v_t\le a_0,\\
   \int_0^T {\bf1}_{B_j(t)}(x)d\ell_t&\le C\quad\text{uniformly in }j,x,\\
   \int_0^T\int_{B_*}|d_A(v_t/s)|^2d\sigma\,d\ell_t&\le C K,\\
   P_l({\bf1}_{B_*}\sigma)(x)&\le C(s/t)(t/l)^{b_*}e^{-c j^2}
                      \quad (x\in B_j(t),\ 0<l\le t),\\
   \int_0^T (s/t)\,\omega(B_*(t))d\ell_t &\le C K .                       
 \end{aligned}\label{eq:M:6}
\end{equation}

In particular for the restricted law $\sigma_*={\bf1}_{B_*}\sigma$,

\begin{equation}
\int |Y|^2d\sigma_* \le C s h^\lambda
                    \int (|\nabla Y|^2+(ht)^{-1}|Y|^2),\qquad 0<h\le1.    \label{eq:M:7}
\end{equation}

\end{proposition}
\begin{proof}
Apply the trace proof of \eqref{eq:W:10} starting at $ht$, using \eqref{eq:M:6} and summing dyadic differences of the scalar length. The same holds on band $j$ with factor $2^j$ if $2^j\le t^{-24}$. In this last statement use the restricted law on band $j$, with the corresponding fixed enlargements.

We explain the extension of the single-weight argument needed for \eqref{eq:M:6}. In the heat matrix estimate of the single-weight argument, \eqref{eq:M:5} here leaves $1/2-1/400$ in the lower logarithmic growth estimate. This is enough to give $\lambda$ also after averaging the first factor of two in time, since
$\int_1^2 a_0 z^{-1-a_0+1/2-1/400}dz>a_0/(a_0-\lambda)$.
The larger exponent is needed in charge recovery: $b_*-\lambda=1/50$, so the dyadic potential singularity can be absorbed by the truncation power in Section~\ref{sec:recovery}. The proof of \eqref{eq:W:2}, \eqref{eq:W:7}--\eqref{eq:W:11} then applies, with the larger exponent of growth and the smaller singularity $b_*$. In particular for $v_t\le c s t^{-\beta}$ the log speed is at least $\lambda$ and

\begin{equation}
P_l\sigma+P_l(\rho R_l^+)\le C(v_t/t)(t/l)^{b_*}
                                                  \quad(0<l\le t).        \label{eq:M:8}
\end{equation}

For the third estimate in \eqref{eq:M:6}, the argument from \eqref{eq:W:12} through \eqref{eq:W:19} is linear in the undifferentiated sources. It remains to check the dual norms for the sum. The error estimates there use \eqref{eq:M:5}, the fixed mass bound on $R_l^+$ and the same positive score estimate for the sum. The identity \eqref{eq:W:19} uses $\lambda/2>0$ and the same upper speed $a_0$. Consequently it gives the asserted third bound by absorption. For clarity about a varying $U$, take $2T^{1-\delta_0}<U/2$ and $T$ so small that the ceiling tail $U^{-a_0-\beta}T^{a_0}$ is bounded. The large-time terms of the single-weight argument for $zt>U/2$ in \eqref{eq:W:9} are bounded by integrating $z(1+\log_+(2zT/U))$ in its probability law. The remaining cutoff and wave arguments take place below $2T^{1-\delta_0}$ and their powers are unchanged.

For the last bound of \eqref{eq:M:6} dominate $s$ by $C v_t$ on the band. In the integral defining $v_t$, for $zt\le U$ the correction costs at most $C z(zt)^4 K$ after volume integration and division by $t$. For the part from $W$, use

\[
\int_0^T P_{zt}{\bf1}_{B_*(t)}(x)\mathbf1_{zt\le U}\,d\ell_t
                                      \le C(1+\log z).
\]

Indeed for $zt\le U/2$ use the displacement estimate of \eqref{eq:W:8} for $\log v_{zt}$ and both log speeds between times $t$ and $zt$. For the remaining interval use its length. Beyond $U$ the contribution per log time is at most $C s t^{a_0-1}U^{-a_0-\beta}\omega(B_*)$. Absorb this by reducing $T$. The integral is finite before absorption since $v_t$ is uniformly small for sufficiently small $t$ at each fixed input. From \eqref{eq:M:6} also

\begin{equation}
\int_0^T J_{ht}\sigma_*(x)d\ell_t\le C s h^\lambda,\qquad
       J_u=\int_0^u P_l dl,\qquad 0<h\le1 .                               \label{eq:M:9}
\end{equation}

\proofsubsubsection{Localized dual estimates}

Let $\|Y\|_{1,r}^2=\int|\nabla Y|^2+r^{-1}|Y|^2$ and use the volume dual $\|\cdot\|_{-1,r}$. Write $(\mathcal C U)_{ijk}=\nabla_i U_{jk}-\nabla_j U_{ik}$. On band $B_j$ localized by a smooth bump in $\log(v_t/s)$ with bounded first derivative, the sources $\mathcal C\Pi_W,R_W$ have squared dual costs in $\|\cdot\|_{-1,t}$ bounded, after $d\ell_t$ integration, by $C(1+2^j)s K$ when $2^j\le t^{-24}$. We mean multiplication of the distributions by the bump. On the fixed central bands use also $w_t=W\psi(v_t/s)$ with $0\le\psi\le1$ a smooth square supported in a fixed compact positive interval. Then

\begin{equation}
\begin{aligned}
  \int_0^T\big(\|\mathcal C\Pi_{w_t}\|_{-1,t}^2+
                    \|R_{w_t}\|_{-1,t}^2+D_{w_t}\big)d\ell_t&\le C s K,\\
  \int_0^T\int (w_t+|d_A w_t|^2/w_t)d\tau\,d\ell_t&\le C K .              
 \end{aligned}\label{eq:M:10}
\end{equation}

One may take a square band bump equal to one on any specified central band. We allow uniformly bounded fixed enlargements below.

Use \eqref{eq:W:14} on each summand, with $\xi_\nu=W_\nu/q_\nu$ extended by zero. On a test $Y$ in the enlarged band,

\begin{equation}
\int |d\xi_\nu|^2 |Y|^2
         \le C_\nu^2(1+2^j/c_\nu)\|Y\|_{1,t}^2 .                           \label{eq:M:11}
\end{equation}

Indeed $XW_\nu\le C_\nu$ and $|Xq_\nu|\le C_\nu$. Test the first by $W_\nu|Y|^2$ and the second by $W_\nu^2 q_\nu|Y|^2$, absorbing mixed products. We use $c_\nu W_\nu\tau\le\sigma$ in \eqref{eq:M:7} and $q_\nu\ge b_\nu$ on the support. Thus differentiating $Z_{q_\nu}$ costs at most $C_\nu(1+2^{j/2}/\sqrt{c_\nu})$ times its volume norm on the enlarged band, including derivatives of the cutoff. The measure terms use $|d_AW_\nu|^2/W_\nu+|d_A q_\nu|^2$ against $\tau$ in this band, paired by \eqref{eq:M:7} for $W_\nu\tau$. The curvature term uses $s\sqrt t\,dy_\nu$ in volume. All original budgets integrate by time overlap, which does not use the angular bound. Multiplication by $c_\nu$ and norm summability give the claimed dual bounds.

In \eqref{eq:W:13} for $W h(V_t/s)$, where $V_t=\int_0^t v_r\,dr/r$, use \eqref{eq:M:11} and the last multiplier estimate in \eqref{eq:W:15} for $dh(V_t/s)$. The latter uses $-\Delta V_t\le\rho W+C v_t/t$ on the central enlargement and so works for the sum by the same proof with $R_l^+$. Collect undifferentiated factors of $W$ in front of $d_A h$ before taking the norm, giving the extra squared cost $Cs\int |d_A h|^2d\sigma$. This is the term absorbed by \eqref{eq:W:19}. The other end with its distant cutoff uses the same collective estimate. Also $D_W\le C\sum c_\nu C_\nu D_{q_\nu}$ by boundedness of $W$ and $W_\nu\le C_\nu q_\nu^2$. This verifies the extension used for \eqref{eq:M:6} without first using its intrinsic gradient estimate. With that estimate available, the derivative of $\psi(v_t/s)$ in \eqref{eq:M:10} has bounded cost by \eqref{eq:M:6}, the square cutoff and \eqref{eq:M:7}.

\end{proof}

\subsection{A score and a mixed angle}\label{sub:mixed-angle}
\begin{lemma}[Mixed angular and score estimates]\label{lem:mixedangle}
For the common weight and the central bump $w_t$, the dyadic score bound \eqref{eq:M:12} and the mixed angle bound \eqref{eq:M:13} hold on every listed heat fraction, with constants independent of the number of components.\end{lemma}
\begin{proof}

Use the angular kernels of Section~\ref{sec:angle}; thus

\[
I_l(H,G)=\int H [P_l(\rho G)-B:Q_l\Pi_G]d\tau ,
\]

and $\widehat I_l$ uses scalar heat in bivectors with $\Lambda_x v=x\wedge v/\sqrt n$. Sample a tangent unit vector $\nu$ with conditional second moment $B$, and write $\jmath=(\Lambda_x\nu)^{\otimes2}$. Both kernels are nonnegative on nonnegative inputs.

Write $K_l(x,y)$ for the scalar heat kernel and

\[
N_l^*(x)=\int K_l(x,y) B(y)[d_y\log K_l,d_y\log K_l]d\sigma_*(y).
\]

For $0<h\le1/2$ and $x\in B_j(t)$,

\begin{equation}
\int_{ht}^{2ht} N_l^*(x)dl\le C(s/t)h^{-b_*}e^{-c j^2}.          \label{eq:M:12}
\end{equation}

To prove this dominate the restriction by a smooth square cutoff $\zeta$ on a fixed enlargement with
$|d\zeta|^2/\zeta+|\Delta\zeta|+|\nabla^2\zeta|\le C/t$.
Start with a smooth bump in the log level, equal to one on the band, zero outside an enlargement. Its scalar Laplacian is bounded by $C/t$ by \eqref{eq:M:6}. Apply $P_{\epsilon t}$ with sufficiently small fixed $\epsilon$ and compose with a smooth square cutoff zero through $1/4$, one from $3/4$ onward. The smoothing changes the values by at most $C\epsilon$, the scalar Laplacian commutes with heat and the Hilbert norm estimate is \eqref{eq:T:T15}. This new cutoff needs no intrinsic derivative estimate.

By \eqref{eq:M:5}, absorbing the mixed derivative, on $0<l\le t$,

\[
\mathscr L(W\zeta)\le C{\bf1}_{B_*^+}(W/l+l^3 H_4).
\]

On fixed enlargements $P_u(\rho H_4)\le C u^{-4}(s/t)(t/u)^{b_*}$ for $u\le t$, by \eqref{eq:M:5}, \eqref{eq:M:8}. Apply the proof of \eqref{eq:W:8} to the fixed restricted source $\mathbf1_{B_*^+}\rho H_4$ with singularity exponent $4+b_*$. The increment sum there converges for this exponent too. Thus the same bound holds everywhere with the factor $C e^{-c j^2}$. By the heat matrix inequality \eqref{eq:H:T3} and stationarity,

\[
N_l^*\le \partial_l P_l(\rho W\zeta)+(2l)^{-1}P_l(\rho W\zeta)
                              +P_l(\rho\mathscr L(W\zeta)).
\]

Use the restricted bounds and integrate to give \eqref{eq:M:12}.

The mixed estimates hold down to arbitrarily small heat fractions:

\begin{equation}
\sup_{0<h\le1}\int_0^T
              [I_{ht}(W,w_t)+\widehat I_{ht}(W,w_t)]d\ell_t\le C s K .     \label{eq:M:13}
\end{equation}

Here $W$ on the unrestricted end is important. In replacing one angle by the other the integrated error up to a factor two on the original angle is at most $Cs K$. Indeed, start at the unrestricted end with a fixed vector there. The fourth moment of its displacement under a rotation of time $l=ht$ with final weight $w_t\tau$ is at most $C l^2(s/t)h^{-b_*}$. We use the split into successive halves of \eqref{eq:W:11}, with \eqref{eq:M:6} on the time remaining. This works also for the normalized position vector. Cauchy--Schwarz against \eqref{eq:M:6} yields a second moment cost at most $C s h^\lambda e^{-c j^2}$ on $B_j$. Integrate by the time lengths. The argument works with any nonnegative unrestricted weight of trace mass at most $C K$.

For the first angle put $M=\sup_{0<h\le1}\int I_{ht}(w_t,W)d\ell_t$. Apply \eqref{eq:W:20} on $[0,ht]$ to $w_t,W$. The initial term costs $CsK$ by the bound on $D_W$ and time overlap. The curvature term costs $CsK$ by \eqref{eq:M:8} on the central band. The term $E(W,J_{ht}(\rho w_t))$ has absolute integral at most $Cs K$ by \eqref{eq:M:5}, \eqref{eq:M:9} and integration against $\mathscr L W$.

For the two dual pairings of curls and $R$ sources use \eqref{eq:M:10} and the localized bounds preceding \eqref{eq:M:11}. The heat integral $\int_0^{ht}Q_l dl$ from one band to the other in the pairing of the dual spaces at $t$ has norm at most $C e^{-c j^2}$ by the wave argument of \eqref{eq:W:12}, with the maximum time shortened. The products sum by Cauchy--Schwarz in log time. As in the single-weight argument, first multiply $W$ on its unrestricted end by a smooth cutoff $\zeta_t$ equal to one through $v_t/s=t^{-18}$, zero past $2t^{-18}$. The transition costs an extra $C 2^j s\,\sigma(B_j^+)/t$ in squared dual norm. The exponential absorbs this power. The change to the final angular pairing has integral at most $Cs K$. On the removed bands \eqref{eq:M:6} gains $C_N t^N h^2$ in place of its exponential by the stronger $e^{-c j^2/h}$ in the increment proof. In $E(W\zeta_t,J_{ht}(\rho w_t))$ use \eqref{eq:W:17}, integrating $\mathscr L W$ against $\zeta_t J_{ht}(\rho w_t)$. On the transition both $J_{ht}(\rho w_t)$ and $\sqrt t\,dJ_{ht}(\rho w_t)$ cost at most $C_N s t^N$ pointwise by \eqref{eq:M:6} with that stronger exponential and the scalar heat gradient bound. In $E(w_t,J_{ht}(\rho W\zeta_t))$ the change from the unrestricted potential costs at most $Cs K$ by the last estimate of Section~\ref{sec:weight}. Its proof for $ht\le t$ uses only the positive integrals up to $t$ and the distant-band bound.

It remains to estimate $E(w_t,J_{ht}(\rho W))$. In the Killing representation of \eqref{eq:A:6}, the normal-score part projected off the sampled line at $x\in B_*$ has, on a dyadic time interval $[rt/2,rt]$, squared norm bounded by

\begin{equation}
C s r^\lambda\,\frac{1}{rt}\int_{rt/2}^{rt}
                         \widehat I_l(x,\jmath;W)dl .                     \label{eq:M:14}
\end{equation}

Here the kernel is taken before integrating in the first law. Apply Cauchy--Schwarz and use \eqref{eq:W:6} and \eqref{eq:M:8} here to bound the time integral of the full normal score by $C(s/t)r^{-b_*}$. The squared norm of the tangential part is bounded by
$C s r^\lambda \int_{rt/2}^{rt}P_l(\rho |d_AW|^2/W)dl$
by \eqref{eq:M:8}. Integrated in $w_t\tau$ and time the latter costs at most $C s^2 r^{2\lambda} K$ by \eqref{eq:M:9}. For \eqref{eq:M:14} the cost is at most $C s r^\lambda(M+sK)$. Sum norms and pair by \eqref{eq:M:10} to get

\[
M\le C s K+C\sqrt{sK}\sqrt{M+sK}.
\]

Before absorption $M$ is finite at every fixed smooth input by time overlap and bounded densities. This proves \eqref{eq:M:13}.

\end{proof}

\subsection{High frequencies of a localized tensor}\label{sub:moving-tensor}
\begin{lemma}[High-frequency localized heat bounds]\label{lem:localtensor}
For distributions supported in central bands with finite squared dual cost, the summed heat primitive, charge dual, and corrected tensor bounds \eqref{eq:M:15}--\eqref{eq:M:18} hold.\end{lemma}
\begin{proof}

We record a summation fact. Suppose $Y_t$ is a distribution of fixed rank supported in a fixed central band, with squared costs integrable in the norms $\|\cdot\|_{-1,ht}$, $0<h\le1$. Then

\begin{equation}
\begin{aligned}
 \int_0^T\!\left\|\int_0^{ht} Q_l Y_t dl\right\|_{1,ht}^2 d\ell_t
  +\left\|\int_0^T\int_0^{ht} Q_l Y_t dl\,d\ell_t\right\|_{H^1}^2
                &\le C\int_0^T\|Y_t\|_{-1,ht}^2d\ell_t .                 
 \end{aligned}\label{eq:M:15}
\end{equation}

The estimate works in fixed Euclidean components with scalar heat too, independently of their number. For the first term use spectral calculus, as in \eqref{eq:W:12}. For the second, on an output band $B_j$ the localized first estimate in norm gains $C e^{-c j^2}$. Indeed test the combined value divided by $\sqrt{ht}$ and its gradient against a unit volume list there. The adjoint has dual norm at $ht$ at most $C$ and the two supports are separated by $c\sqrt t(|j|-C)_+$ by \eqref{eq:M:6}. We use the wave proof for $ht$. Cauchy--Schwarz in time pointwise on this band uses the uniform time lengths. Sum in $j$. This argument also works for a subinterval of $[0,ht]$, by subtracting two primitives with comparable lengths, or for $ht\,Q_{ht}$. At a shorter endpoint one can keep the dual norms at $ht$ for the primitive. In particular for a measure source $\rho g_t$ with $\int |g_t|^2/W\,d\tau$ finite, \eqref{eq:M:7} gives

\begin{equation}
\|\rho g_t\|_{-1,ht}^2\le C s h^\lambda\int |g_t|^2/W\,d\tau       \label{eq:M:16}
\end{equation}

when it is supported on the stated band.

For a scalar charge $g_t$ on that band put

\[
U_{t,h}=J_{ht}(\rho g_t)/s,\qquad
             Z_{t,h}^{\,o}=s\nabla^2 U_{t,h}+(1-Q_{ht})\Pi_{g_t}.
\]

This tensor is trace free. With $\operatorname{div}^*,\mathcal C^*$ denoting adjoints in volume, it is given by

\begin{equation}
Z_{t,h}^{\,o}=
  \int_0^{ht}\! Q_l\left(\tfrac12\mathcal C^*\mathcal C\Pi_{g_t}
       -\operatorname{div}^* R_{g_t}
       +\tfrac mn(\Pi_{g_t}-\rho g_t I/m)\right)dl .                     \label{eq:M:17}
\end{equation}

Indeed on symmetric tensors the rotation generator in nonnegative convention is
$\tfrac12\mathcal C^*\mathcal C+\operatorname{div}^*\operatorname{div}+(m/n)\operatorname{tf}$
by the energy calculation of \eqref{eq:W:20}. We use $\operatorname{div}\Pi_g=d(\rho g)-R_g$, $\operatorname{div}^*d(\rho g)=-\nabla^2(\rho g)$ and commutation. The trace-free projection in \eqref{eq:M:17} contracts Hilbert norm. All the adjoint derivatives commute with rotation heat. In particular for $g_t=w_t$, by \eqref{eq:M:10}, \eqref{eq:M:15}--\eqref{eq:M:17},

\begin{equation}
\int\|Z_{t,h}^{\,o}\|_2^2d\ell_t+
              \left\|\int Z_{t,h}^{\,o}d\ell_t\right\|_2^2\le C s K .     \label{eq:M:18}
\end{equation}

We also have $\|\int U_{t,h}d\ell_t\|_\infty\le C h^\lambda$ by \eqref{eq:M:9} and $s\|\int dU_{t,h}d\ell_t\|_2^2\le C h^\lambda K$ by \eqref{eq:M:15}, \eqref{eq:M:16}.

\end{proof}

\subsection{Transfer to a resolvent and an exterior product}\label{sub:moving-transfer}

Suppose $g_t$ is supported in the central bands, $|g_t|\le C W$ there. Put

\[
L_h(g)=s^{-1}\int_0^T J_{ht}(\rho g_t)d\ell_t .
\]

The estimates in this section work for complex charges by components. We use $w_t$ from \eqref{eq:M:10} with the bump one on the support bands. Split $\Lambda dL_h(g)$ on each interval $[rt/2,rt]$, $r=2^{-j}h$, $j\ge0$, into the terms of \eqref{eq:A:6}, before integrating in $d\ell_t$. Call these the score and the transported derivative. The score projected off any line $J$ of bivectors has squared norm, including division by $s^2$ but before the log-time integral, at most

\begin{equation}
(C r^\lambda/s)e^{-c k^2}\frac1{rt}
                   \int_{rt/2}^{rt}\widehat I_l(x,J;w_t)\,dl,\quad x\in B_k .
                                                                            \label{eq:M:19}
\end{equation}

Indeed use Cauchy--Schwarz on the score integral with the second factor \eqref{eq:M:12}, since $|g_t|^2/W\le C w_t$. In taking the square after time integration one can keep the bound integrated in time with the exponent halved, by \eqref{eq:M:6} and Cauchy--Schwarz. For the target $\sigma$ use \eqref{eq:M:13}. The resulting squared norm after summing dyadic intervals is at most $C h^\lambda K$.

For the transported derivative allow any bivector source $\rho Y_t$ in the same band with

\[
\int\!\int |Y_t|^2/W\,d\tau\,d\ell_t\le K_1 .
\]

Write $V=L_h(Y)$ in scalar components. We have

\begin{equation}
s\|V\|_{H^1}^2+\int |V|^2d\sigma\le C h^\lambda K_1 .       \label{eq:M:20}
\end{equation}

The first term follows from \eqref{eq:M:15}--\eqref{eq:M:16}. For the second term use

\[
|J_{ht}(\rho Y_t)|^2\le J_{ht}\sigma_*\, J_{ht}(\rho |Y_t|^2/W).
\]

After integration in log time use \eqref{eq:M:9} on the first factor and \eqref{eq:M:8} on the support of the second source to bound the integral against $\sigma$. This gives the stronger $C h^{2\lambda} K_1$. The contribution at targets in $B_k(t)$ with $|k|>N$ before time integration gains $C e^{-c N^2}$ in this calculation by \eqref{eq:M:6}. Thus if
$\int\|\rho Y_t\|_{-1,t}^2d\ell_t=o(s)$
and $K_1$ stays bounded, both terms in \eqref{eq:M:20} tend to zero for fixed $h$. For the trace restrict first to finitely many $B_k$ and use \eqref{eq:M:7}, \eqref{eq:M:15} with dual norms at $t$ and bounded time overlap, then let $N$ increase. For lists the smallness condition and all norm conclusions can be taken with weighted squares summed, by the same proof.

In particular taking $Y_t=\Lambda A dw_t$ and using \eqref{eq:M:19}, \eqref{eq:M:20},

\begin{equation}
\int |d_A L_h(w)|^2d\sigma\le C h^\lambda K .            \label{eq:M:21}
\end{equation}

The same bound holds for a fixed enlargement. For \eqref{eq:M:19} one always works with the larger bump if necessary. The absolute derivative of a bump squared has the required squared Fisher bound even at the boundary of its support.

\begin{proposition}[Resolvent transfer and exterior products]\label{prop:transfer}
Let $G$ be real, $|G|^2\le C W$, $\|G\|_{\mathcal E}^2\le K_2$, and require $W\ge c_0>0$ wherever $G$ or its first derivative is nonzero. Set $F=P_\delta G=(1+\delta X)^{-1}G$ with any fixed $\delta>0$. The next two assertions are the transfer:

\begin{align}
  \sup_{0<h\le1}\int_0^T \left[\int Q_{ht}(\rho w_t A)[dF,dF]
       +s^{-1}\big(I_{ht}(F^2,w_t)+\widehat I_{ht}(F^2,w_t)\big)\right]
                                   d\ell_t&\le C(K+K_2),                 \label{eq:M:22}\\
   \int F^2 |d_A L_h(g)|^2d\tau+
                 s\int |dF\wedge dL_h(g)|^2 &\le C h^\lambda (K+K_1+K_2).
 \label{eq:M:23}
\end{align}

For \eqref{eq:M:23} the transported derivative source is $Y_t=\Lambda A\,dg_t$, subject to \eqref{eq:M:20}. If that derivative splits into a term with budget $K_1$ and an additional term satisfying the smallness condition after \eqref{eq:M:20} with its own bounded budget, one can add $o(1)$ to \eqref{eq:M:23} at fixed $h$ and leave $K_1$ unchanged. This is useful when the additional budget depends on a frequency that subsequently goes to infinity. Constants can depend on the support and pointwise parameters, with no dependence on $h$. One may use \eqref{eq:M:23} only for the wedge and keep a separate choice of marker $F$ for the trace estimate.

\end{proposition}
\begin{proof}
To prove \eqref{eq:M:22}, substitute $L=L_h(w)$ into the two-stress identity \eqref{eq:M:3}, $w=\int w_t d\ell_t$, $p=\int P_{ht}(\rho w_t)d\ell_t$, $U=\int Q_{ht}\Pi_{w_t}d\ell_t$. Then $T'=\int Q_{ht}(\rho w_t A)d\ell_t$ and $Z_L^{\,o}=\int Z_{t,h}^{\,o}d\ell_t$. Set $b=(G-F)/\delta$. Equation \eqref{eq:M:4} gains the factor $1/\delta$ on the right of the second identity. All constants here may use the fixed $\delta$. We have

\[
\|F\|_\infty+\|b\|_\infty\le C,\qquad
  \|F\|_*^2+\|b\|_{\mathcal E}^2+s^{-1}(\|Z_b\|_2^2+D_b)\le C K_2
\]

by \eqref{eq:corrected} and the resolvent. Moving the nonnegative angle and projection terms to the left, we estimate the remaining terms. The term with $FG(p-B:U)$ costs half the angular term and $C K$ by \eqref{eq:M:13}. The square norms involving $Z$ and the term in $1-|B|^2$ cost $C(K+K_2)$ by \eqref{eq:M:18}, \eqref{eq:M:9}, $w\le C W$, $D_W\le C s K$ and Cauchy--Schwarz. The volume first derivatives cost the same by Section~\ref{sub:moving-tensor}. For the last integral in \eqref{eq:M:3} use \eqref{eq:M:4} and \eqref{eq:M:21} on $W\ge c_0$ together with the intrinsic norms and the sup bound on $L$.

In the remaining line $\operatorname{div}R=R_w-\int Q_{ht}R_{w_t}d\ell_t$. We have $\|w\|_{\mathcal E}^2\le C K$ by time overlap and \eqref{eq:M:10}, so the terms with $R_w,\rho w A$ are bounded. For the rotated term use

\[
|Q_{ht}R_{w_t}\cdot dF|^2
      \le Q_{ht}(\rho w_t A)[dF,dF]\,
                 P_{ht}(\rho |d_Aw_t|^2/w_t).
\]

Absorb half of the transferred projection term and use \eqref{eq:M:10}. We use the angle replacement after \eqref{eq:M:13} with unrestricted law $F^2\tau$. This proves \eqref{eq:M:22}.

For \eqref{eq:M:23} use \eqref{eq:M:19} with the sampled line and target $F^2\tau$. Also use it with the line of $\Lambda dF$ and weight $|dF|^2d\omega$. The latter controls the squared wedge by the isometry of $\Lambda$. The angle after replacing bivector transport by rotation is exactly the projection term of \eqref{eq:M:22}. The replacement costs $C s\|dF\|_2^2$ by the same fourth moment and time overlap proof for this unrestricted volume measure. This gives \eqref{eq:M:23} for the score part. For the transported derivative, test $(1+\delta X)F=G$ with $F|V|^2$ to obtain

\[
\int F^2|V|^2d\tau+s\int |dF|^2|V|^2
                      \le C\int |V|^2d\sigma+C s\int |dV|^2 .
\]

Use \eqref{eq:M:20}, including its smallness version. This proves \eqref{eq:M:23}.

\proofsubsubsection{The estimate before log-time integration}

In \eqref{eq:M:23} one may instead use $U_{t,h}=J_{ht}(\rho g_t)/s$ and integrate both squared norms in $d\ell_t$ on the left. One may also use $F_t=P_\delta G_t$ with uniform support and pointwise conditions as for $G$ and $\int\|G_t\|_{\mathcal E}^2d\ell_t\le K_2$. In this latter case take $F_t$ also inside the integral of \eqref{eq:M:22}.

For the time-dependent markers, the separate squared norms are controlled before log-time integration as follows. The score estimates \eqref{eq:M:19} and \eqref{eq:M:13} already bound the sum of the squares before time integration. For \eqref{eq:M:20} before time integration use the first term of \eqref{eq:M:15}, and use $J_{ht}\sigma_*\le C s h^\lambda$ in the remaining Cauchy--Schwarz argument; the tail and smallness estimates are unchanged. This proves the corresponding version of \eqref{eq:M:21}. For fixed $F$ keep \eqref{eq:M:22} as proved. For $F_t$ apply \eqref{eq:M:3} with $w_t$ and $J_{ht}(\rho w_t)/s$ separately at each time, with $b_t=(G_t-F_t)/\delta$. The summed budgets of $b_t,F_t$ cost $C_\delta K_2$. In place of $D_W$ use $\int D_{w_t}d\ell_t$ from \eqref{eq:M:10}; for the corrected tensor use the first term in \eqref{eq:M:18}. The term with $F_tG_t$ still uses \eqref{eq:M:13} because $G_t^2\le C W$. For the derivative terms use the preceding version of \eqref{eq:M:21}, \eqref{eq:M:10} and the same absorption at each time. The angle replacement on targets $F_t^2\tau,|dF_t|^2d\omega$ uses the pointwise second moment bound $C s$ in the proof of \eqref{eq:M:13}, followed by integration of the target masses; for fixed $F$ keep the time overlap argument there. This gives \eqref{eq:M:22} and then \eqref{eq:M:23} in the asserted form by testing the resolvent with the transported part separately at each time.

All formulae with integrated charges may first be used above a positive lower time at each fixed smooth pair. In fact the central bands are empty at sufficiently small times there. The Bellman solutions are $H^2$ and bounded above by the resolvent comparison in the single-weight argument. The arguments only need bounded positive truncations in $H^1$, their distributional inequalities and their integrable Laplacians. For \eqref{eq:M:2}--\eqref{eq:M:3} on resolvents of bounded $H^1$ charges use elliptic regularity at the fixed input and approximation. In particular bounded sources give $W^{2,p}$ regularity for all finite $p$ at that input. One may smooth the charges there with convergence in the first derivative norms and bounded sup norms. The terms multiplying the possibly large density are then ordinary integrals at the fixed input.

\end{proof}

\section{Charge recovery and single-time majorants}\label{sec:recovery}
\subsection{Recovering a charge from scalar heat displacements}

\begin{proposition}[Charge recovery from scalar heat displacements]\label{prop:recovery}
The following result will turn uniformly small scalar heat displacements into vanishing mass. It handles a concentration problem that would arise from estimating the full trace of a gradient. It uses \eqref{eq:M:6}--\eqref{eq:M:8} and the ambient gradient estimate, and does not need \eqref{eq:M:22}--\eqref{eq:M:23}. Work along a sequence with finite lists indexed by $i$ and positive weights $m_i$. Write

\[
[J]=\sum_i m_i\int_0^T J_{i,t}\,d\ell_t .
\]

All symbols inside brackets may depend on $i,t$ and the input. Use a fixed central band for each instance. Suppose the following conditions hold.

\par\noindent\textbf{1.} There are real functions $f=f_i$, $Xf=b=b_i$, and measures $\mu=\mu_{i,t}\le C\sigma_*$ of bounded total mass in brackets. On the support of $\mu$, $c\le f\le C$ for fixed $c>0$. Assume

\begin{equation}
\left[\int_{\{c/2\le f\le 2C\}\cap B_j^+}
                (s|df|^2d\omega+|b|d\tau)\right]\le C_1                   \label{eq:M:24}
\end{equation}

uniformly over log levels $j$. Allow any fixed enlargement of the central band here and in the other estimates.
\par\noindent\textbf{2.} The cutoffs $0\le \psi\le\beta_1\le1$ satisfy $\psi=1$ on the support of $\mu$ and $\beta_1=1$ on the support of $\psi$, with

\begin{equation}
\left[\int (s/t)\mathbf1_{\{\beta_1>0\}}+
            s(|d\psi|^2+|d\beta_1|^2)+s\mathbf1_{\{\beta_1>0\}}|df|^2
        \right]\le C_1 .                                                  \label{eq:M:25}
\end{equation}

\par\noindent\textbf{3.} There is a real $g=g_{i,t}$ supported in $B_*$ equal to $b$ on $\{\beta_1>0\}$ with

\begin{equation}
\left[\int (|g|+|g|^2/W)d\tau\right]\le C_1,\quad
        \left[\int g_-d\tau\right]=o(1),\qquad
                      g_+\tau\ge c_1\mu-\varepsilon_{i,t}                 \label{eq:M:26}
\end{equation}

for some $c_1>0$ with nonnegative measures of error satisfying $[\varepsilon_{i,t}(S)]=o(1)$. Here $S$ denotes the sphere. For $J_{rt}$ define $U_{t,r},Z_{t,r}^{\,o}$ as in Section~\ref{sub:moving-tensor} with source $g$. Require

\begin{equation}
\begin{aligned}
 \left[\int_{\{\beta_1>0\}} |Z_b|^2/s\right]&=o(1),\\
 \left[\|Z_{t,r}^{\,o}\|_2^2/s\right]&\le C_1 r^\lambda+o(1)
                                          \quad (0<r\le1) .              
 \end{aligned}\label{eq:M:27}
\end{equation}

Here the estimate on a fixed dyadic interval in $r$ is uniform on that interval. As before, $Z_b=s\nabla^2 f+\rho b B$.
\par\noindent\textbf{4.} With $d\pi_r=K_{rt}(x,y)d\omega(x)d\mu(y)$, assume for every $d>0$ and $0<r\le1/2$,

\begin{equation}
\limsup\left[\int\mathbf1_{|f(x)-f(y)|>d}d\pi_r\right]
                                    \le C_1 r^{\lambda/2} .                \label{eq:M:28}
\end{equation}

The constant must be independent of $d$.

Then

\begin{equation}
[\mu(S)]\longrightarrow0.                        \label{eq:M:29}
\end{equation}

\end{proposition}
\begin{proof}
We give the proof with averaged time fractions. We use $\operatorname{Avg}_h$ for normalized Lebesgue integration over $h\le r\le2h$, $0<h<1/8$. In all limits take the input limit first. Fixed-fraction estimates can be integrated on such intervals by boundedness and the upper Fatou inequality, or directly when uniform.

\proofsubsubsection{Small gradients in probability after displacement}

For each $\eta>0$ we have

\begin{equation}
\limsup \operatorname{Avg}_h
        \left[\int\mathbf1_{\sqrt t |df(x)|>\eta}d\pi_r\right]
                            \le C_1' h^{\lambda/2}.                       \label{eq:M:30}
\end{equation}

Indeed for $z\in[c,C]$ and $0<d<c/8$ choose a primitive $H_z$ with $H_z(z)=0$, $|H_z|+|H_z'|\le C d$, derivative supported in $[c/2,2C]$, and

\[
H_z''(v)\ge\mathbf1_{|v-z|\le d}-C d\mathbf1_{[c/2,2C]}(v).
\]

Explicitly, take $0\le\eta_d\le1$, equal to one on $[-d,d]$ and supported on $[-2d,2d]$, and $0\le\chi_0\le1$, equal to one on $[3c/4,3C/2]$ with support in $[c/2,2C]$. For $0<d<c/8$ set
\[
 H_z'(v)=\chi_0(v)\int_z^v\eta_d(w-z)\,dw,\qquad
 H_z(v)=\int_z^v H_z'(w)\,dw .
\]
The inner integral has absolute value at most $2d$; hence both $H_z'$ and $H_z$ are bounded by $C_{c,C}d$. Differentiating gives $H_z''=\chi_0\eta_d+\chi_0'\int_z^v\eta_d(w-z)dw$, which is bounded below by the stated indicator minus $C_{c,C}d\mathbf1_{[c/2,2C]}$. Differentiate $P_{rt}H_{f(y)}(f)(y)$ in $r$. The derivative is the heat integral of
$t H_{f(y)}''(f)|df|^2-(t/s)H_{f(y)}'(f)\rho b$.
After averaging in $r$ the endpoint terms cost $C d/h$ in brackets. The error terms cost $C d h^{-b_*}$ by \eqref{eq:M:24} and \eqref{eq:M:6} with the Gaussian in $j$. Thus the averaged integral of $t|df(x)|^2$ on $|f(x)-f(y)|\le d$ tends to zero as $d\downarrow0$ uniformly at fixed $h$. We use \eqref{eq:M:28} on the complement to prove \eqref{eq:M:30}. No moment comparison on that complement was used.

For any scalar or Euclidean vector field $H$ we also have

\begin{equation}
\int |H(x)-H(y)|^2 d\pi_r
                     \le C s r^\lambda\int |dH|^2 .                       \label{eq:M:31}
\end{equation}

For the conditional variance use $2rt P_{rt}|dH|^2$ by the ambient Ricci-one gradient inequality, as in the Bochner gradient estimate, and \eqref{eq:M:6}. For the change of the mean telescope $P_l(H-P_l H)$ over dyadic $l$ starting at $rt/2$. Use Jensen, \eqref{eq:M:6} and $\|(1-P_l)H\|_2^2\le l\|dH\|_2^2$. The norms sum geometrically. Also for $0<r\le1/4$ and $0<q\le1/4$,

\begin{equation}
\int |H(x)|^2d\pi_r
              \le C s\big(q^\lambda\|dH\|_2^2+
                               q^{-b_*}t^{-1}\|H\|_2^2\big).             \label{eq:M:32}
\end{equation}

Apply the same trace proof to the starting law $P_{rt}\mu$, using that its heat at time $l\le qt$ has sup bounded by $C(s/t)(t/l)^{b_*}$. These proofs use no pointwise comparison of $\mu$ with its heat in the reverse direction.

\proofsubsubsection{Separating the local potential}

In fixed bivector coordinates set

\[
z=\sqrt t\,\Lambda dU_{t,1},\qquad
       y_0=\sqrt t\,\Lambda (df-dU_{t,1}) .
\]

Then

\begin{equation}
\begin{aligned}
   \left[\int |z(x)|^2 d\pi_r\right]&\le C r^{-1/50},\\
   \left[\int (s/t)|y_0|^2\mathbf1_{\{\beta_1>0\}}
                +s |dy_0|^2\mathbf1_{\{\beta_1>0\}}\right]&\le C+o(1).
 \end{aligned}\label{eq:M:33}
\end{equation}

For the first inequality write $z$ using dyadic time intervals $[ut/2,ut]$. In the $L^2$ norm in brackets a single interval costs at most
$C u^{\lambda/2}(r+u)^{-b_*/2}$.
Indeed split the heat into three comparable parts. The initial part maps $\rho g$ into volume $L^2$ at cost
$C\sqrt{s/t}\,u^{-b_*/2}\|g/\sqrt W\|_{2,\tau}$
by duality, Jensen and \eqref{eq:M:6}. The derivative costs $C/\sqrt{ut}$ by spectral calculus and the final heat costs $C\sqrt{s/t}(r+u)^{-b_*/2}$ by Jensen against the heated target. Here one may commute the derivative in Killing components. For times above $t$ use contraction of the upper bound at $t$. Include the factors $ut\sqrt t/s$. Sum the norms over $u\le r$ and $u>r$ to obtain $C r^{(\lambda-b_*)/2}$. The same calculation gives

\begin{equation}
\left[\int \left|\frac{\sqrt t}{s}\Lambda d
              \int_t^{(1+r)t} P_l(\rho g)dl\right|^2 d\pi_r\right]\le C r^2.
                                                                          \label{eq:M:34}
\end{equation}

For the second part of \eqref{eq:M:33} use $s\|dU_{t,1}\|_2^2\le C\int |g|^2/W\,d\tau$, by \eqref{eq:M:15}--\eqref{eq:M:16} at a single time. On $\{\beta_1>0\}$ we have exactly

\[
s\nabla^2(f-U_{t,1})=Z_b-Z_{t,1}^{\,o}-Q_t\Pi_g .
\]

The remaining source obeys $\|Q_t\Pi_g\|_2^2\le C(s/t)\int |g|^2/W\,d\tau$ as above. We use \eqref{eq:M:25}, \eqref{eq:M:27}. Differentiating $\Lambda$ on a covector contributes at most $C$ times its length in Hilbert norm, since $m/n\le 3/2$. This proves \eqref{eq:M:33}. In particular we have bounded a full Hessian only after subtracting the local charge on the region where it agrees with the original one.

\proofsubsubsection{Return to the shorter time}

We claim for every $\eta>0$,

\begin{equation}
\lim_{h\downarrow0}\limsup\operatorname{Avg}_h
    \left[\int\mathbf1_{\sqrt t |df-dU_{t,r}|(x)>\eta}d\pi_r\right]=0 .   \label{eq:M:35}
\end{equation}

Let $K_0=h^{-1/16}$, let $S_{K_0}$ be metric projection onto the closed ball of radius $K_0$ in the bivectors and put $Y=\beta_1 S_{K_0}(y_0)$. By \eqref{eq:M:25}, \eqref{eq:M:33},

\[
[s\|dY\|_2^2]\le C K_0^2,\qquad
                      [(s/t)\|Y\|_2^2]\le C .
\]

Use \eqref{eq:M:32} with $q=K_0^{-2}$ for small $h$. The mass where $\beta_1=1$ and $|y_0|>K_0$ under $\pi_r$ in brackets is at most $C K_0^{-2\lambda}$. The mass with $\beta_1<1$ is bounded by $C h^\lambda$ by \eqref{eq:M:31} on $\psi$ since $\psi(y)=1$ and $\psi(x)=0$ there. Thus we can replace $y_0(x)$ by $Y(x)$ in probability. By \eqref{eq:M:31} again we can replace $Y(x)$ by $P_{rt}Y(x)$ in probability. In fact Jensen bounds the squared error by twice the sum of the displacements of $Y$ at times $rt,2rt$ from the original point, of cost at most $C K_0^2 h^\lambda$.

We now have

\begin{equation}
\lim_{h\downarrow0}\limsup\operatorname{Avg}_h
             \left[\int |Y(x)+z(x)|d\pi_{2r}\right]=0 .                   \label{eq:M:36}
\end{equation}

To see this fix a small $\epsilon>0$. Outside a set of averaged mass of upper limit $C h^{\lambda/2}$, $\beta_1=1$ and $\sqrt t |df(x)|\le\epsilon$ by \eqref{eq:M:30}--\eqref{eq:M:31}. There $|Y+z|\le\epsilon$ unless $|z|\ge K_0-\epsilon$. The latter part costs $C h^{-1/50}/K_0$ by \eqref{eq:M:33}. On the discarded set use $|Y|\le K_0$ and Cauchy--Schwarz on $z$, for cost at most
$C(K_0 h^{\lambda/2}+h^{\lambda/4-1/100})$.
All errors vanish: $1/16>1/50$, $\lambda/2>1/16$, and $\lambda/4>1/100$ for $\lambda=49/100$, while $K_0^{-2\lambda}\to0$. Decrease $\epsilon$ to get \eqref{eq:M:36}. Finally

\[
\sqrt t\,\Lambda(df-dU_{t,r})
       =y_0+P_{rt}z-\frac{\sqrt t}s\Lambda d\int_t^{(1+r)t}P_l(\rho g)dl
\]

by commutation. We use the two replacements, \eqref{eq:M:34}, and \eqref{eq:M:36} by Jensen and heat composition. This proves \eqref{eq:M:35}.

\proofsubsubsection{Detecting the trace}

For $0<\gamma<1$ use a smooth radial saturation $\Phi$ of vectors, equal to the identity through radius $\gamma/\sqrt t$ and of norm at most $2\gamma/\sqrt t$, with $0\le D\Phi\le I$. It can be obtained by smoothly stopping the radial length with derivative in $[0,1]$. The derivative is a scalar multiple of $I$ plus a rank-one matrix of norm at most one. Test the divergence of $\Phi(df-dU_{t,r})$ against $s\psi$. The absolute integrated cost in brackets is at most $C\gamma$ by \eqref{eq:M:25}. On this support,

\[
s\nabla^2(f-U_{t,r})=Z_b-Z_{t,r}^{\,o}-Q_{rt}\Pi_g .
\]

The first two terms are trace free, so only the rank-one part of $D\Phi$ is used against them. By \eqref{eq:M:25}, \eqref{eq:M:27}, the cost is at most $C r^{\lambda/2}+o(1)$ with no dimension loss. Consequently

\[
\left[\int \psi D\Phi:Q_{rt}\Pi_g\right]
                      \le C(\gamma+r^{\lambda/2})+o(1).
\]

The trace of each original $B$ is one. Under rotations the integrand apart from the signed charge is between zero and one, and equals $\psi(x)$ when the derivative is the identity. Apply \eqref{eq:M:26}, \eqref{eq:M:35}, and \eqref{eq:M:31} to replace $\psi(x)$ by one in the lower bound in averaged probability. The total masses are bounded. After taking the input limit and decreasing $h$, we obtain $c_1\limsup[\mu(S)]\le C\gamma$. Let $\gamma\downarrow0$. This proves \eqref{eq:M:29}.

\end{proof}
\begin{remark}
The hypothesis \eqref{eq:M:28} is stronger than a usual small-mean-square displacement at small $r$: the right hand side has to work at every fixed tolerance with no growth as the tolerance decreases. \end{remark}

\subsection{Positive majorants at one heat time}

\begin{lemma}[Single-time positive trace bound]\label{lem:onetrace}
We give additional estimates for trace laws which need not satisfy \eqref{eq:M:6}. They require only a bound on the \textbf{integral} of the heat. Use one time $l\le1$, with no integration in a band parameter in the statements. The conclusions can be added with any positive weights, including integration in time with $l$ varying. Define

\[
\mathfrak k_l(V)=s^{-1}\|J_l(\rho V)\|_\infty,\qquad
 \mathfrak d_l(G)=s^{-1}\left(
 D_G+\|\mathcal C\Pi_G\|_{-1,l}^2+\|R_G\|_{-1,l}^2\right) .
\]

In quadratic expressions on complex data take the real pairing with conjugation. For $V\ge0$,

\begin{equation}
\int |Y|^2 Vd\tau\le C s\,\mathfrak k_l(V)\|Y\|_{1,l}^2 .                 \label{eq:M:37}
\end{equation}

\end{lemma}
\begin{proof}
Indeed the kernel of $(l^{-1}+D)^{-1}$ against this measure has both Schur bounds at most $Cs\,\mathfrak k_l(V)$, by summing heat intervals of length $l$ with the exponential weight. Use duality and apply the scalar result to the length. The same bound holds with $P_u(\rho V)d\omega$ in place of the measure, since $\mathfrak k_l$ does not increase under heat on the measure. Also $\mathfrak k_{2l}(V)\le2\mathfrak k_l(V)$.

\end{proof}

\begin{lemma}[Single-time angular energy estimate]\label{lem:oneangle}
Suppose $0\le V\le C_0$, $\mathfrak k_l(V)\le q$, $|G|\le C_0 V$. Set $U_G=J_l(\rho G)/s$. Then

\begin{equation}
\left|s^{-1}I_l(G,G)+2\operatorname{Re} E(\overline G,U_G)\right|
                       \le C\mathfrak d_l(G)+C q\int Vd\tau .             \label{eq:M:38}
\end{equation}

\end{lemma}
\begin{proof}
Here $E$ on two displayed arguments is extended bilinearly. To prove this use \eqref{eq:A:12} and bound its two scalar terms by $Cs q\int Vd\tau$, including the mean by positivity of the constant heat mode in the integrated quadratic form. For the high frequency term there take $D u=\rho G-\tau(G)$ with mean zero and $Z=\nabla^2u+\Pi_G$. The proof of the tensor energy and heat duality calculation of Section~\ref{sec:angle} gives

\[
\langle Z,(1-Q_l) Z\rangle
        \le C\left(\|\mathcal C Z\|_{-1,l}^2+
                             \|\operatorname{div} Z\|_{-1,l}^2\right)
        \le C\left(s\,\mathfrak d_l(G)+\|\rho G\|_{-1,l}^2\right).
\]

For the second inequality $\operatorname{div}Z=du-R_G$ and the curl of the Hessian is a parallel curvature map of $du$ of bounded norm. The estimate $\|du\|_{-1,l}\le C\|\rho G\|_{-1,l}$ follows by scalar spectral calculus on modes of eigenvalue $\gamma\ge m/n$: the rough Laplacian on their gradients has eigenvalue $\gamma-1$, and $1/(\gamma(\gamma-1+l^{-1}))\le C/(\gamma+l^{-1})$. Finally use \eqref{eq:M:37} by duality. This treatment of the low modes avoids requiring $l\le C s$.

\end{proof}

\subsubsection{A positive perturbation}

\begin{lemma}[Positive perturbation]\label{lem:positivepert}
For $0<q\le1$ as above,

\begin{equation}
s^{-1} I_l(V,V)\le C\mathfrak d_l(V)+
          C\sqrt q\int(V+|d_A V|^2/V)d\tau .                             \label{eq:M:39}
\end{equation}

\end{lemma}
\begin{proof}
To prove it put $\kappa=c/\sqrt q$ with a sufficiently small numerical $c$ (depending only on the bound for $V$). Solve

\[
U=J_l(\rho K)/s,\qquad K=V(1+\kappa U).
\]

The linear part of this equation for $U$ is positive of sup norm at most $\kappa q\le1/2$. Hence $0\le U\le2q$, $V\le K\le2V$. Testing $s D U=\rho K-P_l(\rho K)$ by $U|Y|^2$ and using \eqref{eq:M:37}, or simply dropping the negative term, gives

\[
\int |dU|^2 |Y|^2\le C q^2\|Y\|_{1,l}^2 .
\]

Thus multiplication by $1+\kappa U$ costs at most $C$ in the dual norm as well. In the curl of $\Pi_K$ and the divergence source $R_K$, the extra terms are bounded in squared dual norm by

\[
C s q\kappa^2\int V |d_A U|^2d\tau .
\]

Indeed in the curl, $dU\wedge(\nu\otimes\nu)$ uses only $A_\nu dU$ and we use \eqref{eq:M:37} after Cauchy--Schwarz. By positivity of the angle kernel $I_l(V,V)\le I_l(K,K)$. Apply \eqref{eq:M:38} to $K$. In $-2 E(K,U)$ retain $-2\kappa\int V |d_A U|^2d\tau$ and bound the other term by half its absolute size plus $C\kappa^{-1}\int |d_A V|^2/V\,d\tau$. Since $C q\kappa^2\le\kappa/2$ for small enough $c$, this proves \eqref{eq:M:39}. All tests are justified at a fixed smooth input by the bounded right hand side in the Poisson equation, also for bounded $H^1$ data. Thus for the complex charge in \eqref{eq:M:38}, $|I_l(G,G)|\le C I_l(V,V)$ gives a bound for the absolute real energy pairing without any sign assumption on it.

\end{proof}

\subsubsection{Changing the source on an annulus}

\begin{lemma}[Changing the charge on a heat annulus]\label{lem:annulus}
Use a real $V$ as above with $\mathfrak k_l(V)\le C_0$, and put

\[
B_0=\int Vd\tau+s^{-1}\sup_{l/2\le v\le l} I_v(V,V).
\]

In estimates added over a list, the supremum in $B_0$ may always be replaced by the normalized integral on this interval. Suppose $e$ is real, bounded, $\mathfrak k_l(e^2)\le d\le1$. For a real or complex $p$ with $|p|\le C_0 |e|\sqrt V$ and $|d_A p|$ supported where $V\ge c_0>0$, put $L=(J_l-J_{l/2})(\rho p)/s$. Then

\begin{equation}
\int V|d_A L|^2d\tau
      \le C s^{-1}\|R_p\|_{-1,l}^2+
                  C\sqrt d\left(B_0+ E(e)\right).                        \label{eq:M:40}
\end{equation}

The derivative support assumption is convenient for estimating $R_p$ by \eqref{eq:M:37}, but not needed in the proof. Constants depend on the fixed bounds. The important feature of \eqref{eq:M:40} is that no pointwise $P_l(\rho V)$ or global heat comparison for $\tau$ is needed.

\end{lemma}
\begin{proof}
First, in the integrated angle one can use the bivector transport:

\[
l^{-1}\int_{l/2}^l\widehat I_v(V,V)dv\le C s B_0 .
\]

Indeed for a heat rotation $g_v$ starting at the identity, any fixed unit vector $a$ satisfies $\mathbb E\sup_{0\le v\le l}|g_va-a|^4\le C l^2$. The coordinate drift is $-(m/n)g_va$ and the martingale has bracket trace $2m/n$ per unit time by the constant squared norm. Itô's formula on its fourth power and the scalar maximal inequality for its length give the stated bound. For each starting point $x$ the occupation integral $\int_0^l (\rho V)(g_v x)dv$ has second moment at most $2\|J_l(\rho V)\|_\infty^2$ by ordering its two times and conditioning at the earlier one. Cauchy--Schwarz thus bounds the movement error averaged in time by $Cs$, for $a=x/\sqrt n$ or a sampled unit normal at $x$. The triangle inequality for the bivector projections in Section~\ref{sub:angles} yields the claim. Write

\[
B(x,\jmath)=l^{-1}\int_{l/2}^l\widehat I_v(x,\jmath;V)dv .
\]

It follows that $\int\mathbb E B\,Vd\tau\le Cs B_0$, while $0\le B\le Cs/l$ by the heat integral.

We apply the Killing decomposition \eqref{eq:A:6} to the annulus potential. The transported derivative part has squared cost at most $Cs^{-1}\|R_p\|_{-1,l}^2$ by spectral calculus, the bounded Killing map and its adjoint derivative, and \eqref{eq:M:37}. For the projected score, by Cauchy--Schwarz its squared norm at a sample is at most

\[
C(l/s^2)\,B(x,\jmath)\int_{l/2}^l N_v(e^2)(x)dv,
\]

where $N_v(e^2)$ is the normal score of Section~\ref{sub:mixed-angle} with law $e^2\tau$. Bound the time indicator by a nonnegative smooth bump $\theta(v/l)$ supported in $[1/4,2]$. The heat matrix inequality and integration by parts give

\[
N_v(e^2)\le(\partial_v+1/(2v))P_v(\rho e^2)
                         -\operatorname{div} Q_v R_{e^2} .
\]

This follows by splitting $\Delta K_v$ into its $A$ and $B$ parts and using $\operatorname{div}(\rho A)=0$ on the $A$ part. Hence the last time integral is at most $C d s/l+|\mathcal R|$, with

\[
\mathcal R=\int \theta(v/l)\operatorname{div}Q_v R_{e^2}\,dv,
 \qquad \int |\mathcal R|^2 Vd\tau\le C d s^2 E(e)/l .
\]

Indeed $\|R_{e^2}\|_{-1,l}^2\le C d s E(e)$ by \eqref{eq:M:37} with $e^2$. We use the heat on the annulus, commuting the divergence, to get the $1,l$ norm of $\mathcal R$ at cost $C/\sqrt l$ times the dual norm, then use \eqref{eq:M:37} on $V$. Finally integrate the score bound and apply Cauchy--Schwarz with $\int\mathbb E B^2\,Vd\tau\le C s^2 B_0/l$. This proves \eqref{eq:M:40}. The version with averaged angles follows from the same calculation.

\end{proof}

\section{Contradiction at the half bound}\label{sec:contradiction}\begin{proof}[Proof of Theorem~\ref{thm:stress}]

\proofsubsection{The endpoint equations and retained amplitudes}\label{sub:endpoint}
Use the sequence of Section~\ref{sec:select}, the selected chain of Lemma~\ref{lem:selection}, the vanishing limits of Proposition~\ref{prop:vanish}, the mixed pairing of Proposition~\ref{prop:mixed}, and the clipping and majorant of Lemma~\ref{lem:clipping}. In particular, $\|Z_a\|_2^2+\|Z_b\|_2^2+D_a+D_b=o(s)$, $s\int(|dy|^2+|da|^2+|db|^2)\le C$, and $\int a^2\min(1,sa^2)d\tau\to0$. The mixed pairing applies to complex forms componentwise, with the same uniform norm conditions; at any fixed input it extends to limits in those norms by approximation.

Choose one sign for $a$ at each input and a fixed dyadic lower bound $M_{i_0}>0$ so that a fixed positive part of $a^2\tau$ lies in the dyadic intervals $M_i\le a<2M_i$, $M_i=2^i$, $i\ge i_0$. Also impose $s M_i^2\le \alpha$ where $\alpha\to0$ sufficiently slowly, by \eqref{eq:N:5} and the volume estimate after it. Call these finitely many indices the retained indices. We will still use larger indices for auxiliary functions. Unless otherwise stated list squares are weighted by $M_i^2$.
\par\medskip
\noindent\emph{Choice of auxiliary parameters.}
First fix a sufficiently large base order $j_0$ and then the threshold $K_0$; the cutoffs and the positive coefficients $c_j$ will depend on these fixed choices. For any fixed $J\ge j_0$ we use the finite family of orders up to $J$ and choose the common upper time $T_J>0$. The retained amplitudes obey $sM_i^2\le\alpha$ with $\alpha/T_J\to0$ along the diagonal sequence. Indeed, if $\varepsilon_k=\int a_k^2\min(1,s_k a_k^2)d\tau_k\to0$, the discarded mass for $s_k a_k^2>\alpha_k$ is at most $\varepsilon_k/\min(1,\alpha_k)$. At the $J$-th stage choose $\alpha_k\le T_J/J$ while taking the input sufficiently far out that $\varepsilon_k/\alpha_k\le1/J$ and every finite-order estimate holds. This produces $J\to\infty$, $T_J\downarrow0$ and retains a positive mass. All subsequent upper limits are taken along this fixed diagonal sequence.
\par
At a fixed approximation order $j$, the error estimates have the input limit first; then $j\to\infty$, and finally the amplitude-error threshold $\eta\downarrow0$. For the exceptional-center argument keep $\epsilon,\eta,\delta>0$ fixed at the input limit, then decrease $\delta$, followed by $\eta$ and $\epsilon$. In the oscillatory argument fix $k$, $h$, and the upper threshold $L$; after the input limit send $\delta\downarrow0$ for each fixed finite annular sum, then let its number of intervals tend to infinity using the dyadic remainder estimate, and finally send $L\to\infty$. The resulting constant is independent of the fixed frequency. Average over $0\le k\le2/d$ for each fixed $d>0$ by upper Fatou. In the charge recovery proof send the short fraction $h\downarrow0$ and then the radial saturation parameter $\gamma\downarrow0$. These are the orders used in the estimates below.

\begin{figure}[htbp]
\centering

\begin{tikzpicture}[>=Stealth,font=\footnotesize,
 tier/.style={draw=slate!80,fill=slatefill!70,rounded corners=4pt,text width=11.9cm,align=left,inner sep=7pt},
 tierred/.style={draw=terra!85,fill=terraf!80,rounded corners=4pt,text width=11.9cm,align=left,inner sep=7pt}]
\node[tier] (t1) {\textbf{1. Structural choices}\quad Fix $j_0,K_0$ and cutoffs; choose the summable $c_j$.};
\node[tier,below=.42cm of t1] (t2) {\textbf{2. Diagonal input limit}\quad Fix each finite $J$ and $T_J$, then choose sufficiently late inputs so $\alpha/T_J\to0$ and all finite-order estimates hold. The input limit comes first.};
\node[tier,below=.42cm of t2] (t3) {\textbf{3. Auxiliary limits}\quad Masks: $j\to\infty$, then $\eta\downarrow0$. Normal projection: $\delta\downarrow0$ before $\eta,\epsilon\downarrow0$. Oscillatory estimates at fixed $k,h,L$: $\delta\downarrow0$, finite annular sum followed by its dyadic remainder limit, then $L\to\infty$.};
\node[tierred,below=.42cm of t3] (t4) {\textbf{4. Recovery}\quad For fixed $d>0$ average over $0\le k\le2/d$. Send $h\downarrow0$, then $\gamma\downarrow0$: $[\mu(S)]\to0$ contradicts the positive mass.};
\draw[->,slate,thick] (t1.south)--(t2.north);
\draw[->,slate,thick] (t2.south)--(t3.north);
\draw[->,terra,thick] (t3.south)--(t4.north);
\end{tikzpicture}

\caption{Parameter hierarchy for the final contradiction. The auxiliary limits are taken only after the input limit with each listed parameter fixed.}
\label{fig:parameters}
\end{figure}
\proofsubsection{Resolvent inputs with a common positive weight}
Figure~\ref{fig:parameters} summarizes the order of limits.\label{sub:common-weight}

Here we construct the coefficients for \eqref{eq:C:5}. They must approximate functions of $a/M_i$ on the gradient law $\mu_a$, simultaneously for both its parts, even if arbitrarily large amplitudes occur. The inputs of all the resolvents will lie on fixed positive levels of one weight $W_i$ for each retained $i$. The level may depend on the approximation order.

We use the masks $z_{l,j}$ and $q_{l,j}$ of Lemma~\ref{lem:masks}, restricted to $l\ge i_0$. The notation $o_j(1)$ means the input limit with $j$ fixed.

\proofsubsubsection{Upper obstacles in both signs}

Apply Section~\ref{sec:weight} to $q^\pm=\pm q_{l,j}$ with the same small $\epsilon_j$ at all $l$ of this order. We use $Z=1+\epsilon_j X$ in this paragraph only, let $u^\pm$ denote the two solutions and $e^\pm=q^\pm-u^\pm$. Then

\begin{equation}
e^\pm\ge0,\quad Z e^\pm\ge0,\quad
 \|e^\pm\|_*^2\le C\mathcal B(q_{l,j})+C\sqrt{\epsilon_j} K_{l,j}.           \label{eq:P:7}
\end{equation}

For the estimate, suppress signs, put $\epsilon=\epsilon_j$ and denote the intrinsic heat average by $\widetilde q$. We use the product of the two residuals as in \eqref{eq:W:1}. Rearrangement gives

\[
\|e\|_Z^2+\epsilon E(e)+\epsilon^2\langle \mathscr L u,Xu\rangle_\tau
    =\epsilon E(q,e)+\epsilon^2 E(u,Xq)
                              -\langle\widetilde q-q,Ze\rangle_\tau .
\]

The left cross term is nonnegative by \eqref{eq:corrected}. We have $E(u)\le C K_{l,j}$ and $\|e\|_{2,\tau}^2\le C\epsilon K_{l,j}$ by the single-weight argument. Its heat comparison gives $\|\widetilde q-q\|_Z^2\le C\epsilon^2 K_{l,j}$ since the heat time is $\epsilon^2$. We use $E(q,e)\le\sqrt{\mathcal B(q)E(e)}+C\sqrt\epsilon K_{l,j}$, absorb half of the first two terms on the left, and divide by $\epsilon$. This gives \eqref{eq:P:7}.

Choose $\epsilon_j$ small enough that the second error in \eqref{eq:P:7} summed with the list weights is at most $1/j$, and that $\epsilon_j\sup_l\|Xq_{l,j}\|_\infty\le1/j$. Set $\delta_j=\epsilon_j/2$ and choose $0<\theta_j\le1/j$. Define

\[
G_{l,j}^\pm=(u^\pm-2\theta_j)_+,\quad G_{l,j}=G_{l,j}^+-G_{l,j}^-,
       \qquad F_{l,j}=P_{\delta_j}G_{l,j},\qquad P_\delta=(1+\delta X)^{-1}.
\]

The two positive parts are disjoint since $u^\pm\le\pm q_{l,j}$. Their squared $\|\cdot\|_*$ budgets sum to at most $C j$ with weights, by \eqref{eq:P:7} and \eqref{eq:C:8} in upper limit. Their sum is at most $|q_{l,j}|$. Crucially,

\begin{equation}
|F_{l,j}-q_{l,j}|\le 2(e^++e^-)+C/j.                              \label{eq:P:8}
\end{equation}

In fact $|G_{l,j}-q_{l,j}|\le e^++e^-+2\theta_j$. From $Ze^\pm\ge0$ we get $(1+\delta_j X)e^\pm\ge e^\pm/2$, hence $P_{\delta_j}e^\pm\le2 e^\pm$. Finally use the bound on $\delta_j Xq_{l,j}$. The pointwise comparison remains valid across the moving zero sets.

\proofsubsubsection{One weight for all the approximations}

Fix a large order $j_0$ for the moment. For each retained $i$ put

\begin{equation}
W_i=\sum_{2\le j\le J} c_j\sum_{l\ge i,\,\pm}(u^\pm_{l,j}-\theta_j)_+^4 .
                                                                            \label{eq:P:9}
\end{equation}

Here $J\ge j_0$ tends to infinity sufficiently slowly in the input. At fixed input and order all sufficiently large $l$ give zero. The positive coefficients $c_j\le1$ are fixed independently of $J$ as follows. The sum over $l,\pm$ is bounded by $C_j$ pointwise by the bound for $\sum_l|q_{l,j}|$. For each shift $d=l-i\ge0$ the square norm over retained $i$ of $\sqrt{K_{i+d,j}}$ with weights $M_i^2$ is at most $C\sqrt j\,2^{-d}$. Thus both budget requirements of the preceding lemmas hold with $\sum_i M_i^2 K_i\le C$ by taking the $c_j$ small enough that each contribution at order $j$ to the pointwise bound, summed budget and summed norm bound is at most $2^{-j}$ after summing over shifts. Constants for fixed $j$ include all the individual threshold and smoothing constants, and the two signs. In particular \eqref{eq:M:5} uses the sum of the intrinsic heat corrections with those coefficients. The positive coefficients $c_j$ may decay arbitrarily fast in $j$. For every fixed order appearing in \eqref{eq:P:9}, $W_i\ge c_j\theta_j^4$ on the support of either $G_{l,j}^\pm$, $l\ge i$. This includes their derivative supports up to null sets.

Take the time horizon $T=T_J\downarrow0$ small enough for the moving-heat estimates with the minimum upper time of the finite construction. We may require $\alpha/T_J\to0$. All diagonal choices can be made by fixing $J$ first and choosing the inputs far enough out for the finitely many estimates through $J$ and the stated smallness of $\alpha$. This preserves the positive mass carried by the retained dyadic intervals in Section~\ref{sub:endpoint} up to arbitrarily small fixed losses.

\proofsubsubsection{A marker and the approximation on gradient measures}

Use $G_i^0=G^+_{i,j_0}$, $F_i^0=P_{\delta_{j_0}}G_i^0$, $u_i^0=u^+_{i,j_0}$. In particular $\sum_i F_i^0\le C_{j_0}$ pointwise. Choose $j_0$ sufficiently large. By \eqref{eq:C:8}--\eqref{eq:P:8} with the pointwise $C/j_0$ error restricted to $M_i\le a<2M_i$, and $F_i^0\ge F_{i,j_0}$, we may retain sets

\begin{equation}
\begin{aligned}
 Y_i\subset\{M_i\le a<2M_i,\quad F_i^0\ge1/2,\quad
            u_i^0\ge1/2,\quad \mathfrak M\le K_0 M_i\},\qquad
                  \sum_i M_i^2\tau(Y_i)\ge c_0>0 .                       
 \end{aligned}\label{eq:P:10}
\end{equation}

Here take $\theta_{j_0}<1/16$. The last restriction loses at most $C/K_0^2$ in the weighted mass by the trace norm of $\mathfrak M$ and disjointness, so take $K_0$ sufficiently large. On these sets $W_i$ is bounded below by a fixed positive constant.

Let $\xi$ be a smooth function between zero and one, zero through $1/4$, one from $3/8$ onward. Let $D_0$ be any smooth complex function compactly supported in $(0,\infty)$. We claim the coefficients

\[
\xi(F_i^0) D_0(a/M_i)
\]

are limits in the sum of squared $L^2(\mu_a)$ norms, in the iterated sense below, of bounded smooth functions of finitely many resolvents satisfying \eqref{eq:M:22}--\eqref{eq:M:23} with $W_i$. All the replacements contain the same factor $\xi(F_i^0)$. The supports of this factor and its derivative overlap at most a fixed number of times, even in volume.

To prove this let

\[
H_{i,j}=P_{\delta_j}\sum_{l\ge i+\lceil j/2\rceil}|G_{l,j}|,
 \qquad
      C_{i,j}=\xi(F_i^0)D_0(F_{i,j})\zeta(H_{i,j}),
\]

where $0\le\zeta\le1$ is one through $1/4$ and zero from $1/2$ onward. For fixed $j$ the inputs satisfy the support and pointwise requirements of the preceding lemmas by \eqref{eq:P:9}, $\sum_l|G_{l,j}|\le C_j$, and the squared intrinsic budgets are bounded in the weighted sum. In fact

\begin{equation}
\limsup\sum_i M_i^2\|H_{i,j}\|_*^2\le C j\,2^{-j}                \label{eq:P:11}
\end{equation}

by the same sum over shifts, since $P_{\delta_j}$ contracts also the volume gradient by scalar spectral calculus.

By \eqref{eq:C:6}--\eqref{eq:P:7}, for every fixed $\eta>0$ we can impose

\[
|M_l q_{l,j}-z_{l,j}|+M_l(e^+_{l,j}+e^-_{l,j})\le\eta |a|
                                      \qquad\text{for all } l\ge i_0
\]

outside $\mu_a$ mass of upper limit $C/(\eta\sqrt j)$. We use the length of the entire error list divided by $\eta$ in \eqref{eq:C:6}. Likewise by \eqref{eq:P:11} we can impose $M_i H_{i,j}\le\eta|a|$ for all $i$ except for mass of upper limit $C\sqrt{j2^{-j}}/\eta$. For $|a|\le 2^j M_i$ the scalar $z_{i,j}$ equals $a$ except at $|a|<2^{-j}M_i$, where both arguments are small. Thus by \eqref{eq:P:8} the error of the coefficients in this range is $O_{D_0}(\eta+1/j)$ for small $\eta$. Indeed if either cutoff is nonzero then $|a|\le C_{D_0} M_i$ and $\zeta(H_{i,j})=1$ for small enough $\eta$. If $|a|>2^j M_i$, choose $M_l\le |a|<2M_l$. Then $l\ge i+\lceil j/2\rceil$ and $|F_{l,j}|\ge1/2$ by \eqref{eq:P:8}. Positivity gives $H_{i,j}\ge|F_{l,j}|$, so both coefficients vanish. Finally use the bounded overlap and send $j\to\infty$ followed by $\eta\downarrow0$. This proves

\begin{equation}
\lim_{j\to\infty}\limsup
         \sum_i\int |C_{i,j}-\xi(F_i^0)D_0(a/M_i)|^2d\mu_a=0 .            \label{eq:P:12}
\end{equation}

The unweighted sum in \eqref{eq:P:12} is essential. The extra marker in \eqref{eq:P:11} prevents values far above the amplitude interval from being moved onto the support of the coefficient by the approximation.

\proofsubsection{The common activation}\label{sub:activate}

Use the preceding lemmas for $W_i$ in \eqref{eq:P:9}, with its corresponding $v_{i,t}$ and $T=T_J$. Use brackets $[\cdot]$ from the preceding lemmas with $m_i=M_i^2$. Put

\[
f=a/M_i,\qquad b_i=b/M_i,\qquad \mathfrak M_i=\mathfrak M/M_i .
\]

We keep $b$ for the unscaled variable of \eqref{eq:N:5}. Choose a product of smooth cutoffs $w=w_{i,t}$, between zero and one, in the five variables

\[
f,\quad F_i^0,\quad u_i^0,\quad \mathfrak M_i,\quad v_{i,t}/s.
\]

Take it equal to one on

\[
1\le f\le2,\quad F_i^0,u_i^0\ge1/2,\quad \mathfrak M_i\le K_0,\quad
                                1\le v_{i,t}/s\le2 ,
\]

and supported in

\begin{equation}
3/4\le f\le9/4,\quad F_i^0,u_i^0\ge 7/16,\quad \mathfrak M_i\le 2 K_0,\quad
                              1/2\le v_{i,t}/s\le4 .                     \label{eq:P:13}
\end{equation}

Take three successively larger such products $\psi,\beta_1,\eta_1$ equal to one on the preceding support, still supported in

\begin{equation}
1/2\le f\le3,\quad F_i^0,u_i^0\ge 1/4,\quad
                    \mathfrak M_i\le4K_0,\quad 1/8\le v_{i,t}/s\le16 .             \label{eq:P:14}
\end{equation}

The $F_i^0$ factor in the larger cutoffs can be kept strictly above $1/4$ on its support. All these supports have $W_i\ge c_*>0$ by \eqref{eq:P:9} and $|b_i|\le4K_0$. Use smooth square cutoffs in the products. Choose a smooth function $0\le\chi_0\le1$, zero through $1/3$, one from $2/3$ onward. Set $u=\chi_0(w)$ and $d\mu=u^2d\tau$. Thus $\mu\le C\sigma_*$ for the restricted law of the moving-heat estimates. Then

\begin{equation}
0<c_*\le [\mu(S)]\le C .                         \label{eq:P:15}
\end{equation}

The upper bound follows from \eqref{eq:M:6} and the weighted budgets. For the lower bound, on $Y_i$ the band $1\le v_{i,t}/s\le2$ is crossed with log time length at least $\log(2)/96$ except for vanishing weighted mass. Indeed at $t=T$ on $v_{i,T}<2s$ we have $P_T\sigma_i\le C s/T$ by \eqref{eq:M:8}, $\sigma_i=W_i\tau$. The $\sigma_i$ mass of this set is at most $C s/T$ by restricting to it and keeping the constant mode in its self heat pairing. On $Y_i$ the weight has a fixed positive lower bound. Sum using $\sum_i M_i^2\le C\alpha/s$ and $\alpha/T\to0$. Now \eqref{eq:P:10} and continuity from time zero give \eqref{eq:P:15}. We always use positive lower bounds after discarding finitely many inputs.

For any of the four products $p$ we have

\begin{equation}
\left[\int (s/t)\mathbf1_{\operatorname{spt}p}+s |dp|^2\right]
                     +\left[\int |d_A p|^2/W_i\,d\tau\right]\le C .       \label{eq:P:16}
\end{equation}

For the first term and both derivatives of the last cutoff use \eqref{eq:M:6}, with $W_i\ge c_*$ on the enlarged support for the intrinsic derivative. For $F_i^0,u_i^0$ use the bounds of Section~\ref{sub:common-weight} at fixed $j_0$ and bounded log-time overlap. The derivatives of $f,\mathfrak M_i$ use the same overlap and the bounded number of indices with $a/M_i$ in the given compact positive interval at each point. We use $\|a\|_*+\|\mathfrak M\|_*\le C$. In particular the part of \eqref{eq:M:25} involving $df$ follows as well. For \eqref{eq:M:24} use the dyadic overlap and the time lengths for each $B_j^+$, observing that $\sum_i M_i |b|\mathbf1_{c/2\le a/M_i\le 2C}\le C' |a||b|$.

Here is the volume multiplier detail required when a source is differentiated. For $p$ as above and fixed $k$, $m=p e^{\mathrm i k f}$ satisfies

\begin{equation}
\int |dm|^2|Y|^2\le C_k\|Y\|_{1,t}^2                                 \label{eq:P:17}
\end{equation}

on test fields, with only a fixed enlargement of \eqref{eq:P:14} needed for the original data. We give the proof to avoid using the full measure $\tau$ in \eqref{eq:M:7}. Use an auxiliary positive truncation $w_0=(u_i^0-\theta_{j_0})_+^4$, bounded below on the support. It satisfies $Xw_0\le C$, is bounded, and $w_0\tau\le C\sigma_i$. Insert a larger band bump in $v_{i,t}/s$ into the test, with derivative at most $C/\sqrt t$. Test the inequality for $w_0$ by $w_0|Y|^2$, using \eqref{eq:M:7} and absorbing the derivative cross term. This bounds $dw_0$ in the indicated multiplier norm and handles the $u_i^0$ cutoff. For $F_i^0$ use its bounded $X$ source and value, testing by $w_0^2 F_i^0 |Y|^2$ and using the previous estimate. For $\mathfrak M_i$ test $X \mathfrak M_i\ge-\mathfrak M_i$ with $w_0^2 |Y|^2/\mathfrak M_i$. The derivative of the reciprocal gives a bound on $w_0\,d\log \mathfrak M_i$ in the same norm. For $f$ test $X f=b_i$ with $w_0^2 f |Y|^2/\mathfrak M_i^2$, using $|b_i|+|f|\le \mathfrak M_i$ and the last estimate. This controls $w_0 df/\mathfrak M_i$ and hence $df$ on \eqref{eq:P:14}. These tests cost the trace of $w_0\tau$ on the enlarged band after multiplication of the equations by $1/s$. The other derivatives were already bounded. All estimates follow by absorbing half of the unknown squared norm. The fixed upper bound on $\mathfrak M_i$ is used only on the support of the multiplier or its derivatives.

The common activation and the subsequent heat displacement are depicted in Figure~\ref{fig:heat}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth, font=\small, line cap=round, line join=round]
  \begin{scope}[shift={(0,0)}]
    \fill[slatefill] (0,1.25) rectangle (4.55,2.35);
    \draw[muted, dashed] (0,1.25) -- (4.55,1.25) node[right=2pt, text=muted] {$1$};
    \draw[muted, dashed] (0,2.35) -- (4.55,2.35) node[right=2pt, text=muted] {$2$};
    \node[slate, font=\footnotesize, align=left, anchor=west] at (0.12,1.82) {Common\\[-1pt]activation band};
    \draw[->, muted] (0,0) -- (4.95,0) node[right] {$\log t$};
    \draw[->, muted] (0,0) -- (0,3.6) node[above] {$v_{i,t}/s$};
    \draw[slate, very thick] plot[smooth, tension=0.75] coordinates {
      (0.3,0.42) (1.15,0.75) (1.95,1.25) (2.75,1.78) (3.45,2.35) (4.25,3.22)
    };
    \coordinate (T1) at (1.95,1.25); \coordinate (T2) at (3.45,2.35);
    \fill[slate] (T1) circle (1.8pt); \fill[slate] (T2) circle (1.8pt);
    \draw[muted, dotted, thick] (T1) -- (1.95,0) node[below=2pt, text=black] {$\log t_1$};
    \draw[muted, dotted, thick] (T2) -- (3.45,0) node[below=2pt, text=black] {$\log t_2$};
    \node[slate, font=\scriptsize, anchor=east] at (3.65,3.15) {$\lambda \le \partial_{\log t}\log v_{i,t} \le a_0$};
    \draw[<->, muted] (1.95,-0.68) -- (3.45,-0.68) node[midway, below=2pt, text=black, font=\footnotesize] {bounded log-time length};
  \end{scope}
  \begin{scope}[shift={(7.65,1.75)}]
    \node[align=center, font=\small] at (0,1.95) {Shorter heat displacement\\$0 < h \le 1/2$};
    \fill[slatefill!70] (0,0) circle (1.35);
    \draw[muted!55] (0,0) circle (1.35);
    \draw[slate!75, dashed] (0,0) circle (0.72);
    \draw[muted, thin] (0,0) -- (-145:1.35);
    \node[muted, font=\scriptsize, fill=slatefill!70, inner sep=1pt] at (-145:1.03) {$\sqrt{t}$};
    \draw[slate!80, thin] (0,0) -- (-42:0.72);
    \node[slate, font=\scriptsize, fill=slatefill!70, inner sep=1pt] at (-42:0.52) {$\sqrt{ht}$};
    \coordinate (PY) at (0,0); \coordinate (PX) at (38:0.72);
    \draw[->, terra, very thick] (PY) to[bend left=18] (PX);
    \fill[slate] (PY) circle (2pt) node[above left=1pt] {$y$};
    \fill[terra] (PX) circle (2pt) node[right=2pt] {$x$};
    \node[font=\footnotesize] at (0,-1.8) {$K_{ht}(x,y)\,d\omega(x)\,d\mu(y)$};
  \end{scope}
\end{tikzpicture}
\caption{Left: the common activation band in logarithmic time, with its controlled logarithmic speed. Right: a heat coupling at time $ht$; the circles mark nominal scales $\sqrt t,\sqrt{ht}$ and are not support restrictions.}
\label{fig:heat}
\end{figure}

\proofsubsection{A second marker with the same support in the limit}\label{sub:second-marker}

In what follows $\delta\in(0,1)$ is independent of $j$ in Section~\ref{sub:common-weight}. Write

\[
F=P_\delta w,\qquad e=F-w,\qquad V=\psi+F^2 .
\]

Thus $0\le F\le1$. The lower bound on the support of each derivative of a cutoff of $F$ will always be a fixed positive constant. We have

\begin{equation}
\begin{aligned}
   \sum_i\int_0^T(w+F)d\ell_t&\le C\quad\text{pointwise},\\
 \left[\|w\|_*^2+\|F\|_*^2+\|\psi\|_*^2+
                \int(V+|d_A V|^2/V)d\tau\right]&\le C,\\
 \left[\|e\|_{2,\tau}^2+s^{-1}(\|Z_e\|_2^2+D_e)\right]&\le C\delta .
 \end{aligned}                                                               \label{eq:P:18}
\end{equation}

Indeed the overlap for $w$ follows from \eqref{eq:P:13}, the time lengths and dyadic amplitudes, and then use positivity of $P_\delta$. The second assertion uses \eqref{eq:P:15}--\eqref{eq:P:16}, also applied to the larger square products and their square roots, and contraction in all three energies. The last uses the scalar inequality $(\delta x/(1+\delta x))^2\le\delta x$ and \eqref{eq:corrected} for $e=X(-\delta F)$.

We need the following pointwise estimates, with the notation of the preceding lemmas:

\begin{equation}
\|J_t |\Delta w|\|_\infty\le C,\quad
    \mathfrak k_t(e^2)\le C\delta,\qquad
    \mathfrak k_{ht}(V)\le C(h^\lambda+\delta)\quad (0<h\le1).             \label{eq:P:19}
\end{equation}

We first prove the absolute Laplacian bound. All the estimates on $J_t$ below are pointwise up to volume null sets. We use $J_t\Delta Y=P_tY-Y$ on bounded functions with integrable Laplacian. With positive and negative parts this follows also by starting at a positive lower heat time and using monotone convergence when one part is controlled. A band bump $\zeta$ in $v_{i,t}/s$, one on a fixed enlargement, has $|d\zeta|\le C/\sqrt t$ and $|\Delta\zeta|\le C/t$. Set $z=(u_i^0-\theta_{j_0})_+^4$ as in \eqref{eq:P:17}. Then $\Delta z\ge-C\rho/s$ on $\{z>0\}$ and $J_t({\bf1}_{\operatorname{spt}\zeta} z\rho/s)\le C$ by \eqref{eq:M:6}. In

\[
\Delta(\zeta^2 z^2)=
   2\zeta^2 z\Delta z+2\zeta^2|dz|^2+z^2\Delta\zeta^2+
                           8\zeta z\,d\zeta\cdot dz
\]

absorb a squared derivative into the positive term. This gives $J_t(\zeta^2 |dz|^2+\zeta^2 z|\Delta z|)\le C$. Thus on a slightly smaller band and $u_i^0$ above any fixed threshold strictly above $\theta_{j_0}$ we control the integrated squared derivative and absolute Laplacian of $u_i^0$. The same bounds hold globally for every cutoff in those two variables supported in this region.

In general suppose $0\le p\le1$ is such a cutoff with $J_t(|dp|^2+|\Delta p|)\le C$ and $J_t({\bf1}_{p>0}\rho/s)\le C$. For a bounded $Z$ on its support with $|\Delta Z|\le C\rho/s$ there, the same square calculation gives $J_t(p^2|dZ|^2)\le C$. For nonnegative bounded $Z$ there with only $\Delta Z\ge-C\rho/s$, one obtains also $J_t(p^2 Z|\Delta Z|)\le C$. Apply this first to $F_i^0$ and to $(6K_0-\mathfrak M_i)_+^2$, since $\Delta \mathfrak M_i\le \mathfrak M_i\rho/s$. This controls the derivatives and Laplacians on any fixed inner region including $\mathfrak M_i\le 4K_0$ for the latter variable. Include an upper cutoff of $\mathfrak M_i$ in $p$ and apply the bounded case to $f$, since $|f|+|b_i|\le \mathfrak M_i$ and $s\Delta f=-\rho b_i$. Product and chain rules give the first assertion of \eqref{eq:P:19}. The thresholds can be nested finitely often since \eqref{eq:P:13} is interior to \eqref{eq:P:14}. 

Since $\rho e=\delta s\Delta F$,

\[
\rho e^2=\delta s(\Delta(e^2/2)-|de|^2+e\Delta w).
\]

This proves the second estimate in \eqref{eq:P:19} and also $\|J_t |de|^2\|_\infty\le C$. We use $F^2\le2w^2+2e^2$ and \eqref{eq:M:6} on the band to finish \eqref{eq:P:19}.

In particular $dF,dw$ are multipliers as in \eqref{eq:P:17} uniformly in $\delta$ by \eqref{eq:M:37} (the Schur proof applies to any nonnegative density). For any fixed cutoff $\chi_1(F)$ vanishing below a positive threshold, and any bounded $J$ with bounded $XJ$, we have

\begin{equation}
\int |\chi_1(F)dJ|^2|Y|^2\le C_J\|Y\|_{1,t}^2 .                    \label{eq:P:20}
\end{equation}

Test the equation of $J$ against $J\chi_1(F)^2|Y|^2$ and use \eqref{eq:P:19} and \eqref{eq:M:37}. In the same way, the proof of \eqref{eq:P:17} with $\chi_1(F)$ in place of the band and $w_0$ factors controls $\chi_1(F)d\log \mathfrak M_i$ and $\chi_1(F)df/\mathfrak M_i$. We may instead use a cutoff of $w$ with positive threshold. Constants in \eqref{eq:P:20} for $F_{i,j},H_{i,j}$ may depend on $j$. All uses of the multiplier for $df$ itself have $\mathfrak M_i$ bounded on the relevant support.

\proofsubsubsection{A consequence of \eqref{eq:P:12}}

For every smooth $D_0$ compactly supported in $(0,\infty)$ and any fixed smooth $\chi_1$ supported above a fixed positive threshold on $[0,1]$,

\begin{equation}
\lim_{j\to\infty}\limsup\sum_i\int_0^T\!\int
  |\chi_1(F)|^2\left|D_0(f)-D_0(F_{i,j})\zeta(H_{i,j})\right|^2
                                    d\mu_a\,d\ell_t=0 .                  \label{eq:P:21}
\end{equation}

Here $\zeta$ is the scalar tail cutoff from \eqref{eq:P:11}--\eqref{eq:P:12}. This follows from their proof with the overlap in \eqref{eq:P:18} instead of the fixed marker. In particular, sums and time integrals on the exceptional sets use only the bounded overlap of the positive levels, not the number of times or indices.

We spell out an exterior estimate used below. For $J=F_{i,j}$ or $H_{i,j}$,

\begin{equation}
\left[s\int |dF\wedge dJ|^2\right]\le C_{\delta,j}.        \label{eq:P:22}
\end{equation}

Use \eqref{eq:M:2} with $\alpha=F dJ-JdF$. All terms with a derivative or corrected tensor of $F$ or $XF$ use \eqref{eq:P:18}, $XF=-e/\delta$ and \eqref{eq:corrected}. For the terms with derivatives, corrected tensors or squared defects of $J,XJ$ alone there is a factor $F^2$ or $|XF|^2$ after Cauchy--Schwarz. Its time integral at each point is bounded by \eqref{eq:P:18} with a constant depending on $\delta$. For example the divergence term is paired as $A[d(F XJ-J XF),F dJ-JdF]$ and its absolute integral is bounded by the corresponding squared norms. The fixed-order bounds for $J,XJ$ follow from Lemma~\ref{lem:masks}. This proves \eqref{eq:P:22} including the log-time summation.

\proofsubsection{The normal projection on a differentiated phase}

For any fixed $\delta>0$ let $\chi_1(F)$ be as in \eqref{eq:P:21}, nonnegative. For arbitrary measurable sets $D_{i,t}$ with

\[
\left[(s/t^2)\omega(D_{i,t})\right]\le C_1
\]

put $p=P_{\epsilon t}{\bf1}_{D_{i,t}}$ with $0<\epsilon\le1$ fixed. For any fixed compact interval $J_0\subset(0,\infty)$ we claim

\begin{equation}
\left[\int \chi_1(F)\,p\,{\bf1}_{J_0}(f)|d_A f|^2d\tau\right]=o(1).       \label{eq:P:23}
\end{equation}

We may suppose $0\le\chi_1\le1$. By the volume spectral theorem and integrated Bochner,

\[
\left[(s/t)\|p\|_{1,t}^2+s\|dp\|_{1,t}^2\right]\le C_\epsilon C_1 .
\]

Take a smooth nonnegative $\Phi$ compactly supported in $(0,\infty)$ with $\Phi'\ge{\bf1}_{J_0}-C/L$ everywhere, for arbitrarily large fixed $L$. Use a primitive of a fixed bump and return it to zero over a length $L$. The test

\[
\sum_i M_i\int_0^T \Phi(f)\chi_1(F)p\,d\ell_t
\]

has bounded $\mathcal E$ norm and vanishing mass norm. In fact \eqref{eq:P:18} bounds the overlap of the supports, \eqref{eq:M:37} with $V$ bounds the trace of $p^2$ there at total cost $O(T)$ and the trace of $|dp|^2$ at bounded cost. The term with $df$ uses the overlap and that with $dF$ uses \eqref{eq:P:18}. By the defect in \eqref{eq:N:5} the pairing of the derivative of this test with $da$ in $E$ tends to zero.

For the two terms in which the derivative lands on $\chi_1(F)p$ we have

\begin{equation}
\left[\int \Phi(f) A[df,d(\chi_1(F)p)]d\tau\right]
                 =\tfrac12\left[s\int \Phi(f)df\cdot d(\chi_1(F)p)\right]+o(1).
                                                                            \label{eq:P:24}
\end{equation}

Indeed use \eqref{eq:C:5} with the one-form

\[
\sum_i M_i\int_0^T
          \Phi(F_{i,j})\zeta(H_{i,j})\,d(\chi_1(F)p)\,d\ell_t
\]

at fixed $j$. The intrinsic norm is bounded as just proved, and the squared volume norm times $s$ is $O(T)$: for the $p\,dF$ term use the multiplier after \eqref{eq:P:19}. For its exterior derivative, the term with $p\,dF$ uses \eqref{eq:P:22}; that with $dp$ uses \eqref{eq:P:20} on $Y=dp$ and the displayed heat estimates. All sums use \eqref{eq:P:18}. Now \eqref{eq:P:21}, also with a cutoff equal to one on the support of $\chi_1,\chi_1'$, permits passage to \eqref{eq:P:24} by Cauchy--Schwarz. Its right side tends to zero by the same volume norm bound and $s\int |da|^2\le C$. Thus only the derivative of $\Phi$ remains in the defect test. The negative part costs $C/L$ by \eqref{eq:P:18} and the energy of $a$, independently of $L$. This proves \eqref{eq:P:23} by increasing $L$. 

Use a bounded multiplier $\phi_{i,t}$ satisfying \eqref{eq:P:17} with any fixed constant, supported where $w$ exceeds a fixed positive threshold. We have

\begin{equation}
\left[\|\rho \phi_{i,t} A\,df\|_{-1,t}^2+
     \|\rho \phi_{i,t}\,\mathbb E_\nu[(A_\nu df)\otimes(\nu\otimes\nu)]\|_{-1,t}^2
                                                       \right]=o(s).       \label{eq:P:25}
\end{equation}

For the first term write $\rho A\,df=(s\,dy-\operatorname{div}Z_a)/M_i$ and integrate by parts. The cost before weighting is bounded by

\[
C M_i^{-2}\int_{\operatorname{spt}\phi_{i,t}}(|Z_a|^2+s^2 t |dy|^2)
\]

with an allowed enlargement inside \eqref{eq:P:14}, by \eqref{eq:P:17}. The overlap of this region in $i$ and log time is bounded, so use \eqref{eq:N:5} and $T\to0$. The same estimate holds with the Killing map on the one-form, as its adjoint on bivectors has bounded norm and bounded derivative in Hilbert norm on each unit input.

For the second term of \eqref{eq:P:25} test with tensor fields $Y$ satisfying $[\|Y\|_{1,t}^2]\le1$. Replace $Y$ by $Q_{\epsilon t}Y$ at cost at most $C\sqrt s\,\epsilon^{\lambda/2}$, by \eqref{eq:M:7}, rotation spectral calculus and the overlap on the support of $\phi_{i,t}$. At the intermediate centers form the mean of the transported normal line projections with weights $\tau$ restricted by a square band bump times $W_i$, equal to $W_i$ on \eqref{eq:P:14}. Write $\bar p$ for the scalar heat density of this restricted measure at time $\epsilon t$, $\bar N$ for the unnormalized matrix average and $R=\bar p-|\bar N|^2/\bar p$, zero at zero mass. The normalized mean $\bar N/\bar p$ has norm at most one, and the variance identity $\int|J-\bar N/\bar p|^2 d\nu_{x,t}=\bar p-|\bar N|^2/\bar p=R$ holds for the unnormalized law $\nu_{x,t}$ of transported unit line projectors at the intermediate center (of mass $\bar p$). The integral of $\bar p R$ is the angle of the restricted weights at $2\epsilon t$, by rotation composition. Thus

\[
[\int \bar p R]\le Cs
\]

by \eqref{eq:M:13} and positivity for $0<\epsilon\le1/2$. For fixed $\eta>0$ the sets $D=\{R>\eta s/t\}$ satisfy the hypothesis of \eqref{eq:P:23}, since $R\le \bar p$.

To omit these centers, first split $\phi_{i,t}$ as $\phi_{i,t}\chi_1(F)+\phi_{i,t}(1-\chi_1(F))$ with $\chi_1$ between zero and one, one from half the threshold of $w$ onward. The second coefficient is bounded in absolute value by $C |e|$ on the support. Its pairing through these centers costs at most

\[
C\left[\int_{\operatorname{spt}\phi_{i,t}}|d_A f|^2d\tau\right]^{1/2}
              \left[\int e^2 |P_{\epsilon t}({\bf1}_D |Y|)|^2d\tau\right]^{1/2}
       \le C_\epsilon\sqrt{s\delta}
\]

by \eqref{eq:M:37}, \eqref{eq:P:19} and the volume heat bound on $L^2$ into the $1,t$ norm. The first part costs at most

\[
C\left[\int_{\operatorname{spt}\phi_{i,t}}\chi_1(F)\,p\,|d_A f|^2d\tau\right]^{1/2}
                         \left[\int \bar p|Y|^2\right]^{1/2}=o_{\epsilon,\eta,\delta}(\sqrt s)
\]

by \eqref{eq:P:23} and \eqref{eq:M:6}. On the other centers replace the transported projector by $\bar N/\bar p$. The error is at most $C\sqrt{\eta s}$ by Cauchy--Schwarz with $R\le\eta s/t$ and the volume norms of $Y$. After replacement the derivative at the original point is just $A\,df$ and the test is rotation heat applied to the contraction of $Y$ with a bounded field on the remaining centers. Its summed squared $1,t$ norms are bounded at fixed $\epsilon$ by the volume heat estimate. Apply the first assertion of \eqref{eq:P:25}. The original expression in \eqref{eq:P:25} for $\phi_{i,t}$ independent of $\delta$ is unaffected by first sending $\delta\downarrow0$, then $\eta,\epsilon\downarrow0$. We use the projected assertion only for such $\phi_{i,t}$. This proves \eqref{eq:P:25}.

\proofsubsection{A bound independent of frequency}

Use the notation $J_l,\mathfrak d_l$ of the moving-heat estimates. For any fixed real $k$ set

\[
g=u e^{\mathrm i k f},\qquad L_h=J_{ht}(\rho g)/s,\qquad 0<h\le1/2 .
\]

Choose smooth $0\le\phi\le1$ compactly supported in $(1/4,4)$, one on $[1/2,3]$. Write

\[
H_\delta=\chi_0(F)\phi(f)e^{\mathrm i k f},\qquad
   H_{\delta,L}=H_\delta\,\theta(\mathfrak M_i/L),
\]

where $L\ge 8K_0$ is fixed and $\theta$ is a smooth cutoff one through one and zero from two onward. Uniformly in $0<\delta<1$,

\[
[\|H_\delta\|_*^2+\|H_{\delta,L}\|_*^2]\le C_k .
\]

Use \eqref{eq:P:18} and the time overlap of the nonzero levels of $F$, including on the factor with $d\mathfrak M_i/L$. 

We first establish the following estimates in the dual norms of the preceding lemmas:

\begin{equation}
\begin{aligned}
    [\mathfrak d_{ht}(V)]&\le C(h^\lambda+\delta)+o(1),\\
    [\mathfrak d_{ht}(g)]&\le C h^\lambda+o_k(1),\\
    [\mathfrak d_{t}(H_{\delta,L}-g)]&\le C_{k,L}\delta .                
 \end{aligned}\label{eq:P:26}
\end{equation}

We verify the three estimates in turn. For a bounded multiplier $m$ supported in \eqref{eq:P:14}, write $\Pi_m=(m/f)\Pi_f$. Then

\[
\mathcal C\Pi_m
      =(m/f)\big(\mathcal C Z_a-s\mathcal C\nabla^2 y\big)/M_i
                                +d(m/f)\wedge\Pi_f .
\]

Here the wedge antisymmetrizes the derivative and the first tensor slot. The squared dual cost of the first part in brackets is $o(s)$ by exactly the multiplier argument of \eqref{eq:P:25}; the curvature term costs the norm of $s\,dy$ times $C\sqrt t$. For $m=\psi+w^2$, the last term has squared dual cost at most $C s h^\lambda$ in brackets, using \eqref{eq:M:7}, since only $A_\nu d(m/f)$ occurs against a sampled line and the summed intrinsic squared derivatives there are bounded by \eqref{eq:P:16} and overlap. The same bound holds for $R_m$. For $m=g$ the terms with $du$ or $u\,df/f$ have the same bounds independently of $k$. Terms in the curl or $R_g$ differentiating the phase use \eqref{eq:P:25}, with coefficients supported where $w\ge1/3$ and satisfying \eqref{eq:P:17} at fixed $k$. Thus they cost $o_k(s)$ in squared dual norm. In either case $[D_m]=o(s)$ by $D_a=o(s)$ and bounded overlap.

To change $m=\psi+w^2$ into $V$ add $e(F+w)$. To change $g$ into $H_{\delta,L}$ add $e\,\Xi$, where

\[
\Xi=\phi(f)e^{\mathrm i k f}\theta(\mathfrak M_i/L)
     \int_0^1\chi_0'(w+r(F-w))\,dr .
\]

This is exact because the two extra cutoffs are one on the support of $u$. Both $F+w$ and $\Xi$ are bounded multipliers with derivative estimate \eqref{eq:P:17} uniformly in $\delta$, allowing $k,L$ for the latter. Indeed derivatives of $f,\mathfrak M_i$ in $\Xi$ occur only for $\mathfrak M_i\le2L$ and $\max(w,F)\ge 1/3$, so use \eqref{eq:P:20} and the subsequent estimates. Also
$[E(F+w)]\le C$ and $[E(\Xi)]\le C_{k,L}$ by \eqref{eq:P:18} and the same overlap.
For either multiplier $m'$ use

\[
\Pi_e=Z_e+\delta s\nabla^2 F,\qquad
                   R_e=-\delta s\,dF-\operatorname{div}Z_e .
\]

Hence $(m')\mathcal C\Pi_e,(m') R_e$ have squared dual costs at most $C_{m'}\delta s$ in brackets by \eqref{eq:P:18}, integration by parts and the multiplier estimate. All remaining products $dm'\wedge\Pi_e$ and $e R_{m'}$ cost at most $C\delta s[E(m')]$ by \eqref{eq:P:19} and \eqref{eq:M:37} with $e^2$. The scalar term uses $D_e$ in \eqref{eq:P:18}. This proves \eqref{eq:P:26}.

For $h$ small and $0<\delta\le h^\lambda$ apply \eqref{eq:M:39} with $V$ and \eqref{eq:P:19}. At every $0<r\le h$,

\begin{equation}
s^{-1}[I_{rt}(V,V)]\le C h^{\lambda/2}+o(1).                \label{eq:P:27}
\end{equation}

The proof gives this also with any choice of $r$ in the indicated interval for each pair $i,t$, by monotonicity of the dual norms and the heat integral. We have $|H_{\delta,L}|\le C V$. Applying \eqref{eq:M:38} at $ht$ and $ht/2$, \eqref{eq:P:26} and \eqref{eq:P:27} give

\[
\left|\left[\operatorname{Re} E\big(\overline{H_{\delta,L}},
          (J_{ht}-J_{ht/2})(\rho H_{\delta,L})/s\big)\right]\right|
     \le C h^{\lambda/2}+C_{k,L}\delta+o_k(1).
\]

Use \eqref{eq:M:40} on the change of source $p=H_{\delta,L}-g$. On the support of $p$ and its derivative $V\ge c>0$ since $\max(F,w)\ge1/3$ and $\psi=1$ on the support of $w$. Thus $|p|\le C |e|\sqrt V$. Take $d=C\delta$ by \eqref{eq:P:19}; the total of $B_0$ is bounded by \eqref{eq:P:18}, \eqref{eq:P:27}, and the derivative source is covered by \eqref{eq:P:26}. Pair the resulting trace estimate against $d_A H_{\delta,L}$, also supported where $V\ge c$. It follows that

\begin{equation}
\limsup_{\delta\downarrow0}\limsup
  \left|\left[\operatorname{Re} E\big(\overline{H_{\delta,L}},L_h-L_{h/2}\big)\right]\right|
                                      \le C h^{\lambda/2}.                \label{eq:P:28}
\end{equation}

The right side does not use $k,L$. We work with annuli because the small error in \eqref{eq:P:26} need not sum over infinitely many scales.

We record the bounds needed for summing \eqref{eq:P:28} and for applying \eqref{eq:C:5}:

\begin{equation}
\begin{aligned}
       \left[s\int |dL_h|^2\right]&\le C h^\lambda ,\\
       \limsup\left[\int V |d_A L_h|^2d\tau\right]&\le C h^\lambda ,
                    \qquad 0<\delta\le h^\lambda .                        
 \end{aligned}\label{eq:P:29}
\end{equation}

The first follows from \eqref{eq:M:15}--\eqref{eq:M:16}. For the second use \eqref{eq:M:19} on dyadic intervals up to $ht$ with target $V\tau$, before log-time summation. Its required angle in fact involves $|g|^2/W_i$ on the source end, which is at most $C\psi$, by \eqref{eq:P:13}; the score factor still uses the larger band as in \eqref{eq:M:12}. The averaged bivector angle on each such interval is bounded in brackets by $C s$ using \eqref{eq:P:27} and the movement estimate in the preceding lemmas with \eqref{eq:P:19} here. This gives a squared norm cost at most $C r^\lambda$ on the interval from $rt/2$ to $rt$. Sum the norms. For the derivative source use \eqref{eq:M:15} for a single $t$, followed by \eqref{eq:M:37} with $V$ and \eqref{eq:P:19}, for a cost at most

\[
C s^{-1}[\|\rho\Lambda A\,dg\|_{-1,ht}^2]
                     \le C h^\lambda+o_k(1)
\]

by \eqref{eq:P:16}, \eqref{eq:P:25}, and \eqref{eq:M:7}. Thus \eqref{eq:P:29} holds. The same argument for $0<r\le h$ with fixed $\delta\le h^\lambda$ gives the second bound $C r^\lambda$ in upper limit, since \eqref{eq:P:27} gives the needed uniform angular bound throughout and $\mathfrak k_{rt}(V)\le C$ suffices.

Telescope \eqref{eq:P:28} over finitely many dyadic intervals, then bound the last remainder at $r=2^{-N}h$ by $C_k r^{\lambda/2}$ using \eqref{eq:P:29} and the intrinsic bound on $H_{\delta,L}$. The remainder tends to zero at fixed $k,L$. We may remove $\theta(\mathfrak M_i/L)$ at a cost with upper limit tending to zero as $L\to\infty$, apart from a term bounded by $C h^{\lambda/2}$ independently of $k$. Indeed its derivative contributes at most $C h^{\lambda/2}/L$ by \eqref{eq:P:18} and \eqref{eq:P:29}. The term with $d\chi_0(F)$ costs at most $C h^{\lambda/2}$. For the differentiated $\phi(f)e^{\mathrm i k f}$, use \eqref{eq:C:6} with $H=4 \mathfrak M/L$, since $f\le4$ and $\mathfrak M_i\ge L$ there. Its contribution is at most $C_k h^{\lambda/2}(C/L+o(1))^{1/2}$ by \eqref{eq:P:18} and \eqref{eq:P:29}. We obtain

\begin{equation}
\limsup_{\delta\downarrow0}\limsup
         \left|\left[\operatorname{Re} E(\overline{H_\delta},L_h)\right]\right|
                              \le C h^{\lambda/2} .                       \label{eq:P:30}
\end{equation}

This bound holds for every fixed real frequency with the same constant.

\proofsubsection{Displacement and contradiction}

The exterior estimate of the preceding lemmas before log-time integration is needed here. For $J=F,F_{i,j},H_{i,j}$,

\begin{equation}
\left[s\int |dJ\wedge dL_h|^2\right]\le C_{j,k,\delta}.
                                                                            \label{eq:P:31}
\end{equation}

Indeed use the inputs $w,G_{i,j},\sum_{l\ge i+\lceil j/2\rceil}|G_{l,j}|$ from the common-weight, activation and second-marker steps. The first is time dependent and has its intrinsic budget in \eqref{eq:P:18}. The others have their budgets at each fixed $j$ by Section~\ref{sub:common-weight} and all are supported at fixed positive levels of $W_i$ by \eqref{eq:P:9}, \eqref{eq:P:13}. The source $g$ has $[ \int |d_A g|^2/W_i\,d\tau]\le C_k$ by \eqref{eq:P:16}, the support and overlap. Constants in \eqref{eq:P:31} need not be uniform when any of $j,k,\delta^{-1}$ increases.

For $D_0(v)=(\phi(v)e^{-\mathrm i k v})'$ use the one-form

\[
\sum_i M_i\int_0^T
          \chi_0(F)D_0(F_{i,j})\zeta(H_{i,j})\,dL_h\,d\ell_t
\]

in \eqref{eq:C:5}. Its two undifferentiated norms are bounded by \eqref{eq:P:18}, \eqref{eq:P:29}, since $V$ is bounded below on the support of the marker. The exterior norm uses \eqref{eq:P:31} and the same overlap. After the input limit, use \eqref{eq:P:21}, \eqref{eq:P:29} and Cauchy--Schwarz to undo the approximation, just as in \eqref{eq:P:24}. This gives

\[
\left[\int \chi_0(F)D_0(f) A[df,dL_h]d\tau\right]
       =\tfrac12\left[s\int\chi_0(F)D_0(f) df\cdot dL_h\right]+o(1)
\]

for fixed $k,h,\delta$. Inserting the terms where the derivative lands on $\chi_0(F)$ on both sides costs at most $C h^{\lambda/2}$ in upper limit by \eqref{eq:P:18}, \eqref{eq:P:29}, independently of $k$ and of sufficiently small $\delta$. Thus by \eqref{eq:P:30},

\begin{equation}
\limsup_{\delta\downarrow0}\limsup
         \left|\left[s\operatorname{Re}\int d\overline{H_\delta}\cdot dL_h\right]\right|
                                                  \le C h^{\lambda/2}.     \label{eq:P:32}
\end{equation}

Use $sD L_h=(1-P_{ht})(\rho g)$ in \eqref{eq:P:32}. With $r_\delta=\chi_0(F)\phi(f)$ the expression inside brackets is

\[
\int u(y)\big(r_\delta(y)-r_\delta(x)\cos(k(f(x)-f(y)))\big)
                    K_{ht}(x,y)d\omega(x)d\tau(y).
\]

We can replace $r_\delta(x)$ by $r_\delta(y)$ at cost $C h^{\lambda/2}$ in brackets, by \eqref{eq:M:31} with starting measure $u\tau\le C\sigma_*$, \eqref{eq:P:18} and the uniform volume derivative budget of $r_\delta$. On the support of $u$, $|r_\delta(y)-u(y)|\le C |e(y)|$. Thus \eqref{eq:P:18} gives an additional cost $C\sqrt\delta$ to replace both by $u(y)$. We obtain

\[
\limsup\left[\int(1-\cos(k(f(x)-f(y))))K_{ht}(x,y)d\omega(x)d\mu(y)\right]
                                                       \le C h^{\lambda/2}.
\]

Average over $k\in[0,2/d]$ for fixed $d>0$. The integrals are uniformly bounded by \eqref{eq:P:15}, so the upper Fatou inequality applies. The average of $1-\cos(k z)$ is $1-\sin(2z/d)/(2z/d)$, at least $1/2$ for $|z|>d$. This is \eqref{eq:M:28} with a constant independent of $d$.

We verify the remaining hypotheses of the charge recovery argument. The hypotheses \eqref{eq:M:24}--\eqref{eq:M:25} were verified in the common activation step. We use the real charge $g^{\rm loc}=\eta_1 b_i$ in that lemma. On the support of $\eta_1$, $f$ is bounded above and bounded away from zero, $|b_i|\le4K_0$ and $W_i$ is bounded below. Here $[ \int_{\operatorname{spt}\eta_1}|b_i-f|^2d\tau]=o(1)$ by \eqref{eq:N:5} and the amplitude and time overlap. The total mass of the same supports in brackets is bounded by the same overlap and the $a^2$ mass. This proves \eqref{eq:M:26}, including the lower bound on the law $\mu$ up to a vanishing error since $\eta_1=1$ on its support. The first part of \eqref{eq:M:27} is just the estimate on $Z_b/M_i$ on the supports of $\beta_1$, by \eqref{eq:N:5}.

For the second, apply \eqref{eq:M:17} to $g^{\rm loc}$. We have

\[
\mathcal C\Pi_{g^{\rm loc}}=
     (\eta_1/M_i)(\mathcal C Z_b-s\mathcal C\nabla^2 a)
                             +d\eta_1\wedge\Pi_{b_i}.
\]

The first summand has $[\|\cdot\|_{-1,rt}^2]=o(s)$ by \eqref{eq:P:17} of this proof and overlap, as in \eqref{eq:P:25}. The second has cost at most $C s r^\lambda$ by \eqref{eq:M:7}, bounded $b_i$ on this region and \eqref{eq:P:16}. The same estimate holds for $R_{g^{\rm loc}}$ using \eqref{eq:P:16}, \eqref{eq:N:5}, overlap and \eqref{eq:M:7}. The order-zero term costs at most $Cs r^\lambda$ in the squared dual norm by the same trace estimate. We use the first estimate in \eqref{eq:M:15}, commuting the adjoint derivatives in \eqref{eq:M:17} with rotation heat. This gives the second part of \eqref{eq:M:27}, uniformly on the required intervals.

We now have all hypotheses of the recovery lemma. Its conclusion \eqref{eq:M:29} contradicts the positive lower bound in \eqref{eq:P:15}. This proves Theorem~\ref{thm:stress} and hence Theorem~\ref{thm:main}.

\end{proof}
\begin{remark}[Scope of the contradiction argument] The vanishing of the corrected Hessian tensors is specific to the Choi--Wang endpoint $\lambda_1/n=1/2$. The input limit precedes the increase of a fixed frequency, yielding a non-explicit absolute gap. The same vanishing property is not available at spectral values strictly above the endpoint.\end{remark}

\section*{AI assistance and author responsibility}
OpenAI Codex assisted with developing the mathematical argument; OpenAI ChatGPT assisted with mathematical reasoning, checking and manuscript preparation. The authors take full responsibility for the content of this paper.

\end{document}